\documentclass[11pt,a4paper]{article}
\usepackage[margin=21mm]{geometry}
\usepackage{amsmath,amssymb,graphicx,array,calc,booktabs,longtable,xcolor,hyperref}
\definecolor{ink}{RGB}{17,71,115}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Idris Ali Shaik}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newsavebox{\mathbox}
\newcommand{\fitmath}[1]{\sbox{\mathbox}{$\displaystyle #1$}\ifdim\wd\mathbox>\linewidth\resizebox{\linewidth}{!}{\usebox{\mathbox}}\else\usebox{\mathbox}\fi}
\begin{document}
\begin{center}{\Large\bfseries Goldbach representations with a summand at most $X^{0.37+\varepsilon}$ for almost all even integers in $(X,X+X^{3/4}]$\par}\medskip Idris Ali Shaik\par\small

Independent researcher (unaffiliated). Email shaikidris@apache.org · \href{https://orcid.org/0009-0009-9699-9712}{ORCID 0009-0009-9699-9712}

18 December 2026\end{center}\textbf{Abstract.} For every sufficiently large real \(X\), we count Goldbach representations \(N=p+q\) with a small prime summand \(p\) as the even integer \(N\) ranges over \((X,X+X^{3/4}]\). Put \(h=\lfloor X^\eta\rfloor\) for any fixed \(0.37<\eta<3/4\). For all but \(o(X^{3/4})\) even integers in each such interval, the number \(G(N;h)\) of representations with \(p\le h\) is asymptotic to \(\mathfrak S(N)h/(\log h\,\log X)\), where \(\mathfrak S(N)\) is the Goldbach singular series. We evaluate \(X^{-3/4}\sum_N(G(N;h)(\log h)(\log X)/h)^2\) over all even \(N\) in the interval. The proof groups zeros of Dirichlet \(L\)-functions by the length of a detecting polynomial and counts the zeros of each group globally and in short intervals of ordinates. It is independent of the generalized Riemann hypothesis for Dirichlet \(L\)-functions. At \(H=\lfloor(\log X)^2\rfloor\), the lower limiting proportion of even integers in these blocks admitting a representation with \(p\le H\) is at least \(13/64=20.3125\%\). On dyadic blocks this proportion is at least \(5/16\). We compute the shifted correlations of a nonnegative sieve majorant using the factorization of the upper linear sieve remainder. At \(h\sim c(\log X)\log\log X\), both the represented and the unrepresented even integers occupy a positive lower proportion in every block for each fixed \(c>0\). The bound \(\limsup M(X;H)\le C\) for the weighted prime-pair moment would give density one at \(H\). For fixed \(2/15<\eta<1\), outside a set of real starts \(X\in[T,2T]\) of measure \(o(T)\), the representation asymptotic holds for all but \(o(Y)\) even integers in \((X,X+Y]\), simultaneously for \(2\le Y\le X\). We match representations at \(N\) and \(N+2\) whose small summands differ by a prescribed admissible residue modulo a fixed integer. For almost every even \(N\) in each prescribed \(X^{3/4}\) block, at least a fraction \(5/8-o(1)\) of the odd primes \(p\le H\) give composite complements \(N-p\) with a prime factor above \(X^{3/8}\).



\section*{Introduction}\label{introduction}

How small can one prime in a Goldbach representation be if the even total must belong to a prescribed short interval? Two lengths enter this question. The length of the interval controls the set of even integers over which we may average. The upper bound on the small summand determines how far below each of these integers we can look for its prime complement.

Let \(I=(X,X+Y]\), \(Y=X^{3/4}\), \(L=\log X\) and \(I_e=I\cap 2\mathbb Z\). Write \(G(N;h)\) for the number of odd primes \(p\le h\) such that \(N-p\) is prime. For estimates on a prescribed block, the real start \(X\) tends to infinity through arbitrary values. Theorem 1 and its first corollary give the Hardy--Littlewood asymptotic for the number of such representations at almost every even total when \(h=\lfloor X^\eta\rfloor\) and \(37/100<\eta<3/4\). The corollary on shorter blocks in Appendix B extends the representation count to \(3/4\le\eta<1\).

Grimmelt\textquotesingle s Theorem 1.1 gives almost-all representation on outer intervals of length \(X^{7/120+\varepsilon}\) with unrestricted summands. Its proof uses an auxiliary prime at the scale \(X^{21/40+\varepsilon}\) in Lemma 5.1. Halupczok\textquotesingle s Theorem 2.3 gives a mean-square Goldbach asymptotic with one prime confined to a window of length \(V\) near \(X_2\) and the other of order \(V\). For totals of order \(X\) and \(V=o(X)\) this requires \(X_2\asymp X\) and \(V\gg X_2^{7/12+\varepsilon}\). \hyperref[ref-9]{{[}12, Theorem 1.1 and Lemma 5.1{]}} · \hyperref[ref-11]{{[}14, Theorem 2.3{]}}

For \(0<\theta\le1\), a fixed exponent \(\eta\) and cutoff \(h=\lfloor X^\eta\rfloor\), the following estimates give the Hardy--Littlewood asymptotic for \(G(N;h)\) outside \(o(Y)\) even integers in the block.

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Block starts and lengths
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Summand exponent
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Analytic input
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Every sufficiently large \(X\), \(Y=X^{3/4}\) & \(37/100<\eta<1\) & Theorem 1 and the corollary on shorter blocks in Appendix B \\
Every sufficiently large \(X\), \(Y=X^\theta\) & \(1-\theta<\eta<\min(1,3\theta)\) & Prachar under Dirichlet GRH and the tiled comparison \\
Every sufficiently large \(X\), \(Y=X^\theta\) & \(17/30<\eta<\min(1,3\theta)\) & Fixed-modulus short-interval prime counts and the tiled comparison \\
Almost every \(X\in[T,2T]\), simultaneously for \(2\le Y\le X\) & \(2/15<\eta<1\) & Dyadic zero counts and a maximal inequality \\
\end{longtable}\endgroup
}

The estimates in the first, third and fourth rows are independent of Dirichlet GRH. The fourth row allows one exceptional set of starts of measure \(o(T)\) for each fixed \(\eta\). The first three give a conclusion on every prescribed block. \hyperref[bib-prachar]{Prachar\textquotesingle s estimate} · \hyperref[translated-small-summand-windows]{Translated small-summand windows} · \hyperref[goldbach-representations-for-almost-every-block-start]{Almost every block start}

At \(H=\lfloor L^2\rfloor\) Prachar\textquotesingle s estimate under Dirichlet GRH bounds the sum of squared weighted prime-window discrepancies, normalized by \(YH^2\), by \(O_W(X^{1/4})\) for fixed \(W\). Density one at this cutoff remains open. A squared divisor sum with \(R^4\log^2 R=o(Y)\) gives a lower limiting proportion of \(3/16\). To go further we split the remainder of a linear upper sieve into two factors of unequal lengths. The choice of lengths balances equal determinants against the regular spectrum in a second Poisson summation.

The threshold for a positive represented proportion on these blocks is \(h\asymp L\log L\). Above that scale and through \(H\), Theorem 2 gives \(13/64\) on the three-quarter block and \(5/16\) on the dyadic block. At power cutoffs we can also prescribe the change in the small prime modulo a fixed integer when the total increases by two. At \(H\), a separate divisor count shows that at almost every even total at least \(5/8-o(1)\) of the small primes have composite complements with a prime factor greater than \(X^{3/8}\).

Appendices A and B supply the prime-window and sieve estimates for the representation asymptotic. Appendix C proves the \(13/64\) proportion, the bounds for three positive thresholds, the prime-pair criterion and the obstruction to density one at each fixed multiple of the critical scale. Appendix D gives the rational certificates in Table 4, including the explicit example \(0.3701\). Appendix A also gives the certificate for the four-fifths cutoff in Table 1.

\section*{A prime summand at most a power of the endpoint}\label{a-prime-summand-at-most-a-power-of-the-endpoint}

Let \(P_h\) be the set of odd primes at most \(h\), let \(K_h=|P_h|\), and put \(E(X;h)=\#\{N\in I_e:G(N;h)=0\}\). For \(d>0\), let \(r_h(d)\) count \(p\in P_h\) with \(p+d\in P_h\), and let \(T_X(d)\) count primes \(q\in I\) with \(q+d\) prime. Define

\[\fitmath{M(X;h)=\frac{2L^2}{Y K_h^2}\sum_{d>0}r_h(d)T_X(d),\qquad
C=\prod_{\ell\ {\rm prime}}\left(1+\frac{1}{(\ell-1)^3}\right).}\]

\textbf{Theorem 1.} For \(Y=X^{3/4}\), \(h=\lfloor X^\eta\rfloor\), and each fixed \(37/100<\eta<3/4\),

\[\fitmath{M(X;h)=C+o(1),\qquad E(X;h)=o(Y).}\]

The zero-density proof uses the strict inequality \(\eta>37/100\). Table 1 lists individual certified cutoffs, including \(0.3701\). The conclusions hold on \(Y=X^\theta\) for each fixed \(\eta\) from the indicated lower endpoint up to \(\theta\), exclusive. The four-fifths entry follows from the open threshold \((79-8\sqrt{19})/125\). \hyperref[appendix-a-primes-in-backward-windows]{Prime-window estimate} · \hyperref[checking-the-exponents]{Rational certificates} · \hyperref[the-limiting-three-quarter-cutoff]{Limiting three-quarter exponent} · \hyperref[smaller-summands-on-every-prescribed-longer-block]{Longer-block proof}

\textbf{Table 1.} Sufficient exponents for the small summand on a block of length \(X^\theta\).

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1304}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1739}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Block exponent \(\theta\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(5/8\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(2/3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(7/10\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(3/4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(4/5\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Sufficient \(\eta\) & \(0.516\) & \(0.484\) & \(0.444\) & \(0.3701\) & \(0.35304\) \\
\end{longtable}\endgroup
}

\textbf{Proof from the prime-window estimate.} For each fixed modulus \(W\) and reduced class \(a\), the backward-window estimate (A.2) for these exponents is

\[
\frac1Y\sum_{n\in I\cap\mathbb Z}
\left|\frac Lh\,\#\{q\text{ prime}:n-h\le q<n,\ q\equiv a\bmod W\}
             -\frac{1}{\varphi(W)}\right|^2=o_W(1). \tag{A.2}
\]

Here the outer average is taken inside the prescribed block. To obtain it, group zeros of each fixed-conductor \(L\)-function by the length of the Dirichlet polynomial detecting them. The integrated contribution of a strip is bounded using the product of two counts from that group, its total number of zeros and its maximum number in an ordinate interval of length \(X/Y\). For a strip \(s\le\Re\rho\le s+e\), (A.1) bounds its normalized square by \(O(X^{-2(1-s)+2e}nm\log(2T))\), where \(n\) is the total zero count in the group and \(m\) is its largest count in one such ordinate interval and \(T\) is the truncation height. At \(\theta=3/4\) the strict margins in these estimates permit truncation just above \(X^{6299/10000}\) in the explicit formula, including when \(\eta=3701/10000\). The limiting calculation permits any fixed height exponent sufficiently close to \(63/100\) from below. \hyperref[appendix-a-primes-in-backward-windows]{Appendix A}

Take \(W=\prod_{\ell<w}\ell\) over primes, with \(w>3\) fixed, and put \(D_W=W/\varphi(W)\). Let \(B_w(n)\) be \(D_W\) times the number of primes \(q\in[n-h,n)\) for which \((n-q,W)=1\). For fixed \(W\) and large \(X\) every such \(q\) is coprime to \(W\). Summing the window estimate over the eligible classes gives \(\|LB_w/h-F_W\|_I=o_W(1)\), where \(\|v\|_I^2=Y^{-1}\sum_{n\in I_e}|v(n)|^2\) and

\[\fitmath{F_W(n)=\frac{W}{\varphi(W)^2}\prod_{\ell\mid W}
                 \bigl(\ell-|\{0,n\}\bmod\ell|\bigr).}\]

To compare \(B_w\) with genuine representations, write \(\lambda=\log h\) and put \(f(j)=\lambda 1_{P_h}(j)-D_W1_{(j,W)=1}\) on \([1,h]\), with \(f=0\) elsewhere. Let \(A\) indicate the primes in \((X-h,X+Y]\). At every even \(n\in I\) we have \(\lambda G(n;h)-B_w(n)=(A*f)(n)\). We prove the needed convolution bound in \hyperref[appendix-b-the-sieve-comparison]{Appendix B}. It gives, for some \(c>0\), \[\fitmath{\frac{L^2}{h^2}\|A*f\|_I^2\ll_\theta \frac{L\log h}{h}+(\log h)^{-c}+w^{-c}.}\] The first two terms tend to zero for every cutoff in the table. Since \(K_h\sim h/\log h\), taking the upper limit in \(X\) for fixed \(w\) gives \(\limsup_{X\to\infty}\|(L/K_h)G-F_W\|_I\ll_\theta w^{-c/2}\).

On every even \(n\), \(F_W(n)\ge 2\prod_{\ell>2,\ \ell\ {\rm prime}}(1-(\ell-1)^{-2})>0\). Each zero of \(G\) therefore costs a fixed positive amount in the squared error. Periodicity and the Chinese remainder theorem give \(\lim_{X\to\infty}\|F_W\|_I^2=\prod_{\ell\mid W}(1+(\ell-1)^{-3})\), including the factor at \(2\) since the norm is divided by \(Y\). Letting \(w\to\infty\) gives \(E=o(Y)\) and \(\|(L/K_h)G\|_I^2\to C\). To identify this square with the pair moment, fix two small primes \(p,p+d\). The two large primes representing the same \(n\) must be \(q=n-p-d\) and \(q+d\). Moving \(q\) from \(I-(p+d)\) to \(I\) changes its count by \(O(h)\) per small pair. The two orderings give the factor \(2\) in \(M\). Brun--Titchmarsh gives \(\sum_{n\in I_e}G(n;h)\ll_\theta YK_h/L\) for the diagonal. The normalized diagonal and endpoint errors are therefore \(O_\theta(L/K_h+hL^2/Y)=o(1)\).

\textbf{Corollary (number of representations).} In each range of Theorem 1, write the Goldbach singular series for even \(n\) as \[\fitmath{\mathfrak S(n)=2C_2\prod_{\substack{\ell\mid n\\ \ell>2,\ \ell\ {\rm prime}}}
                       \frac{\ell-1}{\ell-2},
\qquad C_2=\prod_{\ell>2,\ \ell\ {\rm prime}}\left(1-\frac{1}{(\ell-1)^2}\right).}\] Then \(\|(L/K_h)G-\mathfrak S\|_I=o(1)\). In particular, outside \(o(Y)\) even integers in each prescribed block, \[\fitmath{G(n;h)=(1+o(1))\,\frac{K_h}{\log X}\,\mathfrak S(n).}\]

\textbf{Proof.} Write \(A(n)=\mathfrak S(n)/(2C_2)\). Truncating both products to \(\ell<w\) gives \(F_W(n)=2C_{2,w}A_w(n)\) on even \(n\). Let \(b\) be multiplicative, supported on odd squarefree integers, with \(b(1)=1\) and \(b(\ell)=((\ell-1)/(\ell-2))^2-1\) at odd primes. Since \(A\ge A_w\ge1\), \[\fitmath{(A(n)-A_w(n))^2\le A(n)^2-A_w(n)^2
   =\sum_{\substack{d\mid n\\d\ {\rm has\ a\ prime\ factor}\ \ge w}} b(d).}\] For odd \(d\), there are \(Y/(2d)+O(1)\) even multiples of \(d\) in the block. The series \(\sum_d b(d)/d\) converges, and its part with a prime factor \(\ge w\) is \(O(1/w)\) by its Euler product and \(b(\ell)=2/\ell+O(1/\ell^2)\). Mertens\textquotesingle{} theorem gives \(\sum_{d\le 2X} b(d)\le\prod_{2<\ell\le 2X,\ \ell\ {\rm prime}}(1+b(\ell))\ll(\log X)^2\). Thus \(\|A-A_w\|_I^2\ll w^{-1}+(\log X)^2/Y\) and the same divisor count gives \(\|A\|_I\ll1\). Since \(|C_{2,w}-C_2|\ll1/w\), the finite product converges to \(\mathfrak S\) in the block norm as \(X\to\infty\) and then \(w\to\infty\). The bound for \(\|(L/K_h)G-F_W\|_I\) now gives the assertion by the triangle inequality. Chebyshev\textquotesingle s inequality with a tolerance tending slowly to zero gives the relative formula because \(\mathfrak S(n)\ge2C_2\).

\textbf{Corollary (approaching the limiting exponent).} There is a positive function \(\varepsilon(X)\downarrow0\) for which the representation asymptotic, \(E=o(Y)\) and \(M=C+o(1)\) all hold with \(h=\lfloor X^{37/100+\varepsilon(X)}\rfloor\) on every prescribed block of length \(X^{3/4}\). Indeed, take fixed \(\eta_j\downarrow37/100\) in the range of Theorem 1. Choose increasing \(X_j\to\infty\) so that for every real \(X\ge X_j\) the normalized singular-series error in the preceding corollary, \(E/Y\) and \(|M-C|\) are each at most \(1/j\) at \(\eta_j\). Use \(\varepsilon(X)=\eta_j-37/100\) on \([X_j,X_{j+1})\). The choice gives no explicit rate of approach.

\textbf{Corollary (from Dirichlet GRH).} Assume all nontrivial zeros of primitive Dirichlet \(L\)-functions have real part \(1/2\), including the zeros of \(\zeta\). Fix \(\kappa>0\) and let \(X^\kappa\le Y\le X\). For integer \(h\), assume \(hL^2=o(Y)\) and \(XL^2/(Yh)\to0\). Then \(M(X;h)\to C\), \(E(X;h)=o(Y)\) and \(\|(L/K_h)G-\mathfrak S\|_I=o(1)\) in every prescribed block. For fixed powers this gives every \(1-\theta<\eta<\theta\), which includes all five exponent pairs in Table 1.

\textbf{Proof.} For fixed \(W\) put \(\psi(y;W,a)=\sum_{j\le y,\ j\equiv a\bmod W}\Lambda(j)\). Prachar\textquotesingle s bound on Dirichlet GRH is \[\fitmath{\sum_{(a,W)=1}\int_x^{2x}
\left|\psi(y+h;W,a)-\psi(y;W,a)-h/\varphi(W)\right|^2\,dy
\ll xh\log^2(Wx),}\] where \(a\) runs over reduced residues. For integer \(h\) the integrand is constant on every unit interval with integral endpoints. The backward window at \(N\) has starting point \(y=N-h-1\) in this formula. A bounded number of dyadic intervals with \(x\asymp X\) cover the corresponding unit intervals. By positivity, division by \(Yh^2\) bounds the mean squared error in each class by \(O_W(XL^2/(Yh))=o(1)\). \hyperref[ref-6]{{[}9, (1.1)--(1.4){]}}

Since \(Y\le X\), the hypotheses give \(h/L^2\to\infty\). Removing prime powers and replacing prime logarithms by \(L\) costs \(O(L^2(1+h/\sqrt X)+h/\log h)=o(h)\) per window, as in Appendix A. This proves (A.2). In the sieve comparison \(L\log h/h=o(1)\), and the endpoint error in the moment identity is \(O(hL^2/Y)=o(1)\). The proof of Theorem 1 and its representation-count corollary now gives all three conclusions.

Gafni and Tao\textquotesingle s Theorem 1.3 bounds the exceptional set for the ordinary short-interval prime number theorem on a dyadic range of starts. Substituting the upper estimates from their Tables 1 and 2 into Theorem 1.3 gives a comparison at window exponent \(0.3701\). At \(\sigma=7/10\) the input bounds are \(\widetilde A=30/13>1/(1-0.3701)\) and \(\widetilde A^*=235/39\). The two resulting exponents are \(108691/130000\) and \(244053/260000\). Even their minimum exceeds \(3/4\), so this direct substitution cannot bound the dyadic exceptional measure by \(o(X^{3/4})\) for restriction to our block. Our window estimate also treats every fixed reduced progression. \hyperref[ref-5]{{[}8, Theorem 1.3 and Tables 1--2{]}}

Alpöge announced a Lean proof of Dirichlet GRH. Sutherland\textquotesingle s verification record gives the checked statements for all Dirichlet characters, including the primitive characters in the preceding corollary, which we state under Dirichlet GRH. \hyperref[bib-alpoge]{Alpöge\textquotesingle s announcement} · \hyperref[bib-sutherland]{Sutherland, items 3--5}

In their preprint, Chen, Gupta and Li bound the least Goldbach number congruent to a prescribed nonzero residue modulo an odd prime \(\ell\) by \(O_\varepsilon(\ell^{7/6+\varepsilon})\). Their Theorem 1.2 supplies the fixed-conductor density estimate used in the corollaries on almost every block start and on prescribed longer blocks and in the extension in Appendix C to \(\theta>17/30\). At \(\theta=3/4\) the prime counts in Appendix C already follow from Perelli, Pintz and Salerno. For comparison, Le Duc Hieu\textquotesingle s Theorem 1.1 counts \(k\)-term arithmetic progressions of primes in the block for fixed \(k\ge3\) and \(\theta>17/30\). In Theorem 1 the prescribed integers are the even \emph{totals} in the block, and one summand lies in \([3,h]\). \hyperref[bib-chen]{Chen--Gupta--Li, Theorem 1.2 and Corollary 1.3} · \hyperref[bib-hieu]{Le Duc Hieu, Theorem 1.1}

\subsubsection*{Goldbach representations for almost every block start}\label{goldbach-representations-for-almost-every-block-start}

\textbf{Corollary.} Fix \(2/15<\eta<1\) and put \(h_X=\lfloor X^\eta\rfloor\). Write \(\mathbb E_{X,Y}\) for the mean over the even integers in \((X,X+Y]\). The pair statistic \(M(X;h_X)\) also uses this interval at each choice of \(Y\). Then \[\fitmath{\frac1T\int_T^{2T}\sup_{2\le Y\le X}\mathbb E_{X,Y}
 \left|\frac{\log X}{K_{h_X}}G(N;h_X)-\mathfrak S(N)\right|^2\,dX=o(1).}\] The same limit holds for the normalized sum over integer starts. Outside one set of starts of measure \(o(T)\), simultaneously for every \(2\le Y\le X\), all but \(o(Y)\) even endpoints satisfy \(G(N;h_X)=(1+o(1))K_{h_X}\mathfrak S(N)/\log X\). The tolerances tend to zero uniformly over those starts and lengths. On the same starts the pair moment satisfies \(M(X;h_X)=C+o(1)\) whenever \(h_X(\log X)^2=o(Y)\). For each fixed \(\eta\) there is also a function \(\omega_\eta(X)\to\infty\) for which both conclusions hold on every prescribed block of length \(X/\omega_\eta(X)\le Y\le X\).

\textbf{Proof.} Choose \(1-\eta<u<13/15\) and use a truncation height in \([T^u,T^u+1]\) as in Appendix A. On intervals of length comparable to \(T\) inside \([T/2,4T+2]\), the local zero count \(m\) in (A.1) is \(O_\chi(\log T)\) for each fixed primitive character. For fixed conductor, Theorem 1.2 of Chen, Gupta and Li gives \(n\ll_{\chi,\epsilon}T^{(30u/13)(1-s)+\epsilon}\) for the zeros with real part at least \(s>1/2\). This includes zeta via the principal character modulo three. On a compact strip \(1/2+c_0\le s\le1-\delta\), the exponent left in (A.1), before the strip width and \(\epsilon\), is \(-(2-30u/13)(1-s)<0\). Choose both errors smaller than this uniform saving in absolute value. Below the strip choose \(2c_0<1-u\) and use the unit-interval count. Near one choose a fixed slack \(a>0\) with \(u+4a<1\). The detector in Appendix A bounds \(n\) by \((\log T)^{O(1)}T^{2(u+2a)(1-s)}\). The zero-free region absorbs the logarithmic factors as in that appendix. \hyperref[from-zeros-to-short-prime-counts]{Zero counts and (A.1)} · \hyperref[zeros-near-one]{Estimate near one} · \hyperref[bib-chen]{Chen--Gupta--Li, Theorem 1.2}

The explicit-formula error divided by \(h\) is \(O_\chi(T^{1-u}(\log T)^2/h)=o(1)\) uniformly for \(T^\eta/2\le h\le(2T)^\eta\). The fixed-progression estimate (A.2), Appendix B and the singular-series truncation in the representation-count proof therefore give \[\fitmath{e_\eta(T):=\sup_{\substack{T^\eta/2\le h\le(2T)^\eta\\ h\ {\rm integer}}}
 \frac1T\sum_{\substack{T<N\le4T\\N\ {\rm even}}}
 \left|\frac{\log T}{K_h}G(N;h)-\mathfrak S(N)\right|^2=o(1).}\] One may split \((T,4T]\) into its two dyadic intervals. The translated windows lie inside \([T/2,4T+2]\) for large \(T\), and \(h(\log T)^2=o(T)\) throughout the displayed range. \hyperref[appendix-b-the-sieve-comparison]{Sieve comparison}

On the even integers in \((T,4T]\), put \(F_T(N)=\sup_{T\le Z\le 2T}|(\log Z/K_{h_Z})G(N;h_Z)-\mathfrak S(N)|^2\). Set \(F_T=0\) elsewhere. To take this supremum, partition \([T,2T]\) into \(O(1/\varepsilon)\) intervals of length at most \(\varepsilon T\) for fixed \(0<\varepsilon<1\). On each interval bracket \(h_Z\) by its two endpoint cutoffs. Their prime counts \(K_h\) have ratio \(1+O_\eta(\varepsilon)+o(1)\) by the prime number theorem. Monotonicity of \(G\) bounds the absolute error throughout the interval by a constant times the two endpoint errors at normalization \(\log T\), plus \(O_\eta(\varepsilon+o(1))\mathfrak S(N)\). Bound the maximum of the squared endpoint errors by their sum. The squared singular-series term is common to all brackets. Its dyadic mean is bounded, so \(T^{-1}\sum F_T\ll_\eta e_\eta(T)/\varepsilon+\varepsilon^2+o(1)\). Letting \(T\to\infty\) and then \(\varepsilon\downarrow0\) gives \(\sum F_T=o(T)\).

For uniform integrability, sieve the two forbidden residues \(0,N\bmod\ell\) among the possible small summands through \(h\), for primes \(\ell\le h^{1/20}\). The two-shift sieve in Appendix B with interval length \(h\) gives \(G(N;h)\ll \mathfrak S(N)h/(\log h)^2\) uniformly for even \(T<N\le4T\) and all cutoffs above. Indeed the local product is \(\ll\mathfrak S(N)/(\log h)^2\), the sieve remainder is \(O(\sqrt h\log h)\), and at most \(O(h^{1/20})\) small primes have to be restored. Thus \(F_T\ll_\eta\mathfrak S^2\) on its support. Expanding the fourth power of the divisor product gives \(\sum_{T<N\le4T,\ 2\mid N}\mathfrak S(N)^4\ll T\), since the local factors of the mean are \(1+O(\ell^{-2})\). Consequently \(\sum F_T^2=O_\eta(T)\) and \(\sum F_T^{3/2}=o(T)\) by Cauchy--Schwarz. \hyperref[appendix-b-the-sieve-comparison]{Two-shift sieve} · \href{https://doi.org/10.1007/s00209-024-03601-w}{Gorodetsky, Lemma 1.4}

For nonnegative \(F\) of finite support put \(MF(n)=\sup_{k\ge1}k^{-1}\sum_{j=1}^k F(n+j)\). For each \(n\) with \(MF(n)>\lambda>0\), choose one witnessing interval \([n,n+k]\). Select disjoint intervals in decreasing order of length. Every discarded interval lies in the triple enlargement of one selected interval, and each selected interval contains mass greater than \(\lambda(k+1)/2\). Hence \(\#\{MF>\lambda\}\le 6\sum F/\lambda\). Apply this weak bound at level \(\lambda/2\) to \(F1_{F>\lambda/2}\) and integrate against \((3/2)\lambda^{1/2}\,d\lambda\) to obtain \(\sum(MF)^{3/2}\ll\sum F^{3/2}\).

For every real \(X\) and \(Y\ge2\), the integers in \((X,X+Y]\) form a string of \(k\ge2\) consecutive integers after \(\lfloor X\rfloor\), at least \(k/3\) of them even. Its even mean of \(F_T\) is at most \(3MF_T(\lfloor X\rfloor)\). Hölder\textquotesingle s inequality gives the two asserted limits. A superlevel set of \(MF_T(\lfloor X\rfloor)\) at a threshold tending sufficiently slowly to zero works for real and integer starts alike. Chebyshev\textquotesingle s inequality within each block and \(\mathfrak S(N)\ge2C_2\) give the uniform relative asymptotic.

For the pair moment, the singular-series divisor count gives \(Y^{-1}\sum_{N\in I_e}\mathfrak S(N)^2=C+o(1)\) when \(Y/(\log X)^2\to\infty\). The diagonal and translation errors are \(O_\eta((\log X)/K_{h_X}+h_X(\log X)^2/Y)\) in the stated range. There is a different short-length limit for this statistic. If \(2\le y(T)=o(\log T)\), the starts whose block of length \(y(T)\) contains a prime have measure \(O((y(T)+1)T/\log T)=o(T)\), also in counting measure on integer starts. On every other start \(M(X;h_X)=0\) simultaneously for \(2\le Y\le y(T)\), since every prime-pair count contributing to \(M\) requires a prime in the block.

Finally set \(T=X\). Restricting the nonnegative dyadic sum to \((X,X+Y]\) costs \(O(X/Y)\) in its mean. Choose \(\omega_\eta\to\infty\) slowly enough that \(\omega_\eta(X)(e_\eta(X)+X^{\eta-1}(\log X)^2)\to0\). This also bounds the pair-moment boundary error on the prescribed longer blocks.

\subsubsection*{Smaller summands on every prescribed longer block}\label{smaller-summands-on-every-prescribed-longer-block}

\textbf{Corollary.} Fix \(d\) in one of the following ranges and let \(\eta_0\) be the corresponding lower endpoint. For every fixed \(\eta_0<\eta<1-d\) and every prescribed \(X^{1-d}\le Y\le X\), the Goldbach representation asymptotic holds outside \(o(Y)\) even integers at \(h=\lfloor X^\eta\rfloor\), and \(M(X;h)=C+o(1)\).

\textbf{Table 2.} Lower endpoints for the summand exponent on longer prescribed blocks. Each row requires \(\eta>\eta_0\).

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
\(d\) & Shortest block & \(\eta_0\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0<d\le3/40\) & \(X^{1-d}\) & \(2/15+(13/9)d\) \\
\(1/10\) & \(X^{9/10}\) & \(3/10\) \\
\(1/8\) & \(X^{7/8}\) & \(1/3\) \\
\(1/5\) & \(X^{4/5}\) & \((79-8\sqrt{19})/125=0.3530304676\ldots\) \\
\end{longtable}\endgroup
}

For a longer \(Y\) in the same row the upper restriction on a fixed \(\eta<1\) can be relaxed to \(\lfloor X^\eta\rfloor(\log X)^2=o(Y)\). The first row gives \(37/180\) on \(X^{19/20}\) and \(29/120\) on \(X^{37/40}\). Gafni and Tao obtain the corresponding coefficient \(9/13\) in the exponent of the dyadic exceptional set for ordinary prime windows near \(2/15\). Here the estimate is a mean square in each fixed reduced progression inside the prescribed block. \hyperref[ref-5]{{[}8, §3{]}}

\textbf{Proof.} Put \(U=1-\eta_0\) and choose \(1-\eta<u<U\) sufficiently close to \(U\). Each row has \(u+d<1\). In (A.1) the unit-interval zero count gives \(m\ll_\chi X^d\log X\). On successive strips with endpoints \(1/2,7/10,4/5,1\), bound the total count by \(n\ll_{\chi,\epsilon}X^{u A(s)(1-s)+\epsilon}\), with \(A(s)=3/(2-s),15/(3+5s),3/(3s-1)\) respectively. The first and last are the Ingham and Huxley bounds. In the middle, take fixed conductor and \(q_1=q\) in the first estimate of Chen--Gupta--Li\textquotesingle s Theorem 1.2. The four height exponents there are \(3(1-s)/(1+s)\), \(3(1-s)/(2s)\), \((18-20s)/6\) and \(15(1-s)/(3+5s)\). The last dominates on this strip. The third comparison reduces to \((10s-6)^2\ge0\). Zeta is included via the principal character modulo three. \hyperref[bib-chen]{Chen--Gupta--Li, Theorem 1.2 and (1.4)--(1.5)}

For the first row, the global count and the trivial local count suffice up to \(s=41/50\). Indeed \(g(s)=(1-s)(2-UA(s))\) decreases up to \(7/10\) and is concave on the next two strips. At \(7/10\) we have \(g(7/10)=d\). At \(4/5\) the margin is \(g(4/5)-d=1/35-(8/21)d\), which vanishes at \(d=3/40\). At \(41/50\), the inequality \(g(41/50)\ge d\) follows by checking \(d=0,3/40\), since the difference is affine in \(d\). For the second row the same check suffices up to \(s=5/6\). For the third row \(d=1/8\), \(U=2/3\). On \(1/2\le s\le7/10\) the margin \(g(s)-d=2(1-s)^2/(2-s)-1/8\) is at least \(9/65-1/8=7/520\). Lowering the height to \(u\) makes the endpoint inequalities strict.

For the higher strips choose the Mellin detector separately at each lower strip edge \(s\). Write \(V=X^v\) and \(r=2s-1\). The fixed-character Weyl bound makes its shifted integral negligible if \(rv>u/3\). A detecting polynomial of length \(X^\nu\), with \(\nu\le v+o(1)\), then supplies both counts. We may raise that polynomial to different powers in the global and local estimates. In the last two rows one can also use \(v=u/2\) and the fourth and second moments on the integral branch. At \(d=1/5\) the limiting constraint comes from the crossing of the mean-value and Guth--Maynard bounds at global power two with the diagonal term at local power one. Writing \(x=1-s\), its height condition is \(40x^2+(12-50u)x+4u>0\). The larger root of its discriminant in \(u\) is \((46+8\sqrt{19})/125\). The proof covers the other lengths and real parts by inequalities on closed rectangles. The estimates near one absorb the logarithmic losses, and \(h(\log X)^2=o(Y)\) gives the sharp pair moment. \hyperref[certifying-the-longer-blocks]{Certificate for Table 2} · \hyperref[ref-20]{Petrow--Young, Theorem 1.1}

\section*{What holds at the logarithmic cutoff}\label{what-holds-at-the-logarithmic-cutoff}

\textbf{Theorem 2 (logarithmic cutoffs on prescribed blocks).} Fix \(17/30<\theta\le1\), put \(Y=X^\theta\) and \(H=\lfloor L^2\rfloor\), and take all odd primes through an integer \(3\le h=h(X)\le H\) (use the integer part of a real cutoff). Suppose \(h/(L\log L)\to\infty\). Put \(\mu_h=K_h/L\) and \[\fitmath{a_\theta=\max\{\theta/4,(7\theta-2)/16\}.}\] For every \(0\le t_X=o(\mu_h)\), on every prescribed block, \[\fitmath{\liminf_{X\to\infty}\frac{\#\{N\in I_e:G(N;h)>t_X\}}{|I_e|}
 \ \ge a_\theta,\qquad
 \limsup_{X\to\infty}M(X;h)\ \le \frac{C}{a_\theta}.}\] At \(\theta=3/4\) the two bounds are \(13/64\) and \(64C/13\). At \(\theta=1\) they are \(5/16\) and \(16C/5\). The second branch for \(a_\theta\) improves the first by \((3\theta-2)/16\) when \(\theta>2/3\). For example, \(t_X=\sqrt{\mu_h}\) tends to infinity. At \(H\), reducing the moment bound in Theorem 2 from \(C/a_\theta\) to \(C\) would give density one by Proposition C.1. \hyperref[appendix-c-the-logarithmic-proportion-and-the-prime-pair-criterion]{Proof of the proportion and the density-one criterion}

\textbf{Corollary 2.1 (fixed positive thresholds).} At \(H=\lfloor L^2\rfloor\) put \(\mu=K_H/L\). For every sufficiently large \(X\), the percentages of even integers in the indicated block satisfying the three strict inequalities exceed the entries in the corresponding row.

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
Block & \(G(N;H)>\mu/200\) & \(G(N;H)>\mu/2\) & \(G(N;H)>\mu\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((X,X+X^{3/4}]\) & \(20.29696\%\) & \(18.41443\%\) & \(15.71735\%\) \\
\((X,2X]\) & \(31.22538\%\) & \(28.69790\%\) & \(24.95414\%\) \\
\end{longtable}\endgroup
}

The proof uses the distribution of the prime counts among the reduced classes of a fixed modulus. \hyperref[three-positive-thresholds]{Proof for the three thresholds}

\textbf{Proposition 3 (critical cutoff).} On blocks of length \(X^{3/4}\), the scale for a positive lower proportion is already \(L\log L\). At \(h=\lfloor cL\log L\rfloor\) every fixed \(c>0\) gives a positive lower proportion, and for \(h=o(L\log L)\) the represented fraction tends to zero. At \(h=\lfloor cL\log L\rfloor\) the unrepresented fraction has a positive lower bound depending on \(c\). Even at \(H=\lfloor L^2\rfloor\), every common list of at most \(CL\) small prime summands misses a positive fraction for each fixed \(C\). Consequently density one on these blocks requires \(h/(L\log L)\to\infty\). \hyperref[smaller-cutoffs-and-the-scale-for-a-positive-proportion]{Lower bound for representations} · \hyperref[critical-misses]{Positive unrepresented fraction}

Chirre and Hagen\textquotesingle s Theorem 1 gives, under RH, at least one sum of two unrestricted odd primes in every interval \((x,x+123\log^2 x]\) for \(x\ge2\). In the estimates here, \(H=\lfloor L^2\rfloor\) bounds the smaller summand of each representation, and the even totals range over a block of length \(X^{3/4}\). \hyperref[ref-3]{{[}6{]}}

\section*{Prime pairs with prescribed changes modulo a fixed integer}\label{prime-pairs-with-prescribed-changes-modulo-a-fixed-integer}

Consider two representations \[\fitmath{N=p+q,\qquad N+2=p'+q',\qquad d=p'-p,\qquad q'-q=2-d.}\] We match the two small primes \(p,p'\le h\). The following result specifies the possible residue classes of their displacement. The modulus is fixed as \(X\) grows. Both the displacement and the representations can depend on \(N\).

\textbf{Corollary (prescribed displacements).} Fix an integer \(M\ge1\) and \(37/100<\eta<3/4\). Put \(h=\lfloor X^\eta\rfloor\) and \(B=h/(L\log h)\). Apart from \(o_{M,\eta}(Y)\) even \(N\) in each block, the following holds simultaneously for all residues \(s\bmod M\). If there is an \(a\bmod M\) with \[
\gcd\big(a(N-a)(a+s)(N+2-a-s),M\big)=1,                         \tag{1}
\] then there are \(\gg_{M,\eta} B^2\) ordered pairs of representations with \(p\equiv a\), \(p'\equiv a+s\bmod M\) for \textbf{each} such \(a\). One can require \(d\ne0\) and obtain \(\gg_{M,\eta} B\) distinct displacements with \(|d|<h\). Conversely, when (1) has no solution, a representation of the prescribed kind requires one of the four primes to divide \(M\). Such endpoints number \(O_M(Y/L)\) in the whole block.

Two consequences describe the role of \(3\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For \(s=0\), the fraction of even starts admitting a nonzero multiple of \(M\) as the displacement tends to \(1\) if \(3\nmid M\) and to \(2/3\) if \(3\mid M\). In the latter case \textbf{every} start \(N\equiv2\bmod6\) fails the small-to-small match, for all large \(X\). This conclusion on the excluded class is pointwise.
\item
  For any fixed even \(M\), take \(s=-2\) for \(N\equiv2\bmod6\) and \(s=+2\) for the other two even classes. Apart from \(o_{M,\eta}(Y)\) starts, the changes can be taken in the form \((-2+kM,4-kM)\) in the first class and \((2+kM,-kM)\) in the other two. For example, \(M=30\) and \(h=\lfloor X^{3/8}\rfloor\) suffice. Prescribing \(k=0\) would require additional prime-pair estimates.
\end{enumerate}

For a numerical example of the second consequence, take \(X=10^6\), \(h=177\) and \(M=30\). The move \[\fitmath{1{,}000{,}004=151+999{,}853\ \longrightarrow\ 89+999{,}917=1{,}000{,}006}\] changes the summands by \((-62,+64)\). This is the choice \(k=-2\) in the class \((-2,4)\bmod30\).

The fixed-class estimate used below holds for every exponent pair in Table 1.

\textbf{Proof of the residue-class count.} Let \(G_a(n)\) restrict the small prime in \(G(n;h)\) to \(p\equiv a\bmod M\). We prove that, outside one set of \(o_{M,\eta}(Y)\) even \(n\), \[
G_a(n)\gg_M B\qquad\text{whenever }\gcd(a(n-a),M)=1.                \tag{2}
\] Fix \(w\) larger than every prime factor of \(2M\), put \(W=\prod_{\ell<w}\ell\) over primes and \(Q=\operatorname{lcm}(W,M)\). Replace the small-prime weight \((\log h)1_{\mathbb P_{\rm odd}}(u)\) on \([1,h]\) by \((W/\varphi(W))1_{(u,W)=1}\). Call their difference \(f\), extended by zero outside \([1,h]\). The sifted comparison continues to hold after restricting both weights to \(u\equiv a\bmod M\). Indeed, writing \(f_a=f1_{u\equiv a\bmod M}\), the Fourier transform of \(f_a\) is an average of \(M\) translates of \(\widehat f\) on \(\mathbb R/\mathbb Z\) with coefficients of modulus \(1/M\). Hence \(\|\widehat f_a\|_4\le\|\widehat f\|_4\) and \(\|f_a\|_2\le\|f\|_2\). These are precisely the two bounds used in that comparison, since \(\sum_d|\sum_u f_a(u+d)\overline{f_a(u)}|^2=\|\widehat f_a\|_4^4\). Its diagonal cost \(O(L\log h/h)\) tends to zero. Thus the mean square of the difference of the two restricted convolutions, after multiplication by \(L/h\), has limit superior \(O(w^{-\delta})\) for some \(\delta>0\). Here and below mean square uses \(Y^{-1}\sum_{n\in I_e}\). \hyperref[appendix-b-the-sieve-comparison]{Sifted comparison and convolution proof} · \hyperref[ref-18]{{[}27, Theorem 1.3(ii){]}}

For fixed \(w,M\), apply the backward prime-window estimate in each reduced class modulo \(Q\) to the large summand. The normalized restricted sifted convolution differs in mean square by \(o_{w,M}(1)\) from \[\fitmath{F_{w,a}(n)=\frac{W}{\varphi(W)\varphi(Q)}
  \#\{b\bmod Q:(b,Q)=1,\ b\equiv n-a\bmod M,\ (n-b,W)=1\}.}\] There are finitely many classes, even though the permissible classes depend on \(n\). \hyperref[from-zeros-to-short-prime-counts]{Fixed-conductor window estimate (A.2)}

For the simpler choice \(\eta=2/3\), the fixed-progression prime number theorem of Perelli--Pintz--Salerno already gives the required window asymptotic at every endpoint. The smaller example \(\eta=3/8\) uses the mean-square estimate in the power-cutoff proof. \hyperref[ref-17]{{[}22, theorem on p. 530{]}}

For \(\gcd(a(n-a),M)=1\), the Chinese remainder theorem gives \[\fitmath{F_{w,a}(n)=\frac{M}{\varphi(M)^2}
 \prod_{\substack{\ell\mid W\\\ell\nmid M}}
 \frac{\ell(\ell-|\{0,n\}\bmod\ell|)}{(\ell-1)^2}.}\] Every even \(n\) satisfying \(\gcd(a(n-a),M)=1\) has \(F_{w,a}(n)\ge c_M\), where one may take \[\fitmath{c_M=\frac{M}{\varphi(M)^2}\prod_{\ell>2\ {\rm prime}}
 \left(1-\frac1{(\ell-1)^2}\right)>0.}\] Indeed the factor at \(2\), when present, is \(2\). A deficient value \(G_a(n)<c_M B/2\) costs at least \(c_M^2/4\) in the squared difference of \(G_a/B\) from \(F_{w,a}\). First let \(X\to\infty\), then \(w\to\infty\), and take the union over the fixed \(M\) classes. This proves (2).

Apply (2) at \(n=N,N+2\), omitting at most two boundary integers to keep both in \(I\). For each admissible \(a\) there are \(\gg_M B\) independent choices at each end. For each first prime \(p\), at most one choice of \(p'\) gives \(d=0\). Different choices of \(p'\) give different \(d\). Since \(B\to\infty\), both lower bounds follow. If all four primes are coprime to \(M\), taking \(a=p\bmod M\) proves necessity in (1). A fixed prime divisor of \(M\) used as a summand forces a specified translate of \(N\) to be prime, accounting for \(O_M(Y/L)\) starts by Brun--Titchmarsh.

\textbf{Proof of the consequences.} For each prime \(\ell\mid M\), (1) asks for an \(a\) outside \(\{0,N,-s,N+2-s\}\bmod\ell\). Every \(\ell\ge5\) leaves a choice. At \(2\) an odd \(a\) works for even \(s\). At \(3\), when \(s=0\) the forbidden residues fill the field exactly for \(N\equiv2\bmod3\). When \(s=-2\) and \(N\equiv2\bmod3\) one can take \(a=1\). When \(s=2\) and \(N\equiv0,1\bmod3\) one can take \(a=2\). Lift the choices to prime powers and combine them by the Chinese remainder theorem.

For the pointwise exclusion, if \(3\mid M\) and \(p'\equiv p\bmod M\) with \(p'\ne p\), neither prime can be \(3\). The two large complements exceed \(3\). At \(N\equiv2\bmod6\), the two old primes must both be \(1\bmod3\) and the two new primes must both be \(2\bmod3\). Thus a nonzero displacement divisible by \(3\) is impossible. Exactly one third of the even starts lie in this class up to an \(O(1)\) counting error. This finishes the proof.

Bauer and Wang study Goldbach representations with summands in prescribed classes for large moduli. Our displacement corollary fixes the modulus and counts ordered pairs of representations at \(N\) and \(N+2\) with the change between their small summands in a prescribed class. \hyperref[ref-1]{{[}2{]}}

\section*{An unrestricted comparison modulo six}\label{an-unrestricted-comparison-modulo-six}

If the summands may have any size, a nonzero displacement divisible by \(6\) works at a fraction \(2/3+O(1/L)\) of all even starts in every block. Among starts \(N\equiv2\bmod6\) the number of successes is asymptotic to \(Y/L\).

For the first assertion, Grimmelt\textquotesingle s Theorem 1.1 with \(A=2\) gives representations at both \(N\) and \(N+2\) except at \(O(Y/L^2)\) starts. Apply it to the block and its translate, each of length \(Y\). Exclude the \(O(Y/L)\) starts at which \(N-3,N-1,N/2\) or \((N+2)/2\) is prime. Every remaining row uses distinct primes exceeding \(3\). For \(N\equiv0\bmod6\), the old row has a prime \(1\bmod3\) and both new primes are \(1\bmod3\). Match the old prime to a different new prime in that class. For \(N\equiv4\bmod6\) both old primes are \(2\bmod3\) and one new prime is \(2\bmod3\). Again a distinct match exists. Each match gives a nonzero multiple of six. For \(N\equiv2\bmod6\) the old and new residue classes are disjoint. \hyperref[ref-9]{{[}12, Theorem 1.1{]}}

More precisely, at a represented \(N\equiv2\bmod6\), \(N\ge14\), a nonzero multiple of six works \textbf{if and only if} \(N-3\) or \(N-1\) is prime. Necessity follows from the disjoint residues unless a row uses \(3\). If \(N-3\) is prime, match the ordered rows \((N-3,3)\to(5,N-3)\), with displacement \(8-N\). If \(N-3\) is composite and \(N-1\) prime, match any old row \((p,q)\) to \((N-1,3)\), with displacement \(q-1\). The two tests \(N-3\) and \(N-1\) count primes in classes \(5\) and \(1\bmod6\), respectively, each contributing \((1+o(1))Y/(2L)\). Their overlap is \(O(Y/L^2)\) by the upper-bound sieve for twins. The missing old representations cost \(O(Y/L^2)\) by Grimmelt. This proves the second assertion. \hyperref[ref-17]{{[}22, theorem on p. 530{]}} · \hyperref[ref-7]{{[}10, Lemma 1.4{]}}

\section*{Large prime factors of the complements}\label{large-prime-factors-of-the-complements}

Keep \(H=\lfloor L^2\rfloor\), \(P=P_H\), \(K=|P|\), and \(Y=X^{3/4}\). For each \(N\in I_e\) we have a nonzero integer with a size estimate independent of any primality test,

\[\fitmath{F(N)=\prod_{p\in P}(N-p),\qquad
\log F(N)=KL+O\bigl(K(Y+H)/X\bigr)=KL+o(1).}\]

Let \(Q\) be the product of the primes in \((X-H,X+Y]\). A prime \(q\mid Q\) divides \(N-p\) if and only if \(q=N-p\), since \(0<N-p<2q\) for large \(X\). Different \(p\) give different complements. Thus \(B_N=\gcd(F(N),Q)\) is the product of the prime complements and its number of distinct prime factors equals \(G(N;H)\). The following estimate locates prime factors of \emph{composite} complements on almost every even endpoint.

\textbf{Proposition.} For any function \(1\le\omega(X)\le L\) tending to infinity, put \(z=X^{3/8}L/\omega(X)\). Apart from \(o(Y)\) even \(N\) in each prescribed block, at least \((5/8-o(1))K\) different \(p\in P\) give a composite \(N-p\) with a prime factor \(r>z\). The factors \(r\) can be chosen distinct. Each gives \(N=p+ar\) with \(a\) odd and \(3\le a\le(X+Y)/z\).

\textbf{Proof.} Let \(m=|I_e|\), and take expectations uniformly over \(I_e\). The logarithmic contribution to \(F(N)\) from primes at most \(z\), with multiplicity, is

\[\fitmath{U_N=\sum_{r\le z,\ r\ {\rm prime}}v_r(F(N))\log r.}\]

For a prime \(H<r\le z\), the \(K\) residues of \(P\) modulo \(r\) are distinct. Let \(J_r\) indicate that \(N\) occupies one of them. Each residue modulo an odd integer \(k\) occurs \(m/k+O(1)\) times among the even endpoints. For distinct such primes \(r,s\), the Chinese remainder theorem therefore gives

\[\fitmath{\mathbb E J_r=K/r+O(K/m),\qquad
\mathbb E J_rJ_s=K^2/(rs)+O(K^2/m).}\]

Write \(S_N=\sum_{H<r\le z}J_r\log r\) and \(u=K\sum_{H<r\le z}(\log r)/r\), with the sums over primes. The diagonal terms in \(\mathbb E(S_N-u)^2\) cost \(O(K\sum_{r\le z}(\log r)^2/r)\), and each off-diagonal centered product before weighting is \(O(K^2/m)\). Consequently

\[\fitmath{\mathbb E(S_N-u)^2\ll KL^2+
    \frac{K^2}{m}\left(\sum_{r\le z}\log r\right)^2
    \ll KL^2+K^2z^2/Y,}\]

using \(\sum_{r\le z}\log r\ll z\). After division by \(K^2L^2\) the bound is \(O(1/K+1/\omega(X)^2)=o(1)\). Mertens\textquotesingle{} estimate gives \(u=K(\log z-\log H+O(1))=(3/8+o(1))KL\).

The nonnegative remainder \(U_N-S_N\) includes the first powers of odd primes at most \(H\) and all higher powers \(r^j\le X+Y\) with odd prime base \(r\le z\). Each \(N-p\) is odd. For each \(p\in P\) and each such odd prime power, the congruence \(N\equiv p\bmod r^j\) contributes \(1/r^j+O(1/m)\) to the mean. The sum of \((\log r)/r^j\) over \(j\ge2\) and primes \(r\) converges. For each base prime the weights of all rounding errors total \(O(\log(X+Y)/m)\). Thus

\[\fitmath{\mathbb E(U_N-S_N)\ll K\bigl(\log H+1+\pi(z)\log(X+Y)/m\bigr).}\]

Together the bounds give \(\mathbb E|U_N/(KL)-3/8|=o(1)\). Markov\textquotesingle s inequality gives \(U_N=(3/8+o(1))KL\) off a set of \(o(Y)\) endpoints, by taking the tolerance to zero sufficiently slowly. Each complement whose factors are all \(\le z\) contributes its entire logarithm \(L+o(1)\) to \(U_N\). There can be at most \((3/8+o(1))K\) such complements there.

It remains to remove the prime complements. Summing \(G\) first over \(p\), Brun--Titchmarsh on the shifted intervals of length \(Y\) gives \(\sum_{N\in I_e}G(N;H)\ll KY/L\). Hence \(G(N;H)\le K/\sqrt L\) off a further \(O(Y/\sqrt L)\) endpoints. At least \((5/8-o(1))K\) composite complements remain with a factor \(r>z\). A common such factor for two different \(p\) would divide their nonzero difference of magnitude less than \(H<z\). This proves the proposition.

More generally, fix \(0<\alpha\le3/8\) and take \(z=X^\alpha\). The same variance bound applies since \(z^2\le Y\), and now \(u/(KL)\to\alpha\). At almost every even endpoint, at least \((1-\alpha-o(1))K\) composite complements have a prime factor exceeding \(X^\alpha\), and one can choose a different factor for each of them. The choice \(\alpha=3/8\) puts the rounding term \(K^2z^2/m\) at order \(K^2\).

The cofactor \(a\) measures the remaining gap to Goldbach. A prime factor \(r>X^\alpha\) with fixed \(\alpha>1/2\) would be unique in its complement for large \(X\), since \(X^{2\alpha}>X+Y\). A composite complement would then have \(3\le a\le(X+Y)/X^\alpha\). For \(N>X+H\), a prime factor above \(X\) occurs in a complement exactly when that complement is prime, since \(X<N-p<2X\). With \(C_N=F(N)/B_N\) we have \(\log C_N=(K-G(N;H))L+o(1)\) uniformly. Since every prime factor of an odd composite \(N-p\) is \(\le(X+Y)/3\), \(C_N\) can also be obtained by retaining exactly the prime powers in \(F(N)\) with base at most \((X+Y)/3\). Density one for prime complements at this cutoff is equivalent to

\[\fitmath{\#\{N\in I_e:\log C_N>(K-\tfrac12)L\}=o(Y).}\]

For example, at \(X=2^{24}\) the cutoff gives \(H=276\) and \(K=57\). At \(N=16{,}778{,}072\) all 57 complements are composite and 54 have a prime factor larger than \(512=X^{3/8}\). Thus a single endpoint can exceed the \(5/8\) proportion and still have \(G=0\). An earlier divisibility criterion of Borwein, Choi, Martin and Samuels detects failure of unrestricted Goldbach via a cyclotomic factor. \hyperref[ref-2]{{[}4, Theorem 1.2{]}}

\textbf{The cost of forcing higher multiplicity.} Let \(f\in\mathbb Z[T]\) be nonzero of degree \(d\), put \(A=\max(1,\max_{N\in I_e}|f(N)|)\), and assume \(d\log(3X)+\log A=o(Y)\). Suppose \(q^b\mid f(p+q)\) for every \(p\in P\) and prime \(X<q\le X+Y-H\), for an integer \(b\ge1\). Then \(F(T)^b\mid f(T)\), where \(F(T)=\prod_{p\in P}(T-p)\). In particular every nonzero \(f(N)\) on the block has absolute value at least \(F(N)^b\).

Indeed, the product \(Q_0\) of these interior primes has \(\log Q_0\sim Y\) by the prime number theorem on the outer interval. Fix \(p\) and choose \(d+1\) consecutive even endpoints \(n_0,\ldots,n_d\) in the block, possible since \(d=o(Y)\). Interpolate \(f(p+u)\) at \(u=n_i-p\). On \(|u|=1\) each Lagrange numerator has magnitude at most \((3X)^d\), and the inverse absolute denominators sum to \(\sum_{i=0}^d 1/(2^d i!(d-i)!)=1/d!\). Cauchy\textquotesingle s bound gives every integer coefficient of \(f(p+u)\) magnitude at most \(A(3X)^d/d!<Q_0\). If the coefficients below degree \(j<b\) vanish, evaluation at \(u=q\) shows that every prime \(q\mid Q_0\) divides the coefficient at \(j\). It must vanish too, starting with \(j=0\). This gives a root of multiplicity at least \(b\) at each \(p\). \hyperref[ref-10]{{[}13, Corollary 1.3{]}}

\section*{Appendix A. Primes in backward windows}\label{appendix-a-primes-in-backward-windows}

For a numerical row \((\theta_0,u_0)\) of Table 4, put \(\eta_0=1-u_0\). We prove the fixed-modulus mean-square prime estimate for \(Y=X^\theta\) and \(h=\lfloor X^\eta\rfloor\) whenever \(\theta_0\le\theta<1\) and \(\eta_0\le\eta<\theta\). The four-fifths entry of Table 1 uses the refined exponent check in the longer-block corollary. The strict inequalities below allow a choice \(u>1-\eta\) at the lower endpoint. For \(\theta_0=3/4\) we give this choice explicitly. Powering a detecting Dirichlet polynomial to estimate its large values follows Huxley and Heath-Brown. Here we use the same original length to bound counts at two different heights. \hyperref[ref-12]{{[}15, §2, equations (4)--(8){]}} · \hyperref[ref-10]{{[}13, Theorem 1.1{]}}

\subsubsection*{From zeros to short prime counts}\label{from-zeros-to-short-prime-counts}

Fix a primitive character \(\chi\) of fixed conductor, including zeta at conductor one. Let \(T=X^u\), \(D=X^d\) with \(d=1-\theta\), and write \(\rho=\beta+i\gamma\) for its nontrivial zeros with \(|\gamma|\le T\), counted with multiplicity. In a strip \(s\le\beta\le s+e\), take any subset \(\mathcal Z\) of these zeros. Let \(n\) be its size and \(m\) its largest count on an ordinate interval of length \(D\). For each interval \(J\subset[X/2,2X]\) of length \(Y\),

\[
\frac1Y\int_J\left|\sum_{\mathcal Z} x^{\rho-1}\right|^2\,dx
\ll X^{-2(1-s)+2e}nm\log(2T). \tag{A.1}
\]

Direct integration of \(x^{\rho+\bar\rho'-2}\) over \(J\) gives the additional factor \(\min(1,D/|\gamma-\gamma'|)\), with value one for a tie. Fix \(\gamma\). On each side the interval of distances \([jD,(j+1)D)\) contains at most \(m\) ordinates and has weight at most \(1/\max(1,j)\). Summing over \(j\) and then the \(n\) choices of \(\gamma\) gives (A.1). Partition the strip according to the detecting dyadic polynomial or the remaining integral in the zero detector below. Call each such subset a family and apply the triangle inequality to their \(L^2\) norms. In (A.1) both \(n\) and \(m\) then count zeros from the \textbf{same family}. For \(\beta\le1/2+c_0\) the bound \(X^{-1+2c_0}TD\,L^{O(1)}\) suffices for small fixed \(c_0>0\), since \(u+d<1\). Here we used the standard \(O_\chi(\log(2T))\) zeros per unit interval.

It suffices to estimate \(m\) at \(d=1-\theta_0\) for the whole row. Every longer outer interval has \(X/Y\le X^{1-\theta_0}\), so the same bound majorizes its kernel in (A.1). The upper restriction \(\eta<\theta\) is used for the Goldbach endpoint error.

In the truncated explicit formula one may choose the height in \([X^u,X^u+1]\), at distance \(\gg_\chi 1/\log X\) from all \(|\gamma|\). The unit-interval zero count at both signs leaves such a point after intervals of sufficiently small total length are removed. This changes none of the exponents or the translated interval estimates.

It suffices that the sum of the norms in (A.1) be \(o(1)\). The truncated explicit formula writes the error in \(\sum_{x<n\le x+h}\Lambda(n)\chi(n)\) about \(\mathbf1_{\chi=1}h\) as \(-\int_0^h\sum_\rho (x+t)^{\rho-1}\,dt+O_\chi(XL^2/T)\). Take \(u>1-\eta\), apply Jensen\textquotesingle s inequality and translate \(J\). For the backward sum at integer \(N\) take \(x=N-h-1\). Integer-length window sums are constant between successive integer starts, and enlarging the interval of integration by at most two unit intervals covers the endpoint cells. Orthogonality gives the estimate in each reduced class. Removing prime powers costs \(O(L^2(1+h/\sqrt X))\) per window, by counting spaced \(j\)th powers separately for \(j\ge2\). Replacing \(\log p\) by \(L\) costs \(O(h/\log h)\) by Brun--Titchmarsh. \hyperref[ref-16]{{[}19, Theorem 11.3{]}}

This gives (A.2) in each fixed reduced class \(a\bmod W\),

\[\fitmath{\frac1Y\sum_{N\in I}\left|\frac Lh\,\#\{N-h\le p<N:p\equiv a\bmod W,\ p\ {\rm prime}\}
                 -\frac1{\varphi(W)}\right|^2=o_W(1).}\]

Equation (A.2) holds for every fixed modulus, including prime powers in the modulus. Each character is induced from a primitive character of fixed conductor. The change in a window sum comes only from powers of the finitely many primes dividing the modulus, of total weight \(O_W(L)\) even on \([1,2X]\). The zero counts below use a fixed conductor in Huxley\textquotesingle s estimate, the fixed-character approximate functional equation and the Hurwitz zeta expansion. All three allow arbitrary fixed conductors. This gives (A.2) by orthogonality also for the least common multiples used in \hyperref[prime-pairs-with-prescribed-changes-modulo-a-fixed-integer]{the prescribed displacement theorem}.

\subsubsection*{Two counts for each detecting polynomial}\label{two-counts-for-each-detecting-polynomial}

First restrict \(1/2+c_0\le s\le 1-\delta\), with \(\delta>0\) fixed below. Set \(v=\max(d,u/2)\), \(V=X^v\), and \(Z=X^z\) for a sufficiently small fixed \(z>0\). Write \(M_Z(w)=\sum_{j\le Z}\mu(j)\chi(j)j^{-w}\) and \(c_j=\chi(j)\sum_{d\mid j,\ d\le Z}\mu(d)\). Thus \(c_1=1\), \(c_j=0\) for \(2\le j\le Z\), and \(|c_j|\le\tau(j)\), the divisor function. For \(\sigma_0<\beta\) with \(\beta-\sigma_0<1\) put \[\fitmath{I_{\sigma_0}(\rho)=\frac{1}{2\pi i}\int_{\Re w=\sigma_0-\beta}
  \Gamma(w)V^wL(\rho+w,\chi)M_Z(\rho+w)\,dw .}\] Mellin inversion and a contour shift give, for \(|\gamma|\ge L^2\), \[\fitmath{\sum_{Z<j\le VL^2}c_j e^{-j/V}j^{-\rho}
       = I_{\sigma_0}(\rho)-e^{-1/V}+O_\chi(X^{-10}).}\] The residue at \(w=0\) vanishes since \(L(\rho,\chi)=0\). The possible zeta pole at \(w=1-\rho\) is negligible by gamma decay, and exponential smoothing bounds the discarded tail. With \(\sigma_0=1/2\), one of the following holds.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A dyadic block \(F_N(\rho)=\sum_{N<j\le2N}a_j j^{-\rho}\) in \(Z<j\le VL^2\) has size \(\gg L^{-1}\), with \(a_j=c_j e^{-j/V}\) on the block and zero on any truncated part. Assign the zero to one such length \(N=X^\nu\).
\item
  The absolute value of the integral on the new line is \(\gg1\).
\end{enumerate}

There are \(O(L)\) dyadic blocks. The new line stays a fixed distance from the gamma pole, and there are \(O_\chi(L^{O(1)})\) zeros with \(|\gamma|<L^2\).

\textbf{Polynomial counts.} For \(\tau=u\) or \(d\) put \(y=k\nu\). For each fixed positive integer \(k\), the large values in this family on an interval of ordinates of length \(O(X^\tau)\) have count at most \(X^{B_k(\tau,s,\nu)+o(1)}\), where

\[
\begin{aligned}
B_k=\max\big\{2(1-s)y,\ \min\{&
 \tau+(1-2s)y,\ \tau+(4-6s)y,\\
 &\max((18/5-4s)y,\ \tau+(12/5-4s)y)\}\big\}.
\end{aligned} \tag{A.3}
\]

To check the coefficients and varying real parts, write \(j^{-\beta}=N^{-\beta}\exp(-\beta\log(j/N))\). Taylor expansion through \(\lceil L\rceil\) terms gives error \(O(X^{-10})\) even after summing coefficients, for large \(X\). Since \(\sum_{i\ge0}\beta^i/i!\le e\), one of \(O(L)\) polynomials with coefficients \(a_j(\log(j/N))^i\) has size \(\gg N^s/L\) at \(\gamma\). Raise it to the \(k\)th power. Its support is in \((N^k,(2N)^k]\) and its coefficients are bounded by the \(2k\)-fold divisor function, since \(|\log(j/N)|<1\). Split this support into \(k\) dyadic pieces and retain a piece with at least \(1/k\) of the absolute value of the sum. For fixed \(k\), the maximum of the divisor bound on this support is \(X^{o(1)}\). Dividing by it gives coefficients of magnitude at most one, a dyadic length \(M\asymp_k X^{k\nu}\), and a threshold \(V_*\ge M^s X^{-o(1)}\).

The unit-interval zero count partitions the ordinates into \(O_\chi(L)\) one-separated sets. For each Taylor index, piece, and separated set, translate the points \(-\gamma\) into \([0,T_*]\) with \(T_*\asymp X^\tau\) by twisting the coefficients by phases. Each of the following bounds for its count has a common term \(M^2V_*^{-2}\) and a factor \(T_*^{o(1)}\). Table 3 gives the additional terms and their exponents of \(X\), up to \(o(1)\), at \(y=k\nu\). \hyperref[ref-10]{{[}13, Theorem 1.1 and (1.1){]}}

\textbf{Table 3.} Large-value bounds for a polynomial of length \(M\) at height parameter \(T_*\) and threshold \(V_*\).

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Bound
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Additional terms
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Exponents
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Discrete mean value & \(T_* M V_*^{-2}\) & \(\tau+(1-2s)y\) \\
Montgomery--Halász--Huxley & \(T_* M^4 V_*^{-6}\) & \(\tau+(4-6s)y\) \\
Guth--Maynard & \(M^{18/5}V_*^{-4}\) and \(T_*M^{12/5}V_*^{-4}\) & \((18/5-4s)y\) and \(\tau+(12/5-4s)y\) \\
\end{longtable}\endgroup
}

The common exponent is \(2(1-s)y\). Taking the strongest of the three bounds gives (A.3). The Taylor indices, pieces and separated sets together cost \(O_{\chi,k}(L^2)\). Once \(z>0\) is fixed, all powers \(k\) used below lie in a finite set independent of \(X\). The divisor bound and the source estimates consequently have uniform \(X^{o(1)}\) losses on a fixed compact strip.

Use \(P_\tau=\min(\tau,\min_k B_k(\tau,s,\nu))\), taking the powers specified below. The bound \(\tau\) counts all zeros in the interval. Two classical fixed-conductor global density estimates allow us to replace \(P_u\) by its minimum with \(u(1-s)\min(12/5,3/(2-s))\). Both bound the entire zero set, hence each family. For the Ingham estimate one may specialize equation (1.4) of the preprint \emph{Large value estimates for Dirichlet polynomials with characters and zero density of Dirichlet \(L\)-functions} by B. Chen, V. Gupta and Y. C. Li (arXiv:2507.08296v2) to fixed conductor. Their \(T^\epsilon\) losses are absorbed on compact strips with strict margins. The power table uses these bounds together with (A.3). For one dyadic family (A.1) asks for the following inequality. \hyperref[ref-13]{{[}16, equation (1.1){]}} · \hyperref[bib-chen]{Fixed-modulus form of the classical Ingham estimate, equation (1.4)}

\[
P_u+\min(P_u,P_d)<2(1-s). \tag{A.4}
\]

Indeed, \(n\le X^{P_u+o(1)}\) and \(m\le\min(n,X^{P_d+o(1)})\) for the same original length \(N\). Inserting these two bounds into (A.1) gives the exponent \(-2(1-s)+2e+P_u+\min(P_u,P_d)+o(1)\). One may choose different powers for the two counts because both bounds apply to the entire family of that length. On a compact range with gap \(\Delta>0\) in (A.4), choose \(2e<\Delta/4\) and take the exponent losses smaller than \(\Delta/4\). Summing the \(O(L)\) family norms still gives \(o(1)\), since \(L^B X^{-\Delta/4}\to0\) for each fixed \(B\).

The global density bound counts zeros with \(|\gamma|\le T\) and also bounds \(m\) through \(m\le n\). An interval of length \(D\) used to define \(m\) may lie near height \(T\). The bound at height parameter \(D\) in (A.3) applies there because a translation twists the Dirichlet-polynomial coefficients by phases. Applying a zero-density bound with parameter \(D\) there would require an estimate uniform in the center of the ordinate interval.

\textbf{Integral counts.} At the critical line \(|M_Z|\le2\sqrt Z\). For \(j=2,4\) apply Hölder to the gamma integral, truncate at \(|\Im w|\le L^2\), and sum over the zeros in question. The translated integration intervals overlap \(O_\chi(L^{O(1)})\) times. For an ordinate interval of length \(H\), this bounds its count by

\[\fitmath{\ll_\chi L^{O(1)} Z^{j/2}V^{-j(s-1/2)}
\int_{\text{interval enlarged by }L^2}|L(1/2+it,\chi)|^j\,dt .}\]

The fourth moment over \(|t|\le 2T\) is \(\ll_\chi T\log^4(2T)\) by the fourth-moment theorem for a fixed primitive character, applied to \(\chi\) and \(\bar\chi\) for the two signs. \hyperref[ref-19]{{[}28, Theorem 1.1 and (1.1)--(1.3) for zeta{]}}

For the local second moment the bound is \(\ll_{\chi,\epsilon}(H+T^{1/2})T^\epsilon\) for \(H\ge D\). On a dyadic height \(T_0\) the smoothed approximate functional equation for \(L\) has two sums of lengths at most \((2+T_0)^{1/2}T^{\epsilon'}\), with rapidly decreasing tails. Take the usual Gaussian test function \(e^{w^2}\), so any zeta polar term decays rapidly at large height. The coefficients before the weight \(n^{-1/2}\) have modulus at most one, and the factor multiplying the dual sum has modulus one. The gamma-ratio bounds give total variation \(\ll_{\chi,\epsilon'}T^{\epsilon'}\) on each dyadic piece of each weight, allowing partial summation. For coefficients \(b_n\) on such a piece of length \(R\), the integral of the squared largest partial sum over an interval of length \(H\) is \(\ll(H+R)\log^{O(1)}(2R)\sum |b_n|^2\). Decompose each prefix into dyadic index intervals, apply Cauchy--Schwarz, and sum the ordinary mean-value estimates at each level. Here the squared coefficients sum to \(O(\log(2R))\) up to length \(R\). Bounded heights contribute \(O_\chi(1)\), and summing the dyadic pieces with \(\epsilon'\) sufficiently small in terms of \(\epsilon\) proves the local estimate. \hyperref[ref-14]{{[}17, Theorem 5.3 and Proposition 5.4{]}}

Use \(j=4\) globally and \(j=2\) on length \(D\). Apart from \(O(z+\epsilon)\), their exponents are at most \(u-2(2s-1)v\le2u(1-s)\) and \(v-(2s-1)v=2v(1-s)\). Hence \(u+v<1\) suffices for this family. The strict compact margins allow the choice of \(z,\epsilon\) and then the strip width \(e\).

\subsubsection*{Checking the exponents}\label{checking-the-exponents}

For \(\nu\le1/50\) use the discrete mean-value bound in Table 3 with \(k=\lceil\tau/\nu\rceil\). Since \(k\nu\ge\tau\), the exponent \(\tau+(1-2s)k\nu\) is at most \(2(1-s)k\nu\). The full bound is at most \(2(1-s)(\tau+1/50)\). The two counts satisfy (A.4) whenever \(u+d+1/25<1\). Here \(k\) is bounded in terms of \(z\) since \(\nu\ge z-O(1/L)\).

On \(1/50\le\nu\le v\) use \(1\le k\le36\). For a closed rectangle \(s_0\le s\le s_1\), \(\nu_0\le\nu\le\nu_1\), every term in (A.3) and each global density exponent decreases with \(s\). Set \(s=s_0\) and bound each linear function of \(\nu\) by its larger endpoint value. These majorants give \(P_u^+,P_d^+\). A strictly positive value of \(2(1-s_1)-P_u^+-\min(P_u^+,P_d^+)\) proves (A.4) throughout the rectangle. Start with \([1/2,97/100]\times[1/50,v]\). Bisect the longer side of each unresolved rectangle at its midpoint, choosing the \(\nu\) side in a tie. Table 4 gives the terminal counts and least lower bounds for the margin. All endpoints and comparisons are rational. The last row uses the enlarged \(v\) needed to include \(\eta=0.3701\) on the three-quarter block. \hyperref[appendix-d-exact-arithmetic-for-the-power-cutoffs]{Certificate listing}

\textbf{Table 4.} Exact lower bounds for the exponent margin on the subdivided rectangle.

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}llrl@{}}
\toprule\noalign{}
\(\theta_0\) & \(u\) & Terminal rectangles & Least certified margin \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(5/8\) & \(121/250\) & 1,319 & \(716429789/174590525440000\) \\
\(2/3\) & \(129/250\) & 1,029 & \(371/81920000\) \\
\(7/10\) & \(139/250\) & 867 & \(10976881/874184704000\) \\
\(3/4\) & \(6299/10000\) & 1,645 & \(9028549/16777216000000\) \\
\(4/5\) & \(161/250\) & 1,498 & \(179/204800000\) \\
\(3/4\) & \(62991/100000\) & 1,652 & \(20535257/107374182400000\) \\
\end{longtable}\endgroup
}

For \(s\ge97/100\) on the compact range, take \(k_\tau=\lceil\tau/((6\cdot97/100-4)\nu)\rceil\). The Huxley off-diagonal term is then nonpositive. The remaining check \((k_u+k_d)\nu<1\) is linear between jumps of these ceilings. Split \([1/50,v]\) at every interior value \(\tau/(k(6\cdot97/100-4))\) with \(\tau\in\{u,d\}\) and \(1\le k\le36\). On each piece take both ceilings at the midpoint and multiply their sum by the right endpoint. Each product is strictly below \(1\), and the interior ceilings majorize the endpoint values. The cutoff \(VL^2\) allows \(\nu\le v+o(1)\). The fixed-power minima in (A.4) are continuous, so the strict margins extend to this range. They also permit a small increase of \(u\) when \(\eta=1-u\), including the corresponding change in \(v\). For this last step fix the near-one parameters below with slack and then use uniform continuity on the remaining compact rectangle.

For the stated endpoint \(\eta=3701/10000\) there is an explicit choice \(u=62991/100000\), \(d=1/4\), \(v=u/2\). For this last row the short-polynomial and integral inequalities \(u+d+1/25<1\) and \(u+v<1\) hold. The near-one argument below permits \(a=1/100\). Thus the explicit-formula remainder divided by \(\lfloor X^{0.3701}\rfloor\) is \(O(X^{-1/100000}L^2)\) at equality.

\textbf{A second certificate for \(0.3701\).} At these \(u,d,v\), put \(Q_\tau=\min(\tau,\min_{1\le k\le36}B_k(\tau,s,\nu))\), using only the bounds in (A.3) and the trivial count. Throughout \(1/2\le s\le1\), \(1/50\le\nu\le v\), we have \[\fitmath{Q_u+Q_d\le(2-10^{-4})(1-s).}\] For each rectangle choose, at its midpoint, a minimizing bound and power for each height. Keep both choices fixed throughout that rectangle. Each term of either chosen bound has exponent \((a-bs)k\nu+c\tau\), coming from \(M^aV_*^{-b}T_*^c\). The sum of any two such exponents minus the right side is affine in each variable separately, so its maximum occurs at a corner. Checking the two chosen bounds at all four corners therefore proves the inequality throughout. Bisect a failing rectangle along its longer side (in a tie bisect the \(s\) side). Enumerating the trivial bound first, then the powers in increasing order and the three estimates in table order, gives 586 accepted rectangles with rational corners. For example, at \(s=7/10\), \(\nu=5u/18\), the mean-value bounds with powers \(3\) and \(1\) give \(20997/50000\) and \(18001/100000\), leaving \(1/20000\) below \(2(1-s)\).

Thus the polynomial families at this endpoint can also be treated using the three large-value bounds alone. On \(s\le1-\delta\) the saving is at least \(10^{-4}\delta\) on this rectangle. The short-length estimate above covers \(\nu<1/50\), and continuity covers the \(o(1)\) extension past \(v\) on the compact strip. The integral alternative and the zeros tending to the line \(\Re s=1\) still require their respective analytic estimates.

\subsubsection*{The limiting three-quarter cutoff}\label{the-limiting-three-quarter-cutoff}

Set \(d=1/4\) and \(u_0=63/100\). For any fixed \(0.62<u<u_0\) we prove (A.4). This permits \(u>1-\eta\) exactly as required for \(\eta>37/100\). The rectangle \(0.69\le s\le0.71\), \(0.17\le\nu\le0.18\) contains the equality at \((s,\nu)=(7/10,7/40)\). On its complement in \([1/2,1]\times[1/50,u_0/2]\), the corner calculation above gives \(Q_{u_0}+Q_d\le(2-10^{-4})(1-s)\). Start the same bisection with the two full-width strips below and above the rectangle and the two side strips between its \(s\) endpoints. The test accepts 513 rectangles. On the part up to \(s=0.97\) the independent interval majorants in Appendix D verify (A.4) on 1,241 rectangles, with least margin \(3/409600\). Its high-strip test handles the rest. The corner bounds are nondecreasing in the height, so the inequality persists at \(u<u_0\).

Inside the rectangle the mean-value bounds at global powers four and three have exponents \(8(1-s)\nu\) and \(u+3(1-2s)\nu\), since \(3\nu<u<4\nu\). For \(s\le7/10\) use the local mean-value bound \(d+(1-2s)\nu\). The resulting sum is at most \(d+uA/B\) with \((A,B)=(9-10s,5-2s)\), by maximizing the minimum of the two affine bounds in \(\nu\) at their intersection. For \(s\ge7/10\) the local Guth--Maynard bound is \(d+(12/5-4s)\nu\), and the global one at power three is the maximum of \(3(18/5-4s)\nu\) and \(u+3(12/5-4s)\nu\). For the first branch take its minimum with the power-three mean-value bound, and for the second take its minimum with the power-four mean-value bound. With the local term added, each minimum again has one increasing and one decreasing branch. Thus the sum is bounded by the larger of \(d+uA/B\) for the last two pairs in the table.

\textbf{Table 5.} Margins at \(u_0=63/100\) in the rectangle surrounding the equality point.

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Range & \(A\) & \(B\) & \((2(1-s)-d)B-u_0 A\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(s\le7/10\) & \(9-10s\) & \(5-2s\) & \(4(s-7/10)(s-11/10)\) \\
\(s\ge7/10\) & \(52/5-12s\) & \(4/5+4s\) & \(8(s-7/10)(23/25-s)\) \\
\(s\ge7/10\) & \(66/5-16s\) & \(39/5-6s\) & \(12(s-7/10)(s-127/200)\) \\
\end{longtable}\endgroup
}

The last column is nonnegative on each indicated part of the rectangle and \(A,B>0\). Replacing \(u_0\) by \(u<u_0\) gives a strict margin everywhere inside. The existing short-polynomial and integral estimates apply because \(u+d+1/25<1\) and \(u+u/2<1\). For fixed \(u\) the compact-strip margins absorb the \(o(1)\) extension in length, and the following near-one argument applies. At \(u=u_0\) the best exponents from (A.3) at the indicated point are \(21/50\) and \(9/50\). Their sum is exactly \(2(1-s)\).

\subsubsection*{Certifying the longer blocks}\label{certifying-the-longer-blocks}

For Table 2 put \(U=1-\eta_0\) and \(r=2s-1\). The proof of the corollary treats the low strips. On a strip where we use the Weyl bound, the shifted integral for \(V=X^v\) is \(O_{\chi,\epsilon}(X^{u/6+z/2-rv/2+\epsilon})\). Taking \(rv>u/3\) permits us to keep only the polynomial families. In a strip using the integral moments, take \(v=u/2\) with \(d\le v\) and \(u<2/3\). The global fourth moment and local second moment give a combined exponent at most \(u+u/2-3rv+O(z+\epsilon)=3u(1-s)+O(z+\epsilon)\). This is below \(2(1-s)\) on each compact strip when \(z,\epsilon\) are sufficiently small. For \(\nu\le1/50\) the discrete mean-value estimate above covers all four rows since \(u+d+2/50<1\).

For the other lengths use the three polynomial bounds (A.3) with \(1\le k\le36\) and the trivial count at each height. For the global count also allow the total density bound \(UA(s)(1-s)\) from the corollary. The following closed domains specify the finite checks.

\begin{itemize}
\tightlist
\item
  In the first row divide \([0,3/40]\) for \(d\) into fifteen equal intervals. Use \(U\) at the left end and \(d\) at the right end of each. In Weyl coordinates \(w=r\nu\) use \(1/100\le w\le U/3\). The \(s\) endpoints are \(41/50,89/100,1\) in the first row and \(5/6,17/20,89/100,1\) in the second. Smaller \(w\) gives \(\nu<1/50\).
\item
  In the third row use \(1/50\le\nu\le1/3\) with \(s\) endpoints \(7/10,4/5,13/16,5/6,89/100\). From \(89/100\) to \(1\) use the Weyl coordinates above.
\item
  In the fourth row take \(U_0=647/1000>U\) and \(1/50\le\nu\le U_0/2\). Split \([1/2,1]\) at \(7/10,18/25,77/100,4/5\). Remove the interior of the box \([18/25,77/100]\times[27/100,8/25]\), treated below.
\end{itemize}

At each rectangle midpoint choose a minimizing polynomial bound and power, or the trivial count, at each height. Also allow the trivial local bound and the global density bound with \(A(s)\) replaced by its maximum on the strip. Accept a rectangle only if one fixed choice of global and local bounds satisfies the target at all four corners. In \((s,\nu)\) the gap between the target and each sum of monomial exponents is affine in each coordinate separately. In \((s,w)\) multiply the gap by \(r\). It is affine in \(w\) and concave in \(s\) at fixed \(w\), since \((1-s)r\) is concave. When using the density bound, require its coefficient to be at most the target coefficient before this last test. Thus the corner tests suffice. Bisect the longer coordinate interval of any unresolved rectangle, using the \(s\) interval at a tie. The targets are \(2(1-s)\) up to \(s=89/100\) in the first three rows and \((2-10^{-4})(1-s)\) above that height and throughout the fourth row. The four covers have \(457,42,117,113\) terminal rectangles, respectively. The rectangle counts are reproduced by \texttt{check\_adaptive\_cutoffs.py}.

To obtain a strict inequality in the first three rows, choose \(u/U<c<1\). On a Weyl strip use \(v=cU/(3r)\) at its lower edge. On a strip where we use the integral moment bounds, \(\nu/c\le U/2+o(1)\). The polynomial exponents are homogeneous in \((\tau,\nu)\) and nondecreasing and \(1\)-Lipschitz in the height \(\tau\). Scale the witnesses at \(\nu/c\) by \(c\), then increase the local height from \(cd\) to \(d\). The resulting sum is at most \(2c(1-s)+(1-c)d+o(1)\), strictly below \(2(1-s)\) for \(s\le89/100\). Above \(89/100\) use the certified relative saving directly. On compact strips continuity absorbs the length extension \(o(1)\) and permits a sufficiently fine choice of strip width.

In the omitted fourth-row box the local power-one mean-value bound is at most \(2(1-s)\nu\), since \(\nu\ge d\). Including this local term, the global power-two diagonal gives \(6(1-s)\nu<2(1-s)\), and the Guth--Maynard height term gives \(u+(34/5-10s)\nu<2(1-s)\) at all four corners even for \(u=U_0\). The remaining alternatives are \(u+(4-6s)\nu\) and \((46/5-10s)\nu\). The first decreases and the second increases with \(\nu\). They meet at \(\nu=u/[2(13/5-2s)]\). Their common value is below \(2(1-s)\) if \(40x^2+(12-50u)x+4u>0\) for \(x=1-s\). Its discriminant \(4(625u^2-460u+36)\) is negative for \(u\) sufficiently close to \(U=(46+8\sqrt{19})/125\) from below. This proves the asserted strict threshold on \(X^{4/5}\) blocks. In every row the estimate near one below applies since \(u+d<1\).

\subsubsection*{Zeros near one}\label{zeros-near-one}

Here the factors \(X^\epsilon\) from large-value estimates would be too large. Fix \(a>0\) with \(u+d+4a<1\). For an ordinate interval of length \(O(X^\tau)\), \(\tau=d\) or \(u\), run a separate detector with \(Z_0=X^{\tau+a}\) and \(V_0=X^{\tau+2a}\). Move the line to real part \(1-\kappa\) in the \(L\)-function. For a fixed conductor \(q\), write \(L(w,\chi)=q^{-w}\sum_{b=1}^q\chi(b)\zeta(w,b/q)\). Ford\textquotesingle s Theorem 1 bounds the Hurwitz zeta function after subtracting \((b/q)^{-w}\), whose contribution to this finite sum is \(O_q(1)\) on the new line. Hence \(|L(1-\kappa+it,\chi)|\ll_{q,\kappa}(2+|t|)^{4.45\kappa^{3/2}}\log^{O(1)}(2+|t|)\). The modulus is fixed before \(X\) tends to infinity. Also \(|M_{Z_0}(1-\kappa+it)|\ll_\kappa Z_0^\kappa\). \hyperref[ref-4]{{[}7, Theorem 1{]}}

For \(\beta\ge1-\delta\) the exponent of the integral is at most

\[\fitmath{-a\kappa+(\tau+2a)\delta+4.45u\kappa^{3/2}.}\]

Choose \(\kappa>0\) small enough and then \(0<\delta<\kappa/2\) small enough that this is strictly negative for both \(\tau\). For the Table 1 example \(\eta=0.3701\), one can take \(a=1/100\), \(\kappa=10^{-6}\) and \(\delta=10^{-9}\), giving an exponent below \(-6\cdot10^{-9}\) for both heights. The contour stays away from the gamma pole. For \(|\gamma|\ge L^2\) the preceding Mellin identity with \(Z_0,V_0,\sigma_0=1-\kappa\) shows that the sum over \(Z_0<j\le V_0L^2\) equals \(-e^{-1/V_0}+o(1)\). Its absolute value is at least \(1/2\) for large \(X\), so one of its dyadic blocks has magnitude \(\gg1/L\).

The disk mean-value inequality at radius \(1/L\), followed by the ordinary mean-value estimate on each dyadic polynomial, gives a count

\[\fitmath{\ll_\chi L^{O(1)}\big(1+X^\tau Z_0^{1-2s}+V_0^{2-2s}\big)
\ll_\chi L^{O(1)}X^{2(\tau+2a)(1-s)} .}\]

Indeed the disks overlap \(O_\chi(L)\) times and \(j^{1/L}\) is bounded throughout. On a dyadic block of length \(R\), the squared coefficients sum to \(O(R\log^3(2R))\). Within the disks \(\Re w\ge s-1/L\), so the mean-value bound costs at most \(L^{O(1)}(X^\tau+R)R^{1-2s}\) per block. Use \(R\gg Z_0\) in the first term and \(R\ll V_0L^2\) in the second, then sum the \(O(L)\) blocks. The low zeros fit in the logarithmic term.

Apply the two counts to (A.1) on strips of width at most \(1/L\). The exponent remaining is \(-2(1-u-d-4a)(1-s)\). Khale\textquotesingle s Theorem 1.1 gives the Vinogradov--Korobov region for characters of modulus \(q\ge3\) at \(|t|\ge10\). The principal character modulo \(3\) gives the same region for \(\zeta\), since \(1-3^{-w}\) is nonzero there. The finitely many zeros at bounded height stay a positive distance from \(\Re s=1\) for each fixed conductor. Thus each occupied strip has \((1-s)L\gg_\chi (L/\log L)^{1/3}\). The resulting exponential saving absorbs every fixed power of \(L\) and the sum of the \(O(L)\) norms. \hyperref[ref-15]{{[}18, Theorem 1.1{]}}

\section*{Appendix B. The sieve comparison}\label{appendix-b-the-sieve-comparison}

Fix \(0<\kappa\le1\). Let \(X^\kappa\le Y\le X\), with integer \(h=o(Y)\) tending to infinity, and \(4\le w\le\sqrt{\lambda}\) with \(\lambda=\log h\). Use the functions \(A\) and \(f\) from the proof of Theorem 1. For a real finitely supported function \(v\) on the integers put \(C_v(d)=\sum_j v(j)v(j+d)\). On \([1,h]\) the normalized Gowers norm satisfies \[\fitmath{\sum_d C_v(d)^2=\frac{2h^3+h}{3}\|v\|_{U^2[h]}^4}\] when \(v\) is extended by zero. Tao and Teräväinen\textquotesingle s estimate for the von Mangoldt function \(\Lambda\) minus the weight \(D_W1_{(\cdot,W)=1}\) on \([1,h]\) bounds its \(U^2[h]\) norm by \(O(\lambda^{-c}+w^{-c})\) for some \(c>0\). To replace \(\Lambda\) by \(\lambda1_{P_h}\), write \(r=\lambda1_{P_h}-\Lambda\) on this interval. For \(i=1,2\) we have \(\sum|r|^i\ll h/\lambda\). Indeed, below \(\sqrt h\) the trivial bound suffices. Above \(\sqrt h\), summing \((\log(h/p))^i\) on dyadic prime ranges gives \(O(h/\lambda)\) by Chebyshev\textquotesingle s bound, and proper prime powers contribute \(O(\sqrt h\,\lambda^{i+1})\). Young\textquotesingle s convolution inequality gives \(\sum_d C_r(d)^2\le\|r\|_1^2\|r\|_2^2\). Thus, decreasing \(c\) if necessary, \(\|f\|_{U^2[h]}\ll\lambda^{-c}+w^{-c}\). \hyperref[ref-18]{{[}27, Definition 1.1 and Theorem 1.3(ii){]}}

Expanding the square over all integer endpoints gives \(\sum_n|(A*f)(n)|^2=\sum_d C_A(d)C_f(d)\). The diagonal is \(O_\kappa((Y/L)h\lambda)\) by Brun--Titchmarsh, the prime number theorem on \([1,h]\), and \(D_W\le w\). For even \(0<|d|<h\), the two-shift upper-bound sieve on the interval of length \(Y+h\) gives \[\fitmath{C_A(d)\ll_\kappa \frac{Y}{L^2}D(|d|),\qquad
D(k)=\prod_{\substack{\ell\mid k\\ \ell>2,\ \ell\ {\rm prime}}}\frac{\ell-1}{\ell-2}.}\] To apply Gorodetsky\textquotesingle s rough-number estimate to prime pairs, take an interval of length \(Z=Y+h\), shifts \(0,|d|\), sieve limit \(y=Z^{1/20}\) and parameter \(u=10\) in \hyperref[ref-7]{{[}10, Lemma 1.4{]}}. Its remainder is at most a constant times \(\sum_{m\le y^u}\tau(m)\ll\sqrt Z\log Z\). For even \(d\), the local product is \(\ll D(|d|)/(\log y)^2\) by Mertens\textquotesingle{} theorem. A prime at most \(y\) in either position adds at most \(O(y)\) pairs. The same calculation with \(Z=H\) bounds \(r_H(d)\) in Appendix C. In the large-prime interval, \(\log(Y+h)\asymp_\kappa L\) uniformly for \(X^\kappa\le Y\le X\). This gives the asserted uniform constants in Brun--Titchmarsh and the pair bound above.

Odd \(d\) give zero. Expanding \(D(k)^2\) as a divisor sum gives \(\sum_{k\le h}D(k)^2\ll h\), since \(\prod_{\ell>2}(1+(D(\ell)^2-1)/\ell)\) converges. Cauchy--Schwarz in \(d\) now bounds the off-diagonal sum by \(O_\kappa((Y/L^2)h^2\|f\|_{U^2[h]}^2)\). Restriction to the even endpoints in \(I\) and division by \(Yh^2/L^2\) give the asserted bound. \hyperref[ref-7]{{[}10, Lemma 1.4{]}}

\protect\phantomsection\label{translated-small-summand-windows}{}

\textbf{Corollary (representation counts on shorter blocks).} Fix \(0<\theta\le1\), \(0<\eta<\min(1,3\theta)\), \(Y=X^\theta\) and \(h=\lfloor X^\eta\rfloor\). Suppose the backward-window mean square in the proof of Theorem 1 holds for every fixed \(W\) and reduced class. Then on every prescribed block \[\fitmath{\|(L/K_h)G-\mathfrak S\|_I=o(1),\qquad E(X;h)=o(Y).}\] The window hypothesis holds unconditionally for \(\eta>17/30\), by the fixed-modulus short-interval prime number theorem in Appendix C applied to length \(h\) at each endpoint. It holds under Dirichlet GRH for \(\eta>1-\theta\), by the Prachar estimate above. For example, \(Y=X^{2/5}\) and \(h=\lfloor X^{3/5}\rfloor\) give the representation asymptotic unconditionally. For the rows of Table 1 with \(\theta\ge5/8\) the representation asymptotic consequently extends from the stated lower cutoff to every fixed \(\eta<1\). The definition of \(M(X;h)\) moves all the large-prime intervals back to \(I\). Its identification in Theorem 1 uses \(hL^2=o(Y)\).

\emph{Proof.} Choose \(\eta/3<\xi<\min(\theta,\eta)\) and let \(T=\lfloor X^\xi\rfloor\). Partition \([h/L^4,h]\) using tiles of length \(T\) with a common origin modulo \(T\). On each dyadic scale \(Z\) of the tile starts, \(Z^{1/3+\delta}\le T\le Z^{1-\delta}\) for some fixed \(\delta>0\). Fix \(w\) and \(B=6\). Theorem 1.3(i) of Matomäki, Radziwiłł, Shao, Tao and Teräväinen gives \(\|\Lambda-\Lambda_w\|_{U^2(s,s+T]}\le o_{w\to\infty}(1)\) outside a set of real starts \(s\in[Z,2Z]\) of measure \(O_{\delta,B}(Z(\log Z)^{-B})\), for \(Z\) sufficiently large in terms of \(w\). Here \(\Lambda_w=D_W1_{(\cdot,W)=1}\), with the prime cutoff chosen to match \(W\). The dyadic exceptional measures sum to \(O(hL^{-B})\). Averaging the grid origin uniformly in \([0,T)\) therefore gives a grid on which bad full tiles have total length \(O(hL^{-B})\). The outer block stays fixed throughout. \hyperref[bib-mrstt]{Matomäki et al., Theorem 1.3(i)}

For a good tile \(J\), let \(f_J=(\Lambda-\Lambda_w)1_J\) and let \(A_J\) indicate primes in the interval of possible differences \(I-J\), of length \(Y+T+O(1)\asymp Y\). In the expansion of \(\sum_n|(A_J*f_J)(n)|^2\) from Appendix B, the diagonal is \(O_{W,\theta}(YTL)\) by Brun--Titchmarsh and \(|f_J|\ll_W L\). For even \(0<|d|<T\) the prime-pair sieve gives \(C_{A_J}(d)\ll_\theta YD(|d|)/L^2\). The translated \(U^2\) identity and \(\sum_{d\le T}D(d)^2\ll T\) give \[\fitmath{\|A_J*f_J\|_I=O_{\theta,W}((T/L)\sqrt{L^3/T})
                       +O_\theta((T/L)\|f_J\|_{U^2(J)}).}\] The second term has a constant independent of \(W\). Sum the norms by the triangle inequality. Good tiles have total length at most \(h\). On the bad tiles, the two end fragments and \([1,h/L^4]\), the pointwise error is \(O_W(L(hL^{-B}+T+h/L^4))=o(h/L)\). Thus \((L/h)\|A*(\Lambda-\Lambda_w)\|_I\) has upper limit tending to zero with \(w\), where the small-summand weights are restricted to \([1,h]\).

Proper prime powers contribute \(O(\sqrt h\,L^2)=o(h/L)\) per endpoint. Below \(h/L^4\) the same trivial estimate for the discarded interval applies to \((\log h)1_{P_h}\). Above it \(\log p=\log h+O(\log L)\), so replacing the positive prime weights by \(\log h\) costs a relative \(O(\log L/L)\). The weighted convolution has bounded normalized block norm for fixed \(W\) by the preceding comparison and the window hypothesis. The model convolution is \(B_w\). The window hypothesis and the convergence of \(F_W\) to \(\mathfrak S\) proved above give both conclusions. \(\square\)

\section*{Appendix C. The logarithmic proportion and the prime-pair criterion}\label{appendix-c-the-logarithmic-proportion-and-the-prime-pair-criterion}

Take \(H=\lfloor L^2\rfloor\), \(K=|P_H|\), \(\mu=K/L\), and \(g(N)=G(N;H)/\mu\), extended by zero on odd integers. Write \(\langle v\rangle=Y^{-1}\sum_{N\in I\cap\mathbb Z}v(N)\) and let \(\mathbb E_e\) denote the mean over even endpoints. We first prove the proportion bound at this cutoff and derive the moment criterion. We then pass to smaller cutoffs in Theorem 2.

\textbf{Proposition C.1 (prime-pair criterion).} For the full set of odd primes through \(H\) and \(17/30<\theta\le1\), \(\limsup_X M(X;H)\le C\) implies \(E(X;H)=o(Y)\).

\textbf{Proof.} Fix a primorial \(W\) containing \(2\). For every residue \(a\bmod W\), \[\fitmath{\langle1_{N\equiv a\bmod W}g(N)\rangle=F_W(a)/W+o_W(1).}\] Indeed, for each reduced class \(v\) of the small prime there are \((1+o_W(1))K/\varphi(W)\) choices. When \(a-v\) is reduced, the large primes in \(I-p\) in that class number \((1+o_W(1))Y/(L\varphi(W))\) by the fixed-modulus short-interval prime number theorem. The 1984 theorem of Perelli, Pintz and Salerno covers \(\theta>3/5\), including \(\theta=3/4\). The translate by \(p\le H\) changes the count by \(O(H)=o(Y/L)\). Small primes dividing \(W\) contribute \(o_W(1)\) to the normalized mean. Counting the admissible pairs of classes gives the formula. \hyperref[ref-17]{{[}22, theorem on p. 530{]}}

For the full range \(17/30<\theta<1\), fix \(1-\theta<t<13/30\) and take \(T\asymp X^t\) in the explicit formula of Appendix A with window length \(Y\). The normalized remainder is \(O_W(X^{1-t-\theta}L^2)=o(1)\). At fixed \(W\), Theorem 1.2 of Chen, Gupta and Li bounds the number of character zeros with \(\beta\ge s\) and \(|\gamma|\le T\) by \(O_{W,\epsilon}(T^{(30/13)(1-s)+\epsilon})\) for \(1/2<s<1\). Every fixed modulus is \(T\)-smooth for large \(T\). In the normalized absolute sum each zero contributes \(O(X^{\beta-1})\). Choose \(c_0>0\) with \(t+c_0<1/2\). The zeros with \(\beta\le1/2+c_0\) contribute \(O_W(X^{t-1/2+c_0}L)\). On any compact strip \(1/2+c_0\le s\le1-\delta\) the exponent \((1-s)((30/13)t-1)\) is strictly negative, so finitely many sufficiently thin strips and a sufficiently small \(\epsilon\) give \(o(1)\). \hyperref[bib-chen]{Chen--Gupta--Li, Theorem 1.2, fixed-modulus specialization}

For the remaining strip apply the global count in Appendix A, ``Zeros near one'', at height exponent \(t\) with \(2(t+2a)<1\). In a strip of width \(1/L\) starting at \(s\) its contribution is \(\ll_W L^{O(1)}X^{-(1-2(t+2a))(1-s)}\). The fixed-conductor zero-free region there absorbs the logarithmic factors and the sum over strips. Orthogonality and removal of prime powers now give the required asymptotic \(Y/(\varphi(W)L)\) in each reduced class. At \(\theta=1\) the ordinary fixed-modulus prime number theorem suffices.

Set \(C_W=W^{-1}\sum_{a\bmod W}F_W(a)^2=\prod_{\ell\mid W}(1+(\ell-1)^{-3})\) and \(b_*=2C_2\). The pair-count identity of Theorem 1 still has error \(O(L/K+HL^2/Y)=o(1)\) here. Expanding the square and using the local means gives \[\fitmath{\langle(g-F_W)^2\rangle=M(X;H)-C_W+o_W(1).}\] Each even zero contributes at least \(b_*^2\) to the unnormalized sum. If \(\limsup_X M(X;H)\le C\), first taking \(X\to\infty\) for fixed \(W\) and then letting \(W\) include all primes proves \(E(X;H)=o(Y)\). The required upper bound at \(H\) remains open.

\textbf{A positive majorant.} Start with \(Y=X^{3/4}\). Fix \(0<\sigma<3/16\), put \(R=X^\sigma\), and take real smooth \(\chi\) supported on \([-1,1]\) with \(\chi(0)=1\). Put \(c_\chi=\int_0^1|\chi'(t)|^2\,dt\) and let \(\mu_{\rm Mob}\) denote the Möbius function. Define \[\fitmath{\nu(n)=\frac{\log R}{c_\chi}
 \left(\sum_{d\mid n}\mu_{\rm Mob}(d)\chi\left(\frac{\log d}{\log R}\right)\right)^2,
\qquad U(N)=\frac1K\sum_{p\in P_H}\nu(N-p).}\] Every prime in the large-summand range has weight \(\log R/c_\chi\). Consequently \(0\le(\sigma/c_\chi)g\le U\). For distinct \(p,p'\in P_H\) the average \(\langle\nu(N-p)\nu(N-p')\rangle\) is \(\mathfrak S(|p-p'|)+o(1)\) uniformly, and \(\langle\nu(N-p)^2\rangle\ll_\chi\log R\). To see the interval dependence, expand the four divisor sums. Each compatible system of congruences has rounding error at most one, so the total normalized error is \(O_\chi(R^4\log^2 R/Y)=o(1)\). After this rounding step, the divisor sum in Green and Tao\textquotesingle s (D.4) is independent of the interval length and start. The two translates coincide modulo precisely the primes dividing \(p-p'\). Their local-density calculation with powers \((2,2)\) gives the singular series, with sieve factor \(c_\chi\) for each square. Its error is \(O_\chi((\log R)^{-1/20}\exp(O_\chi(\sum_{\ell\mid p-p'}\ell^{-1/2})))\) over primes \(\ell\). The sum is \(O(\sqrt{\log(2H)})\), so the error tends to zero uniformly. The single form with power four gives the stated diagonal bound. \hyperref[ref-8]{{[}11, Lemma D.2 and equation (D.4){]}}

To average the singular series write \(\mathfrak S(d)=b_*D(d)\) for even \(d>0\), with \(D\) as in Appendix B. For each fixed odd squarefree \(k\), the fraction of ordered distinct small primes \(p,p'\) with \(k\mid p-p'\) tends to \(1/\varphi(k)\). Truncating the product for \(D\) at \(z\) and expanding gives limiting mean \(b_*\prod_{2<\ell\le z}(1+1/((\ell-1)(\ell-2)))\). The omitted tail in the mean is \(O(\sum_{\ell>z}\ell^{-2})\). Indeed, the two-prime sieve gives \(r_H(d)\ll K^2D(d)/H\), deletion of the large factors loses at most a fraction \(\sum_{\ell\mid d,\ell>z}1/(\ell-2)\), and \(\sum_{d\le H,\ell\mid d}D(d)^2\ll H/\ell\) by the divisor bound of Appendix B and \(D(\ell m)\le D(\ell)D(m)\). Multiplying the truncated factors into \(b_*=2C_2\) and letting \(z\to\infty\) gives \(C\). Since \((\log R)/K=o(1)\), the diagonal vanishes after averaging over \(p,p'\), and \(\langle U^2\rangle\to C\).

\textbf{Counting the represented endpoints.} In a fixed reduced class modulo \(W\), the mass of one square \(\nu\) on \(I-p\), divided by \(Y\), tends to \(1/\varphi(W)\) uniformly for \(p\le H\). Apply the same one-form calculation to \(Wm+v\) on an interval of length \(Y/W+O(1)\). The rounding bound is uniform in the interval start. The factors at primes dividing \(W\) multiply to \(W/\varphi(W)\). The total mean is \(1+o(1)\), so positivity leaves \(o(1)\) mass in the other classes. Averaging over the small primes now gives \(\langle1_{N\equiv a\bmod W}U(N)\rangle\to F_W(a)/W\) by the same count of admissible classes as for \(g\). Hence \(\langle(U-F_W)^2\rangle\to C-C_W\).

On the even classes \(F_W\ge b_*>0\) and \(\mathbb E_e(g/F_W)\to1\). For \(S=\{N\in I_e:G(N;H)>t_X\}\) with \(0\le t_X=o(\mu)\), the complement contributes \(o(1)\) to this last mean. Sum the majorant divided by \(F_W\) over \(S\) and bound the contribution of \(U-F_W\) by Cauchy--Schwarz. This gives \[\fitmath{\frac{\sigma}{c_\chi}\le
\liminf_{X\to\infty}\frac{|S|}{|I_e|}+\frac{\sqrt{2(C-C_W)}}{b_*}.}\] Let \(W\) increase. On \([0,1]\) one may choose \(-\chi'\) to approximate the constant \(1\) in \(L^2\), with integral \(1\) and support in \((0,1)\), then extend \(\chi\) smoothly to the left. Thus \(c_\chi\) tends to \(1\). Letting \(\sigma\) increase to \(3/16\) gives the first bound on this block. The fraction \(3/16\) comes from the restriction \(4\sigma<3/4\) when estimating the four divisor sums by absolute rounding errors.

For \(Y=X^\theta\) the same rounding error is \(O_\chi(X^{4\sigma-\theta}L^2)\). Taking any \(0<\sigma<\theta/4\) and using the local means just proved gives a limiting lower fraction of at least \(\theta/4\) for every fixed \(17/30<\theta\le1\).

\protect\phantomsection\label{long-block-sieve}{}

\subsubsection*{Correlations of the squared sieve weight on longer blocks}\label{correlations-of-the-squared-sieve-weight-on-longer-blocks}

\textbf{Proposition C.2 (uniform correlation).} Let \(8/9<\theta\le1\), \(Y=X^\theta\), \(0<\sigma<(4\theta-2)/7\) and \(R=X^\sigma\). Use the weight \(\nu\) defined above with fixed \(\chi\). Uniformly for \(X/2\le x\le2X\) and all nonzero even integers \(k\) with \(|k|\le H\), \[
 \frac1Y\sum_{x<n\le x+Y}\nu(n)\nu(n+k)=\mathfrak S(|k|)+o(1).
 \tag{S0}
\] In particular \(x=X-p\), \(k=p-p'\) gives the required correlation at all distinct small primes. On a dyadic block the divisor cutoff can be any fixed power strictly below \(X^{2/7}\). The crossover at \(\theta=8/9\) is where \((4\theta-2)/7=\theta/4\).

\textbf{Proof.} For \(4\sigma<\theta\) the rounding estimate above applies. In the full stated range the strict margins are \(7\sigma<4\theta-2\) and \(3\sigma<\theta\). Expand \(\nu(n)=\sum_{m\mid n}\beta_m\), where \([r,s]\) denotes the least common multiple and \[\fitmath{\beta_m=\frac{\log R}{c_\chi}
 \sum_{[r,s]=m}\mu_{\rm Mob}(r)\mu_{\rm Mob}(s)
 \chi\!\left(\frac{\log r}{\log R}\right)\chi\!\left(\frac{\log s}{\log R}\right).}\] Thus \(\beta_m\) is supported on squarefree \(m\le R^2\) and \(|\beta_m|\ll_\chi(\log R)3^{\omega(m)}\). Walker\textquotesingle s Proposition 2.1, based on the trilinear estimate of Bettin and Chandee, applies to general bounded divisor coefficients at level \(z\). Its error \(O_\epsilon(\|\beta\|_\infty^2 X^{47/74+\epsilon}z^{53/74})\) saves a power on a dyadic interval for \(z=R^2\) if \(\sigma<27/106\). Here the factorization of \(m\) in the displayed sum allows a larger level. \hyperref[bib-walker]{Walker, Propositions 1.2 and 2.1} · \hyperref[bib-bc]{Bettin and Chandee}

We first estimate the sum weighted by \(\varpi((n-x)/Y)\). For the sharp interval take smooth majorants and minorants of \(1_{(0,1]}\) by convolving intervals enlarged or reduced by \(\rho=L^{-4}\) with a nonnegative smooth kernel of integral one supported in \([-\rho,\rho]\). Both have common compact support, mass \(1+O(\rho)\) and derivatives of order \(j\) bounded by \(O_j(L^{4j})\). All estimates below use only finitely many such bounds at each fixed power saving. They also hold when \(x\) is moved by \(O(H)\), as required by reciprocity.

For coprime squarefree moduli \(a,b\) multiplied by \(d\mid k\) with \((ab,d)=1\), writing \(n=daj\) imposes \(j\equiv-(k/d)\bar a\bmod b\). Poisson summation on this progression, divided by \(Y\), has zero-frequency term \((\int\varpi)/(dab)\). Its sum over the moduli is \((\int\varpi)(\mathfrak S(|k|)+o(1))\) by the complete-density calculation for the two translates in the paragraph ``A positive majorant''. This density is independent of the interval start and length. Each nonzero frequency \(l\) has factor \[\fitmath{\frac{\beta_{da}\beta_{db}}{dab}\,
 \widehat\varpi\!\left(\frac{lY}{dab}\right)
 e\!\left(-\frac{lx}{dab}-\frac{k}{d}\frac{l\bar a}{b}\right),
 \qquad e(u)=\exp(2\pi i u).}\] Group \(a\asymp A_0\) and \(b\asymp B_0\) in dyadic ranges. On ranges with \(A_0<B_0\), Bezout reciprocity \(\bar a/b+\bar b/a\equiv1/(ab)\bmod1\) rewrites the exponential as \(e(-l(x+k)/(dab)+(k/d)l\bar b/a)\) with \(x\) replaced by \(x+k\), the two moduli interchanged and \(k\) replaced by \(-k\). Thus we may assume \(B_0\le A_0\).

\textbf{Factoring the larger modulus.} Fix \(d\le H\) and one of the \(3^{\omega(d)}\) factorizations \(d=d_1d_2d_3\) in \([d_1q_1d_3q_3,\,d_2q_2d_3q_3]=da\), where \(a=q_1q_2q_3\) has pairwise coprime squarefree factors satisfying \(d_1d_3q_1q_3\le R\) and \(d_2d_3q_2q_3\le R\). Place \(q_1\) and \(q_2q_3\) in dyadic shells and label the smaller shell \(f_1\asymp F_1\) and the larger \(f_2\asymp F_2\), so \(F_1\le F_2\le R\) and \(F_1F_2\asymp A_0\ge B_0\). We may impose \(q_1\le R\) and \(q_2q_3\le R\) separately, since the two smooth cutoffs already vanish outside those ranges. Fourier inversion of \(\chi\) separates the two weights. The factor for \(q_1\) is a power of modulus one, and the factors for \(q_2,q_3\) remain in one coefficient indexed by \(q_2q_3\). The coprimality of \(q_2\) and \(q_3\) is imposed inside that coefficient, whose magnitude is divisor-bounded. A smooth dyadic cutoff on \(a/A_0=(f_1f_2)/A_0\) separates by Mellin inversion with bounded total weight. Restrictions of coprimality to \(d\) factor over the two indices. Expanding \(1_{(f_1,f_2)=1}=\sum_{\delta\mid(f_1,f_2)}\mu_{\rm Mob}(\delta)\) with \(f_i=\delta u_i\) sets \(a=\delta^2u_1u_2\), where \(u_i\asymp U_i=F_i/\delta\) and \((\delta u_1u_2,b)=1\).

Fix \(\varepsilon'>0\) sufficiently small and fix the sign and dyadic range \(|l|\asymp J\). Ranges with \(J>X^{\varepsilon'}dF_1F_2B_0/Y\) contribute \(O(X^{-2})\) by rapid decay of \(\widehat\varpi\), so \(dF_1F_2B_0\gg YX^{-\varepsilon'}\) on surviving shells. Since \(d\le H\), factors \(d^{O(1)}\) are absorbed in \(X^{O(\varepsilon')}\) below. Write \(\alpha_1(u),\alpha_2(v)\) for the two separated divisor coefficients with \(u=u_1\), \(v=u_2\). Absorb the dyadic cutoffs in the weights. Up to the factors already separated, the shell sum is \[\fitmath{\sum_{\substack{u,b\\(\delta u,b)=1}}
 \frac{\alpha_1(u)\beta_{db}}{d\delta^2ub}
 \sum_{\substack{v,l\\(v,b)=1}}
 \frac{\alpha_2(v)}{v}
 \widehat\varpi\!\left(\frac{lY}{d\delta^2uvb}\right)
 e\!\left(-\frac{lx}{d\delta^2uvb}-\frac{k}{d}\frac{l\overline{\delta^2uv}}b\right).}\] The restrictions from \(d\) are included in the corresponding coefficients. Insert smooth nonnegative bumps on \(u_1\asymp U_1\), \(b\asymp B_0\) and apply Cauchy--Schwarz over \((u_1,b)\) with \((b,\delta)=1\). The outer squared norm with \(1/(d\delta^2u_1b)\) is \(O_\chi(X^{\varepsilon'}/(\delta^3F_1B_0))\). The cutoffs on \(u_1,b\) can be enlarged to smooth majorants here because the inner square is nonnegative, retaining \((u_1,b)=1\) for Poisson summation. Inside the square expand over \((u_2,l)\) and \((u_2',l')\). For \(lu_2'=l'u_2\), set \(u_2=\gamma w\), \(u'_2=\gamma w'\) with \((w,w')=1\). Then \(l=jw\) and \(l'=jw'\) for an integer \(j\), giving \(O(J/W_2)\) nonzero choices for \(j\) when \(\gamma\asymp G_0\) and \(w,w'\asymp W_2=F_2/(\delta G_0)\). Counting \(O(G_0W_2^2)\) triples, \(O(U_1B)\) outer indices with \(U_1=F_1/\delta\), \(B=B_0\), and the inner weights \(O(\delta^2/F_2^2)\) shows that these pairs contribute \(O(X^{2\varepsilon'}J/(\delta^3F_2))\) to the squared block sum, with exponent at most \(3\sigma-\theta+3\varepsilon'<0\).

\textbf{Off-diagonal indices.} For the remaining pairs write \(u_2=\gamma w\), \(u'_2=\gamma w'\) with \((w,w')=1\), and \(\Delta=lw'-l'w\ne0\). Fix shells \(\gamma\asymp G_0\), \(w,w'\asymp W_2=F_2/(\delta G_0)\), \(|\Delta|\asymp D_{\Delta}\ll JW_2\). The individual level is \(q=\delta^2\gamma ww'\asymp Q_0=F_2^2/G_0\). Write \(m_0=|k|/d\), \(B=B_0\). In the following displays \(\ll_\star\) allows a factor \(O_{\chi,\theta,\sigma,\varepsilon'}(X^{O(\varepsilon')})\), including the fixed powers of \(L\) from the cutoff derivatives. Split all signed indices into positive and negative ranges.

The lengths used in the second Poisson summation can be read from the following relations.

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Index
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Dyadic size
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Restriction
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Outer factor \(u_1\) and modulus \(b\) & \(U_1=F_1/\delta\), \(B=B_0\) & \(B\ll F_1F_2\), \(F_1\le F_2\le R\) \\
Common divisor \(\gamma\) and coprime factors \(w,w'\) & \(G_0\), \(W_2=F_2/(\delta G_0)\) & \(1\le G_0\ll F_2/\delta\) \\
Determinant \(\Delta\) and level \(q\) & \(D_\Delta\), \(Q_0=F_2^2/G_0\) & \(1\le D_\Delta\ll JW_2\), \(\delta^2\mid q\) \\
\end{longtable}\endgroup
}

\textbf{Poisson summation and the frequency ranges.} With \(S(a,c;b)=\sum_{v\bmod b}^{*} e((av+c\bar v)/b)\), Poisson summation on each unit class of \(u_1\bmod b\) gives \[
 \sum_{(u,b)=1}\mathcal W(u)
 e\!\left(-\frac{x\Delta}{dqub}-\frac{k}{d}\frac{\Delta\overline{qu}}b\right)
 =\frac1b\sum_{h_1\in\mathbb Z}S\big(h_1,-(k/d)\Delta\bar q;b\big)
 \int_0^\infty \mathcal W(u)\,
    e\!\left(-\frac{h_1u+x\Delta/(dqu)}b\right)du .                 \tag{S1}
\] Here \(\mathcal W\) contains the smooth cutoffs, is supported on \(u\asymp U_1\), and has scaled derivatives of each fixed order bounded by a fixed power of \(L\). The identity uses \((b,q)=1\) and \(l\overline{\delta^2u_2}-l'\overline{\delta^2u'_2}\equiv\Delta\bar q\bmod b\). The Fricke matrix \(q^{-1/2}\left(\begin{smallmatrix}0&-1\\q&0\end{smallmatrix}\right)\) gives \(S_{\infty,0}(h_1,n;b\sqrt q)=S(h_1,n\bar q;b)\) with \(n=-(k/d)\Delta\). Differentiating the phase gives \(h_1=x\Delta/(dqu^2)\) at a stationary point. There \(h_1n\) has sign \(-\operatorname{sgn}k\). Thus at stationary frequencies the \(K\)-Bessel transform occurs for \(k>0\) and the \(J\)-Bessel transform, including the holomorphic spectrum, for \(k<0\). In the low phase range both signs of \(h_1n\) are retained. For a negative first index use \(S(-a,-c;b)=S(a,c;b)\) and then select the kernel according to the sign of \(h_1n\). \hyperref[bib-pascadi]{Kuznetsov formulas and normalization}

Put \(K_0=xD_{\Delta}/(dU_1Q_0B)\), \(T_0=1+K_0\) and \(H_*=BT_0/U_1\). Since \(D_{\Delta}\ll JW_2\) and \(J\ll_\star d F_1F_2B/Y\), we have \(T_0\ll_\star X/Y\). Integration by parts restricts nonzero frequencies to dyadic shells \(|h_1|\asymp H_1\) with \(1\ll H_1\ll_\star H_*\). Use the actual \(H_1\) in the Kuznetsov argument scale \[\fitmath{y_0=\frac{4\pi\sqrt{m_0 D_{\Delta} H_1}}{B\sqrt{Q_0}}.}\] Indeed \(D_{\Delta}/(dU_1Q_0B)=K_0/x\) and \(H_1\ll_\star BT_0/U_1\) give \(y_0^2\ll_\star |k|K_0T_0/X\ll_\star X/Y^2\).

\textbf{Coefficient norms.} For fixed \(\gamma,w,w'\), write \(a_\Delta\) for the sum of the separated, divisor-bounded \((l,l')\) weights with determinant \(\Delta\). The index \(n\) is supported at the distinct multiples \(|n|=m_0|\Delta|\). For a fixed \(\Delta\ne0\), put \(r=lw'\) so that \(r-\Delta=l'w\). Both are nonzero. There are \(O(JW_2)\) choices for \(r\) and \(O(X^{\varepsilon'})\) factorizations of the two integers. For fixed coprime \(w,w'\), the admissible \(l\) lie in a single class modulo \(w\), so \(|a_\Delta|\ll_\star 1+J/W_2\). Consequently the two squared coefficient norms, summed over the triples in this shell, are bounded by \[
 A_\Delta=G_0 W_2 J D_{\Delta}(1+J/W_2),\qquad A_{\rm freq}=G_0 W_2^2 H_1                  \tag{S2}
\] up to \(\ll_\star\). The second estimate counts \(O(G_0W_2^2)\) triples with \(O(H_1)\) frequency indices each. Each level \(q\) arises from \(O_\varepsilon(X^\varepsilon)\) triples by the divisor bound. For \(h_1=0\) the Ramanujan sum gives \(\sum_{b\asymp B}(b,m_0|\Delta|)/b\ll_\star1\). Integration by parts restricts \(|\Delta|\ll_\star1+dU_1Q_0B/X\). For each fixed \(\gamma\) and nonzero \(\Delta\), the factorization of \(r\) and \(r-\Delta\) above gives \(O(JW_2 X^{\varepsilon'})\) quadruples \((w,w',l,l')\). Summing that bound over the retained determinants gives a contribution to the squared block sum of size \[\fitmath{\ll_\star \frac{J}{\delta^3BF_2}\left(1+\frac{dU_1Q_0B}{X}\right)
 \ll_\star \delta^{-3}\left(\frac RY+\frac{R^6}{XY}\right).}\] Both terms save a power since \(6\sigma-\theta-1<(17\theta-19)/7<0\).

\textbf{A direct proof on \((X,2X]\).} At \(Y=X\) the nonzero determinants can be estimated before the Poisson summation in (S1). Combine the original factors as \(\Psi_x(z)=\widehat\varpi(z)e(-xz/Y)\). Since \(x/Y\asymp1\), its logarithmic derivatives have rapid decay with constants at most powers of \(L\). In the expanded square, take partial Mellin transforms in \(|l|/J,|l'|/J,u_2/U_2,u_2'/U_2\). The signs are fixed in each shell. The remaining weight \(\psi(b,u_1)\) has compact dyadic support and bounded scaled derivatives up to powers of \(L\). These bounds have arbitrary decay in the four Mellin frequencies by integration by parts. Thus (S2) applies to the separated coefficients of the sums \[\fitmath{\sum_{n,q}a_{n,q}\!\sum_{\substack{b,u_1\\(qu_1,b)=1}}
 \psi(b,u_1)\,e\!\left(\frac{n\overline{qu_1}}b\right),
 \qquad n=-(k/d)\Delta,\quad |n|\asymp m_0D_{\Delta} .}\] Sum one sign of \(n\) at a time, using conjugation for the negative sign. Apply Deshouillers--Iwaniec\textquotesingle s Theorem 12 in the corrected form of Bombieri, Friedlander and Iwaniec, Lemma 2.1. Its five lengths \((C_{\rm DI},D_{\rm DI},N_{\rm DI},R_{\rm DI},S_{\rm DI})\) are \((B,U_1,m_0D_{\Delta},Q_0,1)\) up to fixed constants. The coefficient norm is \(\ll_\star\sqrt{A_\Delta}\), including the divisor-bounded multiplicity at a fixed level. The Mellin powers have absolute value one and the counting proof of (S2) applies after pooling. \hyperref[bib-di]{Deshouillers--Iwaniec, Theorem 12} · \hyperref[bib-di-correction]{Corrected Kloosterman-fraction bound, Lemma 2.1}

Here \(N_{\rm DI}\ll Q_0\) since \(m_0D_{\Delta}/Q_0\ll_\star R^3/X=o(1)\) on choosing \(\varepsilon'\) sufficiently small. Also \(1\ll U_1\ll B\), since \(F_1F_2B\gg_\star X\) and \(3\sigma<1\). The square of the theorem\textquotesingle s factor is \[\fitmath{\ll B(Q_0+N_{\rm DI})(B+Q_0U_1)+B^2 U_1\sqrt{(Q_0+N_{\rm DI})Q_0}
       +U_1^2N_{\rm DI}Q_0
 \ll U_1Q_0(B+\sqrt{BQ_0})^2 .}\] Multiplying its square root by the coefficient norm and by the outer and inner weights \(1/(\delta F_1BF_2^2)\) bounds the contribution to the \textbf{squared} shell sum. With \(D_{\Delta}\ll JW_2\) and \(1+J/W_2\ll_\star \delta G_0\) this bound is \[\fitmath{\ll_\star\frac{1}{\delta^2\sqrt{G_0}}
 \left(\frac{J}{\sqrt{F_1}}+\frac{JF_2}{\sqrt{F_1B}}\right)
 \ll_\star\frac{R^{7/2}}{\delta^2\sqrt{G_0}\,X}.}\] The last step uses \(J\ll_\star F_1F_2B/X\), \(B\ll F_1F_2\) and \(F_1,F_2\le R\). The zero determinant already contributes \(\ll_\star J/(\delta^3F_2)\). Taking square roots leaves a harmonic sum over \(\delta\). Thus \(7\sigma/2<1\) suffices for the dyadic case of (S0). For \(8/9<\theta<1\) the phase \(xz/Y\) may grow, and we estimate (S1) as follows.

\textbf{Lemma C.2.1 (test functions for the subdyadic blocks).} In the notation of (S1)--(S2), suppose \(K_0>X^{2\varepsilon'}\). On each stationary shell the integral in (S1) supplies a factor \(U_1K_0^{-1/2}\). After separation, the regular Maass and Eisenstein transforms supply a further factor \(T_0^{-1}\) for \(|t|\asymp T_0\), up to powers of \(L\) and a rapidly decreasing factor in the separation frequencies. These bounds are uniform over the arithmetic indices in the shell. The proof below also treats the bounded, exceptional and holomorphic spectra.

\textbf{Proof.} When \(K_0\le X^{2\varepsilon'}\), (S1) has integral \(O(U_1)\) with dyadically scaled derivatives \(O_j(U_1X^{O_j(\varepsilon')})\) on the retained frequency ranges. Suppose \(K_0>X^{2\varepsilon'}\). Integration by parts discards \(h_1\Delta\le0\) and the shells outside a fixed comparison range \(|h_1|\asymp H_*\), with arbitrarily rapid decay in the phase size and in \(|h_1|U_1/B\) beyond that range. Put \(s=u/U_1\). The phase in \(e(\cdot)\) is \(-\operatorname{sgn}(h_1)K_0(\alpha s+\beta/s)\) with \(\alpha,\beta\) in fixed positive compact intervals. Write \(r=\sqrt{\beta/\alpha}\). The change of variable \[\fitmath{z=\sqrt\alpha\,\frac{s-r}{\sqrt s},\qquad
 \alpha s+\beta/s=2\sqrt{\alpha\beta}+z^2,\qquad
 \frac{dz}{ds}=\frac{\sqrt\alpha(s+r)}{2s^{3/2}}\asymp1}\] is uniform even when \(r\) crosses the support boundary. The integral becomes \(U_1 K_0^{-1/2}\) times the extracted phase \(\exp(-i\,\operatorname{sgn}(h_1)\sqrt{x/|k|}\,y)\) and a smooth amplitude, where \(y=4\pi\sqrt{m_0|\Delta h_1|}/(b\sqrt q)\). Indeed, after the change the amplitude is \(K_0^{1/2}\int A(z)e(-\operatorname{sgn}(h_1)K_0 z^2)\,dz\). In each shell \(K_0\) is fixed. Derivatives in the scaled arithmetic parameters act only on the smoothly extended \(A\). The quadratic second-derivative bound gives \(O_j(L^{O_j(1)})\) for every fixed order, including when the critical point lies outside the support.

Put \(v=y/y_0\), insert a smooth compact cutoff in \(v\) equal to one on the support, and substitute \[\fitmath{\frac bB=\frac{\sqrt{(|h_1|/H_1)(|\Delta|/D_{\Delta})(Q_0/q)}}{v}.}\] At fixed \(v\), take the Fourier transform in the logarithms of the remaining scaled arithmetic variables. Its amplitudes satisfy \[\fitmath{|\partial_v^j\widehat A_{\xi}(v)|\ll_{j,A}
 (1+|\xi|)^{-A}
 \begin{cases}X^{O_{j,A}(\varepsilon')},&K_0\le X^{2\varepsilon'},\\
               L^{O_{j,A}(1)},&K_0>X^{2\varepsilon'} .
 \end{cases}}\] This follows by integration by parts on fixed compact supports. For each \(\xi\) the two arithmetic coefficient sequences are now separate. Their common Kuznetsov test is \(\phi_\xi(y)=\widehat A_\xi(y/y_0)\) in the low range and \(\phi_\xi(y)=\widehat A_\xi(y/y_0)\exp(-i\,\operatorname{sgn}(h_1)\sqrt{x/|k|}\,y)\) in the high range. Its phase sign and \(y_0\) are fixed throughout the shell. With \(n=-(k/d)\Delta\) the sum to which the trace formula applies is \[\fitmath{\sum_{(b,q)=1}
 \frac{S_{\infty,0}(|h_1|,\operatorname{sgn}(h_1)n;b\sqrt q)}{b\sqrt q}
 \phi_\xi\!\left(\frac{4\pi\sqrt{|h_1n|}}{b\sqrt q}\right).}\] Thus the spectral transform at fixed \(\xi\) is independent of \(|h_1|\), \(\Delta\) and the individual level \(q\). \hyperref[bib-pascadi]{Pascadi, journal equations (3.24)--(3.27)}

\textbf{The Bessel transforms.} Here \(X^{-O(1)}\ll y_0\ll_\star\sqrt X/Y\). For real \(|t|\ge1\), the small-argument series of both normalized kernels in (3.18) split into terms with factors \(c_\pm(t)(y_0/2)^{\pm2it}v^{\pm2it}\). Stirling\textquotesingle s formula gives \(|c_\pm(t)|\ll |t|^{-1/2}\), and the residual power series in \((y_0v)^2\) and each fixed number of \(v\)-derivatives are uniformly bounded on the support. In the high range put \(\Lambda=\sqrt{x/|k|}\,y_0\). Then \(\Lambda^2=(4\pi)^2 K_0 H_1 U_1/B\asymp K_0^2\) on the stationary shells. The two phases in \(v\) are \[\fitmath{-\operatorname{sgn}(h_1)\Lambda v\ \pm\ 2t\log v .}\] For \(|t|\asymp K_0\) their second derivatives have magnitude \(\asymp K_0\). The integral gains \(K_0^{-1/2}\) by the second-derivative estimate. Together with \(|c_\pm(t)|\) this gives \(O_A(L^{O_A(1)}(1+|\xi|)^{-A}T_0^{-1})\). Outside that comparison range the first derivative is \(\gg K_0+|t|\), so repeated integration gives arbitrary inverse powers of \(K_0+|t|\).

For \(|t|\le1\) and \(t=i\vartheta\), \(0\le\vartheta\le1/4\), combine the two series before letting \(t\) tend to zero. The resulting kernel and its fixed \(v\)-derivatives are \(O_j((1+|\log y_0|)\max(1,y_0^{-2\vartheta}))\), with \(\vartheta=0\) for real \(t\). For holomorphic weight \(j\ge2\), the derivatives of order \(a\) of \(J_{j-1}(y_0v)\) are \(O_a((1+j)^a(C' y_0)^{j-1}/\Gamma(j))\) for a fixed \(C'\). Integration against the linear phase in the high range absorbs the polynomial factor in \(X\) by taking sufficiently many derivatives, since \(K_0>X^{2\varepsilon'}\). The factorial tail is summable over weights. In the low range the same series give \(\ll_\star1\) for the bounded regular spectrum and \(\ll_\star y_0^{-2\vartheta}\) for the exceptional spectrum. For large real \(|t|\) integration against \(v^{\pm2it}\) gives arbitrary decay beyond \(X^{O(\varepsilon')}\), with the derivative costs just displayed. The frequency integral in \(\xi\) converges in both ranges. \(\square\) \hyperref[bib-pascadi]{Pascadi, journal equation (3.18) and the two trace formulas}

\textbf{Regular spectrum.} Converting the \(1/b\) in (S1) to \(1/(b\sqrt q)\) costs \(\sqrt{Q_0}\). The outer Cauchy factor is \(\ll_\star1/(\delta^3F_1B)\), the two inner divisor weights cost \(\delta^2/F_2^2\), and the integral supplies \(U_1\). Their product with \(\sqrt{Q_0}\) is \(\mathcal P=\sqrt{Q_0}/(\delta^2 B F_2^2)\). The additional high-range factors from the integral and the transform give \(T_0^{-3/2}\), which may also be inserted in the low range at cost \(X^{O(\varepsilon')}\). At either cusp the spectral large sieve has factor \(T^2+N/q\) up to \(X^{O(\varepsilon')}\) for coefficients of length \(N\) at spectral height \(T\ge1\). Fricke conjugation identifies the cusp-\(0\) norm with one at \(\infty\). The continuous-spectrum factors \((m/n)^{-it}\) or \((mn)^{it}\) separate into the twists in the continuous large sieve. Taking the supremum of the common transform at fixed \(\xi\), applying Cauchy--Schwarz over the triples and the spectra, and using (S2) bounds the regular contribution to the \textbf{squared} block sum by \[
 \ll_\star \mathcal P T_0^{-3/2}
 \sqrt{(T_0^2+m_0D_{\Delta}/Q_0) A_\Delta\,(T_0^2+H_1/Q_0) A_{\rm freq}}.           \tag{S3}
\] Here \(m_0D_{\Delta}/Q_0\ll_\star J/(\delta F_2)\ll_\star R^3/Y\) and \(H_1/Q_0\ll_\star(\delta G_0/F_2)T_0\ll_\star T_0\). Substituting \(D_{\Delta}\ll JW_2\), \(H_1\ll_\star \delta BT_0/F_1\) and \(W_2=F_2/(\delta G_0)\) into (S3) gives \[
 \ll_\star \frac{J F_2}{\delta^{7/2}G_0^{3/2}\sqrt{F_1 B}}\,
           T_0\sqrt{1+J/W_2}.                                    \tag{S4}
\] Since \(J/W_2\ll_\star \delta G_0 R^3/Y\), \(3\sigma<\theta\), and \(B\ll F_1F_2\), we have \(1+J/W_2\ll_\star \delta G_0\) and \(JF_2/\sqrt{F_1B}\ll_\star R^{7/2}/Y\). The resulting bound is \(\ll_\star \delta^{-3}G_0^{-1}R^{7/2}X/Y^2\). \hyperref[bib-di]{Deshouillers--Iwaniec, §5} · \hyperref[bib-pascadi]{Regular spectral large sieve in Pascadi, Lemma 3.9}

\textbf{Exceptional spectrum in the low range.} For the squared norm on the \(\Delta\) side use weight \(X_1^{2\vartheta}\) with \(X_1=\max(1,cQ_0/(m_0D_{\Delta}))\). At a single level its cost is \(\ll_\star 1+m_0D_{\Delta}/Q_0\). For \(X_1>1\), choose \(c>0\) small enough that the diagonal-cusp Kloosterman side is empty, since its positive moduli are multiples of \(q\). For \(X_1=1\) use the ordinary large sieve. On the \(h_1\) side put \(X_2=\max(1,Q_0^2/H_1)\). The level-averaged inequality (3.34) of Pascadi bounds the squared norm with weight \(X_2^{2\vartheta}\) by \(\ll_\star(Q_0+H_1)H_1\). In the journal version the coefficients in (3.34) are additive characters \(e(\omega h_1)\). On a fixed dyad the separated \(h_1\)-weight is a smooth bump in \(v=|h_1|/H_1\) times \(v^{i\xi}\). Its additive Fourier transform has \(L^1\) norm \(O((1+|\xi|)^2)\) by two integrations by parts. The Mellin density of the low-range amplitude is integrable against this polynomial weight at cost \(X^{O(\varepsilon')}\), by two additional logarithmic derivatives in the \(h_1\) variable. Additive Fourier inversion and the triangle inequality in the spectral \(L^2\) space thus give the claimed total cost uniformly in the level. Dropping \(\delta^2\mid q\) and the divisor-bounded multiplicity costs at most \(\ll_\star \delta^2\) inside this second squared norm since \(G_0W_2^2=Q_0/\delta^2\) and \(H_1\ll_\star Q_0\).

Assign \(X_1^\vartheta\) and \(X_2^\vartheta\) to the two linear sums before Cauchy--Schwarz. The residual factor is at most \[\fitmath{\max\{1,y_0^{-2}/(X_1X_2)\}^{\vartheta}
 \ll_\star \max(1,B/Q_0)^{2\vartheta}\ll_\star G_0^{1/2}.}\] Here \(B\ll F_2^2\), \(Q_0=F_2^2/G_0\) and Selberg\textquotesingle s bound gives \(\vartheta\le1/4\). This cancellation uses the same \(H_1\) in \(y_0\) and \(X_2\) even when \(H_1\) is much smaller than \(H_*\). Relative to (S4) the two losses are at most \(\ll_\star \delta G_0^{1/2}\). Hence this contribution is \(\ll_\star \delta^{-2}G_0^{-1/2}R^{7/2}X/Y^2\). \hyperref[bib-di]{Selberg eigenvalue bound in Deshouillers--Iwaniec, Theorem 4} · \hyperref[bib-pascadi]{Single-level inequality (3.29) and level average (3.34)--(3.35) in Pascadi}

For \(8/9<\theta<1\) the bounds for the squared shell sum, up to \(\ll_\star\), are

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Contribution
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Bound
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Zero determinant & \(\delta^{-3}R^3/Y\) \\
Zero Poisson frequency, nonzero determinant & \(\delta^{-3}(R/Y+R^6/(XY))\) \\
Regular spectrum & \(\delta^{-3}G_0^{-1}R^{7/2}X/Y^2\) \\
Exceptional spectrum in the low phase range & \(\delta^{-2}G_0^{-1/2}R^{7/2}X/Y^2\) \\
\end{longtable}\endgroup
}

The last two terms save a fixed power because \(R^{7/2}X/Y^2=X^{(7\sigma+2-4\theta)/2}\) and \(7\sigma<4\theta-2\). Choose \(\varepsilon'\) inside this margin and the preceding diagonal and zero-frequency margins. Summing the logarithmically many shells and taking the square root gives \(O(\delta^{-1}X^{-c})\) per \(\delta\) for some \(c>0\). The sum over \(\delta\le R\) and \(d\mid k\) preserves a uniform \(o(1)\) for every nonzero even shift \(|k|\le H\).

For the diagonal the one-form estimate gives \(Y^{-1}\sum_{n\in I-p}\nu(n)^2\ll_\chi L\), so its contribution is \(O_\chi(L/K)\). Fourier inversion of \(e^t\chi(t)\) bounds the fourth power of the divisor sum by a rapidly weighted integral of the nonnegative multiplicative functions \(f_\xi(n)=\prod_{\ell\mid n}|1-\ell^{-(1-i\xi)/\log R}|^4\). Shiu\textquotesingle s short-interval bound gives their mean \(\ll L^{-1}\exp(\sum_{\ell\le3X}f_\xi(\ell)/\ell)\). Its hypotheses are uniform since \(f_\xi(\ell^j)\le16\) and \(f_\xi(n)\le16^{\omega(n)}\ll_\epsilon n^\epsilon\). Below \(R^{1/(1+|\xi|)}\) use \(f_\xi(\ell)\le[(1+|\xi|)\log\ell/\log R]^4\), and above it use Mertens\textquotesingle{} estimate. The exponential is \(O_\sigma((1+|\xi|)^{16})\), which is integrable against the Fourier weight. Multiplying by \((\log R/c_\chi)^2\) gives the asserted bound. \hyperref[bib-shiu]{Shiu, Theorem 1}

The two smooth cutoffs bound the sharp sum from below and above by positivity. Their zero modes differ from \(\mathfrak S(|k|)\) by \(O(\rho\,\mathfrak S(|k|))+o(1)=o(1)\) uniformly. Indeed \(\mathfrak S(|k|)\ll 2^{\omega(|k|)}\le |k|\le L^2\), and all off-diagonal power savings absorb the powers of \(L\) from smoothing. This proves (S0).

\textbf{Proportion and moment from the squared weight.} For the full set \(P_h\), \(\mu_h=K_h/L\to\infty\) is equivalent, in the stated range, to \(h/(L\log L)\to\infty\) by the prime number theorem. Write \(g=G/\mu_h\) and take \(U=K_h^{-1}\sum_{p\in P_h}\nu(N-p)\). The truncation of the singular series above applies as \(h\to\infty\), so its mean over distinct small primes tends to \(C\). The diagonal contributes \(O_\chi(L/K_h)=o(1)\). Consequently \(\langle U^2\rangle\to C\) by (S0) for \(8/9<\theta\le1\), and by the direct rounding estimate for \(\sigma<\theta/4\) elsewhere. The first moments in every fixed class still hold for \(g\) and \(U\): the small primes are equidistributed up to \(h\) in each fixed reduced class, the fixed-class prime counts apply on \(I-p\), and the one-form rounding error for \(U\) tends to zero since \(R^2L^{O(1)}=o(Y)\). In particular \(\langle gF_W\rangle\to C_W\) and \(\langle(U-F_W)^2\rangle\to C-C_W\). The counting inequality above, applied with \(t_X=o(\mu_h)\), gives lower proportion \(\sigma/c_\chi\) for this weight.

For its moment bound, put \(A=c_\chi/\sigma\). Since \(0\le g\le AU\) we have \(\limsup\|g\|_2\le A\sqrt C\) in the mean \(\langle\cdot\rangle\). Thus \[\fitmath{\langle g^2\rangle\le A\langle gU\rangle
 \le A\bigl(\langle gF_W\rangle+\|g\|_2\,\|U-F_W\|_2\bigr).}\] Take the upper limit in \(X\) with \(W\) fixed and then let \(W\) grow. This gives \(\limsup\langle g^2\rangle\le AC\). The pair-count identity has error \(O(L/K_h+hL^2/Y)=o(1)\). Choosing \(c_\chi\downarrow1\) and then \(\sigma\uparrow\max\{\theta/4,(4\theta-2)/7\}\) gives both bounds of Theorem 2 with \(\max\{\theta/4,(4\theta-2)/7\}\) in place of \(a_\theta\). This proves the theorem through \(\theta=2/3\) and gives \(7C/2\) at \(\theta=1\). Proposition C.3 supplies the improvement for \(\theta>2/3\).

\textbf{A prime-pair comparison.} For the same full list \(P_h\) and the hypotheses of Theorem 2, suppose that for some fixed \(\kappa>0\) one has, uniformly over the even shifts \(0<d<h\), \[
 T_X(d)\le(\kappa+o(1))\,\frac{Y}{L^2}\mathfrak S(d).
 \tag{P1}
\] Then \(\limsup M(X;h)\le\kappa C\) by averaging against \(r_h(d)\). The lower limiting fraction with \(G>t_X\) is at least \(1/\kappa\). The following argument explains how an estimate with no restriction on the residue of the large prime gives the reciprocal constant.

Fix the even primorial \(W\). For each unit \(b\bmod W\) let \(f_b(n)=(\varphi(W)L/h)\#\{q\in[n-h,n):q\ {\rm prime},\ q\equiv b\bmod W\}\). At an even \(n\equiv a\bmod W\) the quotient \((L/h)B_w(n)/F_W(a)\) is the mean of \(f_b(n)\) over the units with \((a-b,W)=1\). Within each full period of \(W\) integers freeze each \(f_b\) at the first endpoint. This changes it by \(O_W(L/h)=o(1)\) in \(L^2\). Apply Jensen to this mean and average over the even residues \(a\). Multiplication by any unit permutes these residues and the compatible units, so the aggregate weight of each \(b\) equals \(1/\varphi(W)\). Restoring the unfrozen counts in the \(L^2\) norm gives \[\fitmath{\left\|\frac{(L/h)B_w}{F_W}\right\|_{2,e}
 \le\left(\frac1{\varphi(W)}\sum_b^*\langle f_b^2\rangle\right)^{1/2}+o_W(1).}\] There are \(O(W)\) endpoints in incomplete periods and \(f_b\ll_W L\) throughout. The even-endpoint norm on the left uses the uniform probability on \(I_e\).

Expanding the right side before taking the square root gives a diagonal \(O_W(L/h)\) and, up to \(O_W(hL^2/Y)\), the sum \[\fitmath{\frac{\varphi(W)L^2}{Y h^2}
 \sum_{\substack{0<|d|<h\\W\mid d}}(h-|d|)T_X(|d|).}\] Both errors tend to zero. The triangular sum of \(\mathfrak S(|d|)\) over these multiples divided by \(h^2\) tends to \(1/\varphi(W)\), as shown in the offset calculation below. Thus (P1) bounds the squared norm by \(\kappa+o_W(1)\). Appendix B gives \(\limsup_X\|g-(L/h)B_w\|_{2,e}\ll w^{-c}\) for some \(c>0\), since \(L\log h/h\to0\), \(K_h\log h/h\to1\) and \(\|g\|_{2,e}=O(1)\) by the moment bound. Now \(F_W\ge2C_2\) on even classes and \(\mathbb E_e(g/F_W)\to1\). The contribution of \(G\le t_X\) to this mean is \(o(1)\). Apply Cauchy--Schwarz on \(G>t_X\), then let \(w\to\infty\) to obtain \(1/\kappa\).

On dyadic blocks (P1) with any fixed \(\kappa>7/2\) also follows from the classical linear sieve. Bombieri, Friedlander and Iwaniec\textquotesingle s Corollary 2 gives the constant \(7/2\) for twins. For the shifts needed here, Wu\textquotesingle s Lemma 2.7 states the progression estimate uniformly for \(|a|\le(\log X)^A\). Apply the upper sieve of Wu\textquotesingle s Lemma 2.2 to \(\{q+d:X<q\le2X,\ q\ {\rm prime}\}\) at level \(D_s=X^{4/7-\delta}\) for fixed \(0<\delta<4/7\), and sifting limit \(z=\sqrt{D_s}\), omitting primes dividing \(d\). For squarefree \(m\) composed of the sifting primes the main density is \(1/\varphi(m)\) and the error is the difference of the progression discrepancies at \(2X\) and \(X\) in the class \(-d\bmod m\). As in Wu\textquotesingle s §11, apply Lemma 2.7 at both endpoints to the remainder weights from Lemma 2.2. A weight of level \(D_s\) qualifies at the larger endpoint: any split of a larger level contains a split of \(D_s\). The factor \(1_{(m,d)=1}\) is present in Lemma 2.7 and restriction to primes below \(z\) preserves each convolution by complete multiplicativity. In the usual construction the factor composed of primes below \(u=D_s^{\eta_s^2}\) is squarefree, where \(\eta_s>0\) is the fixed sieve accuracy. Any extra nonsquarefree modulus thus has a square divisor \(\ell^2\) with \(\ell\ge u\) prime. The total error from these moduli is \(\ll_\epsilon X^\epsilon(X/u+D_s)\) by the divisor bound and the elementary discrepancy bound \(\ll (X/m)\log^{O(1)}X+1\). Indeed \(\sum_{m\le D_s,\,\ell^2\mid m}1/m\ll(\log X)/\ell^2\). This is \(o(X/L^A)\) on choosing \(\epsilon\) sufficiently small for fixed \(\delta,\eta_s\). Lemma 2.7 bounds the remaining sums by \(O_{\delta,A,\eta_s}(X/L^A)\) uniformly for \(2\le d\le H\) with \(A>3\). \hyperref[bib-lichtman]{Iwaniec\textquotesingle s sieve weights in Lichtman, (5.15)--(5.17)}

Omitting primes from the sifting set only decreases the product ratios in the dimension-one sieve hypothesis. As every prime dividing \(d\) is below \(z\), Mertens\textquotesingle{} formula gives, uniformly in these even \(d\), \[\fitmath{V_d(z)=\prod_{\substack{\ell<z\\\ell\nmid d}}
 \left(1-\frac{1}{\ell-1}\right)
 =(1+o(1))\,\frac{e^{-\gamma}\mathfrak S(d)}{\log z}.}\] Here the product runs over primes. The upper sieve function has \(F(2)=e^\gamma\), and the input mass is \(\operatorname{li}(2X)-\operatorname{li}(X)\sim X/L\). Letting the sieve approximation error and then \(\delta\) tend to zero gives the constants \(7C/2\) and \(2/7\) on \((X,2X]\). Proposition C.2 additionally evaluates the correlation of the squared weights themselves on the shorter prescribed blocks. Its uniformity concerns individual differences. The Goldbach proportions use the fixed-class distribution of \(P_h\). \hyperref[bib-bfi]{Bombieri--Friedlander--Iwaniec, Theorem 10 and Corollary 2} · \hyperref[bib-wu]{Wu, Lemmas 2.2 and 2.7 and the sieve application in §11}

\protect\phantomsection\label{dyadic-linear-sieve}{}

\subsubsection*{A linear sieve majorant on prescribed intervals}\label{a-linear-sieve-majorant-on-prescribed-intervals}

\textbf{Proposition C.3 (factorable linear sieve).} Fix \(2/3<\theta\le1\), put \(Y=X^\theta\) and \(L=\log X\). For every fixed \(0<c<(7\theta-2)/16\) there are nonnegative real weights \(\nu_X\), independent of the shift, with \(\nu_X(p)\ge cL\) for primes \(X/3<p\le4X\) and all sufficiently large \(X\). Uniformly for \(X/2\le x\le2X\) and nonzero even \(|k|\le L^2\), \[
 \frac1Y\sum_{x<n\le x+Y}\nu_X(n)\nu_X(n+k)=\mathfrak S(|k|)+o_c(1),
 \qquad \frac1Y\sum_{x<n\le x+Y}\nu_X(n)^2\ll_c L .
 \tag{S5}
\] For each fixed primorial \(W\), the mean of \(\nu_X1_{n\equiv b\bmod W}\) on these intervals tends to \(1/\varphi(W)\) in each reduced class and to zero in the other classes.

\textbf{Choice of levels.} Put \[\fitmath{a_0=(\theta+2)/8,\quad b_0=(3\theta-2)/4,\quad d_0=a_0+b_0=(7\theta-2)/8.}\] Choose \(0<\rho<\min(b_0,1/16)\) small enough that \(a=a_0-\rho\), \(b=b_0-\rho\) and \(d=a+b\) satisfy \(d>2c\). The lengths \(X^a,X^b\) split the first sieve modulus. The constraints determining the split are \(a_0+d_0=\theta\) for equal determinants and \((a_0+d_0)/2+2b_0+1=2\theta\) for the regular spectrum. At \(\theta=3/4\) the limiting split is \(11/32+1/16=13/32\). At \(\theta=1\) it is \(3/8+1/4=5/8\).

\textbf{Construction.} Put \(D=X^d,\ z=\sqrt D\), and presieve through \(w=X^\xi\). The fixed exponent \(\xi>0\) will be chosen small after the sieve accuracies. Take as sifting primes \(w<p<z\), put \(P=\prod_{w<p<z}p\) and \(V=\prod_{p\mid P}(1-1/p)\). Iwaniec\textquotesingle s upper linear sieve with well-factorable remainder gives, for fixed \(0<\eta<1/8\) and large \(X\), a weight \[
 B(n)=M+\sum_{j\mid P}\lambda(j)(1_{j\mid n}-1/j)
       \ \ge\ 1_{(n,P)=1},\qquad M=(e^\gamma+C_0\eta)V .
 \tag{S6}
\] Here \(C_0\) can be chosen independently of \(\eta,\xi\). Apply (2.4) of Wu\textquotesingle s Lemma 2.2 to a single residue \(n\) with density \(1/j\) for \(j\mid P\). One may use the two integers \(n,n+P\) with model mass two and divide by two. The remainders are then exactly the centered divisibility indicators in (S6). The dimension-one upper product bound (2.3) holds with an absolute constant by Mertens\textquotesingle{} estimate, since deleting primes only decreases each product ratio. With this absolute product constant the error inside the sieve main term is \(O(\eta+\eta^{-8}(\log D)^{-1/3})\). For each fixed \(\eta\) the second term is eventually at most \(\eta\), so a single \(C_0\) suffices. At \(s=2\) the upper sieve function is \(e^\gamma\). The coefficients are fixed by the sieve parameters, as is also explicit in Lichtman\textquotesingle s (5.15)--(5.17). Before the restriction \(j\mid P\), they are a sum of \(O_\eta(1)\) well-factorable sequences of level \(D\) and order one. For each split \(D=D_1D_2\) such a sequence is a Dirichlet convolution of two 1-bounded sequences supported through \(D_1,D_2\), respectively. The complete residue mean of \(B\) is exactly \(M\). Its divisor coefficients, including the adjusted constant at 1, are \(O_{\xi,\eta}(1)\), since \(\prod_{w<p<z}(1+1/p)\ll_\xi1\). Also \(B(n)\ll_{\xi,\eta}1\) for \(n\le4X\), which has only \(O_\xi(1)\) prime factors above \(w\), counted with multiplicity. \hyperref[bib-wu]{Wu, Lemma 2.2} · \hyperref[bib-lichtman]{Lichtman, §5.1}

For the presieve, divide the primes through \(w\) into bands \(w^{2^{-j-1}}<p\le w^{2^{-j}}\), \(j\ge0\), stopping once the upper endpoint is below two. Fix an integer \(m\ge1\). In band \(j\) take the inclusion-exclusion sum \(S_j(n)\) through order \(r_j=2(m+j)\), and let \(I_j\) indicate that no band prime divides \(n\). Put \(S=\prod_j S_j\). Bonferroni gives \(S_j\ge I_j\). The divisor coefficients of \(S\) have modulus at most one and support through \(X^\zeta\), where \(\zeta=(4m+4)\xi\), since \(\sum_j r_j2^{-j}=4m+4\).

Use \(\mathbf E\) for the complete residue mean, with independent uniform residues at distinct primes. Write \(v_j=\mathbf E I_j,\ b_j=\mathbf E S_j\). If \(t\) band primes divide \(n\), then \(0\le S_j-I_j\le {t\choose r_j+1}\le 2^{-r_j-1}3^t\). Mertens\textquotesingle{} estimate bounds the reciprocal prime sum in each band absolutely, so \(\mathbf E 9^t=\prod_p(1+8/p)\ll1\). Both \(v_j\) and \(\mathbf E I_j(n)I_j(n+k)\) are bounded below by an absolute positive constant for even \(k\). For the latter use \(1-2/p\) for \(p\ge3\) and \(1/2\) at two. Cauchy--Schwarz now shows that replacing \(I_j\) by \(S_j\) in its mean, its second moment or its shifted pair mean incurs relative error \(O(2^{-r_j})\), uniformly in \(j,k\).

Normalize by the complete mean \[\fitmath{b_\nu=M\prod_j b_j,\qquad \nu_X(n)=S(n)B(n)/b_\nu .}\] Independence between bands and (S6) give \(b_\nu=(e^\gamma+C_0\eta)(1+O(4^{-m}))\prod_{p<z}(1-1/p)\). By Mertens\textquotesingle{} theorem, \(1/(Lb_\nu)=(d/2)e^\gamma(e^\gamma+C_0\eta)^{-1}(1+O(4^{-m})+o(1))\). This exceeds \(c\) by taking \(\eta\) small and \(m\) large for the chosen \(d\), then fixing \(\xi<d/2\) so small that \(\zeta<\rho/100\). Every prime in the stated range has \(S(p)=1,\ B(p)\ge1\).

\textbf{The complete pair mean.} Choose a band boundary \(u=w^{2^{-J}}\) with \(\sqrt L\le\log u<2\sqrt L\). In the bands below \(u\) the total relative approximation error is \(O(4^{-J})=O_\xi(1/L)\), in both the pair mean and the product of the one-point means. Their normalized pair mean is therefore \((1+O_\xi(1/L))\) times \[\fitmath{\prod_{p\le u}\frac{1-\#\{0,-k\bmod p\}/p}{(1-1/p)^2}.}\] All primes dividing \(k\) lie below \(u\). The omitted Euler factors change this product by a relative \(O(1/u)\), and \(\mathfrak S(|k|)\ll(\log(2L))^2\) by Mertens\textquotesingle{} estimate. Thus the error here is uniform and additive.

For the remaining factor \(T=B\prod_{j<J}S_j=\sum_{d\mid n}c_d\), the coefficients are \(O_{\xi,\eta}(1)\), supported through \(DX^\zeta\) on primes above \(u\). This coefficient bound uses the unique splitting of a divisor among the bands. Two moduli with a common prime above \(u>|k|\) are incompatible in the shifted mean, while coprime moduli give exactly the product density. Hence \[\fitmath{\big|\mathbf E T(n)T(n+k)-(\mathbf E T)^2\big|
 \le \sum_{p>u}\left(\sum_{p\mid d}|c_d|/d\right)^2
 \ll_{\xi,\eta} L^2/u .}\] The small and large factors are independent under \(\mathbf E\), and division by \(b_\nu^2\) costs \(O_c(L^2)\) since \(b_\nu\asymp_c L^{-1}\). The small pair mean is bounded by the product of its band second moments, which is \(O(1)\). The complete pair mean of \(\nu_X\) is consequently \(\mathfrak S(|k|)+o_c(1)\).

\textbf{Transfer to the interval.} Expand the presieves and fix \(s,s'\le X^\zeta\). Put \(d_*=(s,s')\). We need \(d_*\mid k\), and write \(m_0=|k|/d_*\). After dividing out \(d_*\), the two moduli are \((s/d_*)t\) and \(r=(s'/d_*)t'\) with \(t,t'\mid P\). Every rough prime exceeds \(|k|\), so any further common factor makes the congruences incompatible.

To split \(t\), first restrict the factorable sequences in (S6) to integers with all prime factors in \((w,z)\) by complete multiplicativity. To impose squarefreeness exactly, choose independent phases \(\phi_p\) with probability density \((1+\cos\phi)/(2\pi)\). The completely multiplicative weight \(Z(p)=2e^{i\phi_p}\) on these primes satisfies \(\mathbf E_\phi Z(p)=1\) and \(\mathbf E_\phi[Z(p)^j]=0\) for every \(j\ge2\). Thus \(\mathbf E_\phi Z(t)=\mu_{\rm Mob}^2(t)\). On the support \(t\le D\) every twisted coefficient factor is bounded by \(2^{d/\xi}\) times its original bound. The added constant at \(t=1\) is itself factorable. It suffices by linearity to estimate each convolution with the phases frozen. Write the first modulus after division as \(uv\), splitting \(t\) at levels \(X^a,X^b\) and including \(s/d_*\) in \(u\). The variables \(u,v\) now have separate coefficients and can be summed independently subject to \((uv,r)=1\). Keep the second modulus intact. The restrictions from the fixed presieve divisors are included in the coefficients.

Use the smooth sandwich of C.2 on scale \(Y\) with transition width \(L^{-4}\). On dyadic ranges write \[\fitmath{u\asymp F\ll X^{a+\zeta},\qquad v\asymp Z\ll X^b,\qquad r\asymp B\ll X^{d+\zeta}.}\] In this calculation \(B\) denotes a length, \(R\) a determinant scale and \(H\) a dual frequency scale. Keep this orientation regardless of the sizes of the moduli. Write \(\alpha,\gamma,\beta\) for the coefficients of \(u,v,r\), respectively. With \(\ll_*\) absorbing \(X^{O(\varepsilon')}\) for a sufficiently small auxiliary \(\varepsilon'>0\), the first Poisson sum at a fixed nonzero frequency sign and smooth dyad \(|l|\asymp J\) has the form \[\fitmath{\sum_{(u,r)=1}\frac{\alpha(u)\beta(r)}{d_* u r}
 \sum_{\substack{v,l\\(v,r)=1}}\frac{\gamma(v)}v\,
 \psi(l/J)\widehat\varpi(lY/(d_*uvr))
 e\!\left(-\frac{lx}{d_*uvr}-\frac{k}{d_*}\frac{l\overline{uv}}r\right).}\] The zero frequency is the complete density. By rapid decay, a surviving nonzero dyad satisfies \[
 1\ll J\ll_* FZB/Y,\qquad J/Z\ll_* FB/Y\ll X^{-3\rho+2\zeta}.
 \tag{S7}
\] Apply Cauchy--Schwarz over \((u,r)\) and enlarge their supports smoothly inside the nonnegative square. The outer squared norm is \(\ll_*1/(FB)\). The following costs are contributions to the squared modulus of a shell after normalization by \(Y\). Write \[\fitmath{v=g w,\quad v'=g w',\quad (w,w')=1,\quad g\asymp G,\quad
 W=Z/G,\quad q=gww'\asymp Q=Z^2/G,\quad \Delta=lw'-l'w.}\] For \(\Delta=0\) there are \(O(J/W)\) choices of the nonzero common multiplier of \(w,w'\) for each triple. The cost is \(\ll_*J/Z\). For \(|\Delta|\asymp R\ne0\) take \(R\ll JW\), separately for each sign. With \(l w'\) fixed the two products \(lw',l'w\) have only divisor-many factorizations, and for fixed coprime \(w,w'\) the possible \(l\) occupy one class modulo \(w\). Thus (S2) gives the pooled squared norms \[\fitmath{A_\Delta=GWJR(1+J/W),\qquad A_h=QH}\] for the determinant and a nonzero dual frequency dyad \(|h_1|\asymp H\). Each \(q\) occurs only divisor-many times.

\textbf{The second Poisson sum.}

In the notation of (S1) take \(U_1=F\), the coprimality expansion parameter \(\delta=1\), \(Q_0=Q\), \(D_\Delta=R\) and replace the common divisor there by \(d_*\). In particular the Kloosterman indices are \(h_1,-(k/d_*)\Delta\bar q\) modulo \(r\). Set \[\fitmath{K=\frac{xR}{d_* FQB},\qquad T=1+K\ll_* X/Y,\qquad
 H\ll_* BT/F,\qquad y_0=\frac{4\pi\sqrt{m_0 RH}}{B\sqrt Q}.}\] The \(h_1=0\) Ramanujan sum and integration by parts as in (S2) cost \[
 \ll_* \frac J{BZ}\left(1+\frac{FQB}{X}\right)
 \ll_* \frac FY+\frac{(FZ)^2B}{XY}.
 \tag{S8}
\] One has \(m_0R/Q\ll_*J/Z=o(1)\) and \(y_0^2\ll_* KT L^2/X\ll_* X/Y^2=o(1)\). These and the dyadic smoothness are the size conditions used in the test-function proof of Lemma C.2.1. For \(K>X^{2\varepsilon'}\) only the stationary shells \(h_1\Delta>0\), \(H\asymp BT/F\) remain, with both signs of the original shift allowed. The stationary integral saves \(T^{-1/2}\) after its length factor \(F\), and the normalized regular transforms save \(T^{-1}\) at height \(\asymp T\). The linear phase in the Bessel variable removes the exceptional spectrum by integration by parts. For \(K\le X^{2\varepsilon'}\) the same regular bound holds up to \(\ll_*\).

In fact \(FQB\le FZ^2B\ll X^{(5\theta-2)/2-5\rho+2\zeta}\). For \(\theta\le4/5\) every \(R\gg1\) therefore gives \(K\gg X^{5\rho-2\zeta}/L^2\). Thus \(h_1=0\) is nonstationary and only the regular large sieve is needed in the \(13/64\) application.

The factor \(1/(FB)\) from Cauchy--Schwarz, the two weights of size \(O(1/Z)\), the length \(F\) of the integral and the factor \(\sqrt Q\) from the cusp normalization give the prefactor in (S3), namely \(\mathcal P=\sqrt Q/(BZ^2)\). Keep the full \(H/Q\) in the second large sieve factor, since it can exceed \(T\). Equations (S7) and (S3), with \(1+J/W\ll_*G\), give \[
\begin{aligned}
 \mathcal P T^{-3/2}
 \sqrt{(T^2+m_0R/Q)A_\Delta(T^2+H/Q)QH}
 &\ll_* \frac{JZ}{G\sqrt{FB}}T\sqrt{1+\frac{BG}{FZ^2 T}}\\
 &\ll_* \frac{JZ}{\sqrt{FB}}T+\frac JF\sqrt T .
\end{aligned} \tag{S9}
\] There is no use here of the inequalities \(F\le Z\) or \(B\le FZ\) from the symmetric split.

\textbf{Exceptional spectrum when \(K\le X^{2\varepsilon'}\).}

The determinant has more structure than an arbitrary sequence with norm \(A_\Delta\). Apply \hyperref[bib-pascadi]{Pascadi, Theorem 1.7} at each level \(q\), using Fricke to move the cusp \(0\) to infinity with the canonical scaling. This is a unitary change of basis in each eigenspace. Reflection handles negative Fourier indices. In the order of parameters \((N,H,L,a,\ell_1,\ell_2)\) in that theorem use \[\fitmath{(R,J,W,m_0,w',w),\qquad q=gww'\gg W^2 .}\] Take the determinant dyad precisely \(R<|\Delta|\le2R\) with \(R\ge1/2\) and change signs of \(l,l'\) together if necessary. The factor \(\gamma(gw)\overline{\gamma(gw')}\) is a scalar at this stage.

Here is the uniformity check for the coefficient shape. In Lemma C.2.1, after substituting \(r/B\) in terms of \(y/y_0\), treat \(l/J,l'/J,\Delta/R,|h_1|/H\) as independent scaled variables of the smooth amplitude before specializing. Use additive Fourier inversion in these variables, keeping fixed smooth compactly supported bumps on \(l/J,l'/J\) equal to one over the support. This is the same separation as in that lemma in linear coordinates on compact dyads. Integrations by parts give arbitrarily many powers of frequency decay at a cost \(X^{O(\varepsilon')}\) for any fixed number of derivatives. The phases in \(l,l^\prime\) have frequencies \[\fitmath{\alpha_1=\lambda_1/J+\lambda_3 w'/R,\qquad
 \alpha_2=\lambda_2/J-\lambda_3 w/R}\] up to signs. The parameter of Pascadi\textquotesingle s (1.9) is \[\fitmath{M_{\rm disp}=\min_{t\in\mathbb Z_{\ge1},\,i=1,2}
 \left(t+\frac RW\|t\alpha_i\|_{\mathbb R/\mathbb Z}\right)
 \ll 1+|\lambda_1|+|\lambda_2|+|\lambda_3|.}\] Indeed take \(t=1\) and use \(R\ll JW\). The \(h_1\) phase depends only on its Fourier parameter and \(H\), independently of \(q\). All other variables, in particular \(q/Q\), can be separated as in C.2.1. The fixed smooth cutoffs in the dispersion inequality have bounded derivatives independent of these parameters. Thus the following weight can be used in the determinant squared norm, up to a constant and a polynomial loss in the Fourier frequencies absorbed in their integrals: \[\fitmath{X_1=\frac{Q}{m_0R}\max\left(1,\frac{RJ}{(J+W)W}\right).}\] More precisely, use a sufficiently small constant times \(X_1/M_{\rm disp}\) in (1.9). Restoring \(X_1\) in (1.8) costs at most a constant times \(M_{\rm disp}^{2\vartheta_j}\le M_{\rm disp}^{1/2}\). The extra norm term in Pascadi's (1.8), summed over the triples, is \[\fitmath{\ll_* GW^2 R(J/W+J^2/W^2)=A_\Delta,}\] as \((m_0,q)\le L^2\). The leading factor \(1+m_0R/q\) is bounded. This proves the pooled determinant bound with weight \(X_1^{2\vartheta_j}\).

On the \(h_1\) side use \hyperref[bib-pascadi]{Pascadi, Theorem 3.11, (3.34)--(3.35)} for the common additive phase on each dyad. Dropping the restriction to levels of the form \(gww'\) costs at most divisor multiplicity by nonnegativity. With \(X_2=\max(1,Q^2/H)\) the weighted norm squared is \(\ll_*(Q+H)H\). The term \(H^2\) must be retained. For \(H>Q^2\) the weight is one, within the range of (3.35).

Assign one weight to each linear sum before spectral Cauchy--Schwarz. By \(0\le\vartheta_j\le1/4\), \(X_2\ge Q^2/H\) and \(J+W\ll_* Z\) the leftover factor from the transform is \[\fitmath{\max(1,y_0^{-2}/(X_1 X_2))^{\vartheta_j}
 \ll_*1+\left(\frac{BG}{Z^2}\right)^{1/2}
             \left(\frac{ZW}{RJ}\right)^{1/4}.}\] In the low range \(H\ll_*B/F\). Multiply this factor by \[\fitmath{\mathcal P\sqrt{A_\Delta(Q+H)H}
 \ll_*\frac{JZ}{G\sqrt{FB}}
 \sqrt{\frac{R}{JW}}\sqrt{1+\frac{BG}{FZ^2}} .}\] To see the role of the determinant length, put \(z_R=R/(JW)\ll1\). Then \(A_\Delta\ll_*Z^2J^2 z_R\). In the last display, multiplying the factor \(\sqrt{z_R}\) by \((ZW/(RJ))^{1/4}\) gives \(z_R^{1/4}Z^{1/4}/\sqrt J\). Since \(G\ge1\), the total cost is \[
 \ll_* \frac{JZ}{\sqrt{FB}}+\frac JF+
 \frac{\sqrt J\, Z^{1/4}}{\sqrt F}+\frac{\sqrt{JB}}{FZ^{3/4}}.
 \tag{S10}
\] The first two terms are covered by (S9). By (S7) the last two are at most \(B^{1/2}Z^{3/4}Y^{-1/2}\) and \(B^{3/2}Z^{1/4}Y^{-1}\) up to \(\ll_*\), using \(1/F\ll_* ZB/Y\) for the latter. Thus the possible exceptional loss at a small determinant is paid for by its shorter length.

\textbf{Closing the bounds.}

The table bounds exponents in the squared shell before adding \(O(\varepsilon')\). The last column gives the limiting exponent at \(\rho=\zeta=0\).

{\def\LTcaptype{none} % do not increment counter
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Source & Exponent & Boundary \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Equal determinants & \(a+d-\theta+2\zeta\) & \(0\) \\
(S8), first & \(a-\theta+\zeta\) & \(-d_0\) \\
(S8), second & \(3d-\theta-1+3\zeta\) & \((13\theta-14)/8\) \\
(S9), first & \((a+d)/2+2b+1-2\theta+\zeta\) & \(0\) \\
(S9), second & \(b+d+(1-3\theta)/2+\zeta\) & \((\theta-2)/8\) \\
(S10), third & \(d/2+3b/4-\theta/2+\zeta/2\) & \((\theta-1)/2\) \\
(S10), fourth & \(3d/2+b/4-\theta+3\zeta/2\) & \((\theta-1)/2\) \\
\end{longtable}\endgroup
}

Each bound is \(\le-\rho+3\zeta\). Taking square roots and summing over \(\le X^{2\zeta}\) frozen pairs preserves a power saving. Choose \(\varepsilon'\) last. The bounded number of factorable pieces, logarithmic shell counts and \(O(L^2)\) normalization do not affect this. Average the phases and then use positivity for the interval sandwich, whose main-term discrepancy is \(O(L^{-4}\mathfrak S(|k|))=o(1)\). This proves the shifted correlation in (S5).

\textbf{Diagonal and fixed classes.} The mean of \(S^2\) on the interval differs from its complete mean by \(O(X^{2\zeta}/Y)\) by rounding each divisor pair. The complete mean is \(\ll\prod_jv_j\ll_\xi 1/L\) by the band second moments. Since \(B(n)\ll_{\xi,\eta}1\), normalization gives the diagonal in (S5). For one form in a fixed residue class, rounding costs \(O_c(LDX^\zeta/Y)=o(1)\). In the complete mean the factors above \(u\) cancel against their normalization. The product of the factors \(S_j\) below \(u\) majorizes \(\prod I_j\) there, with excess mean \(O_\xi(L^{-1}\prod_{j\ge J}v_j)\). Restricting this nonnegative difference to a class can only decrease its mass. For large \(X\) all primes of \(W\) lie below \(u\), and the normalized exact rough indicator has class means \(1/\varphi(W)\) on the units and zero elsewhere. This proves Proposition C.3.

Return to \(g=G(N;h)/\mu_h\) and a fixed primorial \(W\). For \(U(N)=K_h^{-1}\sum_{p\in P_h}\nu_X(N-p)\), (S5) gives \(\langle U^2\rangle\to C\). The diagonal costs \(O_c(L/K_h)=o(1)\) for every cutoff of Theorem 2. The class means give \(\langle(U-F_W)^2\rangle\to C-C_W\). Now \(c g\le U\). In the counting inequality for the positive majorant and the moment argument following (S4), take \(A=1/c\). They give lower proportion \(c\) and upper moment \(C/c\). Take the limit in \(X\) first, then let \(W\) grow and finally let \(c\uparrow(7\theta-2)/16\). This completes the proof of Theorem 2.

\textbf{A dyadic bound without the exceptional-spectrum estimate.} At \(\theta=1\) one can retain \(3/10\) by the direct Deshouillers--Iwaniec argument of Proposition C.2. For \(0<c<3/10\) choose \(2c<d<3/5\), split \(D=X^d\) at \(D^{2/3},D^{1/3}\) and take \(10\zeta<1-5d/3\). Now \(F\ll D^{2/3}X^\zeta\), \(Z\ll D^{1/3}\) and \(B\ll DX^\zeta\). On surviving shells \(1\ll J\ll_* FZB/X\) forces \(F\ll B\) since \(F^2Z\ll D^{5/3}X^{2\zeta}\). Also \(J/Z\ll_*FB/X=o(1)\), so \(m_0R\ll Q\) and \(1+J/W\ll G\). Before (S1), use the corrected Theorem 12 factor \(\ll_*\sqrt{FQ}(B+\sqrt{BQ})\) with the norm \(\sqrt{A_\Delta}\) of (S2) and the prefactor \(1/(FBZ^2)\). Including the equal determinants gives the squared-shell bound \[\fitmath{\ll_*\frac JZ+\frac J{\sqrt F}+\frac{JZ}{\sqrt{FB}}
 \ll_* X^{2\zeta-1}(D^{5/3}+D^{3/2}).}\] Taking square roots and summing over the \(O(X^{2\zeta})\) presieve pairs still saves a power. All other parts of the proof of (S5) are unchanged. The split used for \(5/16\) explains the need for the spectral argument. At the limiting lengths \(F=X^{3/8}\), \(Z=X^{1/4}\), \(B=X^{5/8}\) and \(J=FZB/X=X^{1/4}\), the direct term \(J/\sqrt F\) has exponent \(1/16\), while both terms in (S9) have nonpositive exponent with \(T\ll_*1\). \hyperref[bib-di-correction]{Corrected Kloosterman-fraction bound}

\subsubsection*{Three positive thresholds}\label{three-positive-thresholds}

Keep \(H=\lfloor L^2\rfloor\), set \(a=a_\theta\) and fix \(0<c<a\). For \(\theta>2/3\) write \(\nu=\nu_X\) from (S5). For \(\theta\le2/3\) use the squared weight with \(c<\sigma/c_\chi\) and \(\sigma<\theta/4\). Both choices give \(\nu(p)\ge cL\) throughout the prime range in question. For a fixed primorial \(W=\prod_{p<w}p\) and a unit \(b\bmod W\), put \[\fitmath{f_b(n)=\frac{\varphi(W)L}{H}\#\{q\in[n-H,n):q\text{ prime},\ q\equiv b\bmod W\},
 \qquad
 v_b(n)=\frac{\varphi(W)}H
 \sum_{\substack{1\le j\le H\\n-j\equiv b\bmod W}}\nu(n-j).}\] The fixed-class prime number theorem gives \(f_b\) mean \(1+o_W(1)\) in each even endpoint class. An interior prime in class \(b\) occurs in \(H/W+O(1)\) windows in that endpoint class, and the two boundaries contribute \(o_W(1)\) after normalization. The one-form estimate on reduced classes gives \(\langle v_b\rangle=1+o_W(1)\) over all integer endpoints by summing over the offsets \(j\).

For distinct offsets contributing to \(v_b^2\) we have \(W\mid j-j'\). Sum the squares over the reduced classes \(b\) first. For each fixed \(n,j,j'\) at most one class contributes. Dropping the condition that \(n-j\) be a unit only enlarges the nonnegative sum. With (S5) for \(\theta>2/3\) and the direct rounding estimate with \(\sigma<\theta/4\) otherwise, this gives \[\fitmath{\frac1{\varphi(W)}\sum_{b\bmod W}^{*}\langle v_b^2\rangle
 \le \frac{\varphi(W)}{H^2}
 \sum_{\substack{1\le j,j'\le H\\j\ne j',\ W\mid j-j'}}
      \mathfrak S(|j-j'|)+o_W(1)=1+o_W(1).}\] Equal offsets contribute \(O_W(L/H)\). For the last equality, \(W\mid j-j'\) has frequency \(1/W+o_W(1)\). The local factors at primes dividing \(W\) multiply to \(W/\varphi(W)\). At primes outside \(W\) write \(j-j'=Wm\). The remaining singular series is \(s_W\prod_{\ell\mid m,\,\ell\nmid W}(\ell-1)/(\ell-2)\) with \(s_W=\prod_{\ell\nmid W}(1-(\ell-1)^{-2})\). In its squarefree divisor expansion, \(d\mid m\) has limiting triangular frequency \(1/d\) and frequency \(O_W(1/d)\). The resulting series converges and \(s_W\prod_{\ell\nmid W}(1+1/(\ell(\ell-2)))=1\). Both correlation estimates are uniform over these multiples of \(W\).

Since each mean tends to one, the last display bounds a sum of nonnegative variances by \(o_W(1)\). Thus \(v_b\to1\) in \(L^2\), also on each fixed endpoint class by restriction. The prime lower bound gives \(c f_b\le v_b\). One such \(c\) bounds \(\|f_b\|_2\) uniformly in \(X\) for fixed \(W\). Letting \(c\uparrow a\) gives \(\|(af_b-1)_+\|_2=o_W(1)\) in each class.

Fix \(Q=15,105\) or \(15015\) and take \(2Q\mid W\). Group consecutive endpoints into complete periods of \(W\) integers. Within a period use the prime list from its first even endpoint. This changes each \(f_b\) by \(O_W(L/H)\). The incomplete periods have negligible weight. Write \(W'=W/(2Q)\) and fix the endpoint residue \(n'\bmod W'\). For each unit \(b_Q\bmod Q\), define \(u(b_Q)\) as the mean of \(\min(af_b,1)\) over \(b\bmod W\) with \(b\) odd, \(b\equiv b_Q\bmod Q\) and \(\gcd(b(n'-b),W')=1\). Thus \(0\le u\le1\). Write \(m\) for its mean over these units. At each fixed outside residue the mean of \(m\) over the periods tends to \(a\), by the two estimates for \(f_b\).

As the remaining endpoint coordinate \(x\) ranges uniformly modulo \(Q\), set \[\fitmath{D(x)=F_*\,\mathbb E_{b\in(\mathbb Z/Q)^\times}
                 [u(b)1_{\gcd(x-b,Q)=1}],}\] where \(F_*\) is \(F_W\) at \(x=0\) and the fixed outside residue. Appendix B at \(h=H\) shows that \(\limsup_X\|(D-a g)_+\|_{2,e}\ll w^{-c}\) for some \(c>0\). Indeed, removing the truncation in \(u\) gives \(aL B_w/H\) at the frozen window by the Chinese remainder theorem. Unfreezing costs \(o_W(1)\), and \(K\log H/H\to1\) with \(\|g\|_{2,e}=O(1)\) by the majorant in Appendix C. For a normalized representation threshold \(\zeta\) put \(\tau=a(\zeta+\epsilon)\) with \(\epsilon>0\) small. We bound the fraction of \(x\) with \(D(x)>\tau\) from below by \((m-\delta)/(1-\delta)\), where \(\delta=\tau/F_*\).

For \(Q=15\), arrange the eight entries of \(u\) in a \(2\) by \(4\) array \((z_{ij})\) indexed by units modulo \(3\) and \(5\). Let \(R_i,C_j,T\) be the row sums, column sums and total. The fifteen sums \(8D(x)/F_*\) are \(T\), the four \(T-C_j\), the two \(R_i\) and the eight \(R_i-z_{ij}\). For \(t=8\delta\le4/3\), write \(k\) for the number exceeding \(t\). We have \(k/15\ge(T-t)/(8-t)\). Indeed, divide the sums into the two row groups of five and the global group of five. If \(i\) sums exceed \(t\) in a row group, the row total is at most the corresponding entry of \[\fitmath{(t,\,4t/3,\,3t/2,\,2t,\,3+t/3,\,4).}\] For \(1\le i\le3\), sum the \(5-i\) low partial sums. Each entry occurs at least \(4-i\) times. For \(i=4\) one of the three entries of a low partial sum is at most \(t/3\). The same bounds for the global group, whose entries are column totals at most two, are \((t,4t/3,3t/2,2t,6+t/3,8)\). Denote the two lists by \(r_i\) and \(v_j\). For row counts \(i,j\) and global count \(l\), use \(v_l\) if \(l\le3\) or if \(l=4\) and \(i+j\ge8\), and \(r_i+r_j\) otherwise. At both \(t=0\) and \(t=4/3\) each chosen bound is at most \(t+(8-t)(i+j+l)/15\), by enumeration of \(0\le i,j,l\le5\). Affinity proves the inequality between the endpoints. Here \(m=T/8\). Since \(F_W\ge 2C_2>21/16\) on even residues and \(F_*\ge (8/3)(21/16)\), the argument applies whenever \(8a\zeta/(7/2)<4/3\), allowing \(\zeta=1\) even at \(a=5/16\). The bound on \(2C_2\) follows by multiplying the factors through \(200\) and bounding the remaining product below by \(\prod_{n\ge200}(1-n^{-2})=199/200\).

For \(Q=105\) write the 48 inputs as six vectors indexed by the eight units modulo \(15\). At output \(0\bmod7\) let \(z_0\) be the average of all six vectors. At each nonzero output \(r\bmod7\) let \(z_r\) be the average of the five vectors whose residue differs from \(r\). Write \(T_r\) for the sum of the entries of \(z_r\). Then \(T_0=8m\), \(\sum_{r=1}^6T_r=6T_0\) and \(T_r\le6T_0/5\). The thresholds on the fifteen partial sums for these slices are \(8\delta\) at zero and \(48\delta/5\) elsewhere.

It suffices to work at \(\delta_0=9/200\). For \(\delta\le\delta_0\) replace \(u\) by \(\lambda u+1-\lambda\), where \(\lambda=(1-\delta_0)/(1-\delta)\). Every output initially at most \(\delta\) after division by \(F_*\) is then at most \(\delta_0\), and the claimed lower bound \((m-\delta)/(1-\delta)\) is invariant under this change of mean and threshold. Here \(F_*>(21/16)(2)(4/3)(6/5)=21/5\), so every threshold with \(a\zeta/(21/5)<9/200\) admits a sufficiently small \(\epsilon\).

For a slice at threshold \(t\) let \(M_t(k)\) be the maximum of \(\min(v_l,r_i+r_j)\) over \(i+j+l=k\), using the preceding row and global bounds with \(r_4=1+t\) and \(v_4=2+t\). These two refinements hold because a low partial sum omits at most one entry of size one or one column of size two. Write \(k_0,\ldots,k_6\) for the slice counts, \(k=\sum k_r\), \(s=8(\delta_0+(1-\delta_0)k/105)\). For each of the \(16\binom{21}{6}=868224\) choices up to permutation of the nonzero slices, exact integer arithmetic gives either \[\fitmath{M_{8\delta_0}(k_0)\le s\qquad\text{or}\qquad
 \sum_{r=1}^6\min\{M_{48\delta_0/5}(k_r),6s/5\}\le6s .}\] In the second case at least one positive bound is strictly below \(6s/5\), since six copies of \(6s/5\) exceed \(6s\). If \(T_0>s\), dividing the summands by \(T_0\) in place of \(s\) strictly reduces their sum of ratios, contradicting \(\sum_{r=1}^6 T_r/T_0=6\). The first case gives \(T_0\le s\) directly. Hence \(k/105\ge(m-\delta_0)/(1-\delta_0)\). \texttt{check\_residue\_thresholds.py}

For \(Q=15015=3\cdot5\cdot7\cdot11\cdot13\), \(a=13/64\) and \(\zeta=1/200\), we have \(F_*>(21/16)\prod_{p\mid Q}(p-1)/(p-2)=56/11\), so \(\delta<1/5000\) for small \(\epsilon\). The desired fraction bound is immediate for \(m\le\delta\). For \(\delta<m\le5\delta/4\), success at \(x=0\) has frequency \(1/15015>\delta/[4(1-\delta)]\). For \(5\delta/4\le m\le2\delta\) restrict to \(x=0\bmod 1155\). The residue at \(13\) removes mean mass \(m/13\), while failure requires removal of at least \(m/5\). Markov\textquotesingle s inequality gives a success fraction at least \(8/15015>2\delta\) among all residues. For \(2\delta\le m\le1/200\) restrict to \(x=0\bmod105\). The residues at \(11\) and \(13\) remove mean mass at most \((1/11+1/13)m\). Failure costs at least \(m/2\), giving a success fraction at least \((1-2/11-2/13)/105>1/200\).

For \(m\ge1/200\), divide \(D(x)\) by \(F_W(x)\) at the given outside coordinates. This gives the average of \(u\) over the compatible units. Its mean is \(m\) and its variance is at most \((2/3)m(1-m)\). For a single prime \(p\) the averaging operator takes constants to constants. On a mean-zero input \(f\) it gives zero at \(x=0\) and \(-f(x)/(p-2)\) at \(x\ne0\). Its squared norm on that subspace, for uniform input units and uniform output residues, is \((p-1)/(p(p-2)^2)\le2/3\). Orthogonality of products of constant and mean-zero subspaces and \(\operatorname{Var}(u)\le m(1-m)\) prove the bound. Failure requires the average to be at most \(u_*=\tau/(21/16)<1/1250\). Since \((m-u_*)^2>(2/3)m^2\), the one-sided Chebyshev inequality gives a success fraction at least \(m\). This proves the claimed bound in the last range.

Average \((m-\delta)/(1-\delta)\) over periods, then over the outside coordinates. Let \(X\to\infty\), then \(w\to\infty\) and \(\epsilon\downarrow0\). If \(D>a(\zeta+\epsilon)\) but \(g\le\zeta\), the comparison error exceeds \(a\epsilon\). Its limiting exceptional fraction vanishes in this order of limits. Writing \(\mathbb E_Q\) for the singular-series expectation among even integers divisible by \(Q\), the resulting lower bound is \[\fitmath{\liminf_X\Pr_e(g>\zeta)\ \ge\
 \mathbb E_Q\frac{a(F-\zeta)}{F-a\zeta},\qquad F=\mathfrak S(N).}\] Indeed at fixed \(W\) the outside prime divisibilities are independent with probabilities \(1/p\), and the mean absolute deviations of their local factors from one are summable. The fixed factors in \(F\) give \(2Q/\varphi(Q)\). At each remaining odd prime the factor \(A_p\) is \(p/(p-1)\) with probability \(1/p\) and \(1-(p-1)^{-2}\) otherwise. It has mean one and variance \((p-1)^{-3}\).

For the numerical bounds put \(x=a\zeta\). Expand the expectation as \(a-a(1-a)\zeta\sum_{j\ge1}x^{j-1}\mathbb E_Q F^{-j}\). For \(1\le j\le8\) multiply the exact inverse-moment factors through \(P=1000\). Taylor\textquotesingle s formula about one bounds the sum of \(\mathbb E A_p^{-j}-1\) over \(p>P\) by \[\fitmath{u_j=\tfrac12j(j+1)(1-P^{-2})^{-j-2}
                      (P^{-3}+1/(2P^2))<1.}\] The omitted product is at most \(1/(1-u_j)\). Also \(F\ge m_Q=(21/16)\prod_{p\mid Q}(p-1)/(p-2)\), so the sum over \(j>8\) is at most \((x/m_Q)^8/(m_Q-x)\). In threshold order \(1/200,1/2,1\) use \(Q=15015,105,15\) for \(a=13/64\) and \(Q=105,105,15\) for \(a=5/16\). The case \(15015\) was checked above. At each occurrence of \(105\) we have \(a\zeta/(21/5)<9/200\), and at \(15\) we have \(8a\zeta/(7/2)<4/3\). Substitution in the inverse-moment bounds gives the six strict lower bounds in Corollary 2.1. The script checks the admissible thresholds and the six comparisons in rational arithmetic. \texttt{check\_residue\_thresholds.py}

\subsubsection*{Smaller cutoffs and the scale for a positive proportion}\label{smaller-cutoffs-and-the-scale-for-a-positive-proportion}

Keep \(Y=X^{3/4}\). For \(3\le h\le L^2\) let \(K_h\) count the odd primes up to \(h\), put \(\mu_h=K_h/L\), and write \(\Pr_e\) and \(\mathbb E_e\) for the uniform measure and mean on the even endpoints of the block. Uniformly in \(h\) one has \[\fitmath{\Pr_e\{G(N;h)>0\}\asymp\min(1,\mu_h).}\] If \(\mu_h\to0\), the fraction with exactly one representation and the fraction with any representation are both \((2+o(1))\mu_h\). If \(\mu_h\to\infty\), then for every nonnegative \(t_X=o(\mu_h)\) the limiting lower fraction with \(G(N;h)>t_X\) is at least \(13/64\).

\textbf{Proof.} Each odd prime \(p\le h\) contributes the primes in \(I-p\). Translation costs \(O(h+1)=o(Y/L)\) uniformly, so the prime number theorem on \(I\) gives \(\mathbb E_e G=(2+o(1))\mu_h\). For two distinct small primes at distance \(d\), Appendix B bounds the number of common even endpoints by \(O(YD(d)/L^2)\). At the small end the same sieve gives \(r_h(d)\ll K_h^2D(d)/h\), increasing the constant for bounded \(h\). Since \(\sum_{d\le h}D(d)^2\ll h\), this proves \(\mathbb E_e[G(G-1)]\ll\mu_h^2\). Cauchy--Schwarz gives \(\Pr_e(G>0)\ge(\mathbb E_e G)^2/\mathbb E_e G^2\), and the first moment gives the reverse bound up to constants. The assertion about exactly one follows from \(0\le\mathbb E_e G-\Pr_e(G=1)\le\mathbb E_e[G(G-1)]\).

When \(\mu_h\to\infty\), Theorem 2 at \(\theta=3/4\) gives the stated lower fraction. Finally \(K_h\sim h/\log h\) for \(h\to\infty\), giving the stated scale \(L\log L\).

For \(h\sim cL\log L\) with \(0<c<1/(2C_2)\) the first moment gives a direct lower bound for the unrepresented fraction. Indeed, for each fixed even primorial \(W\) the mean of \(G\) on an even class \(a\) tends to \(cF_W(a)\). The class \(a=2\bmod W\) has \(F_W(2)=2\prod_{2<\ell\mid W}(1-(\ell-1)^{-2})\), where the product runs over primes. Choose \(W\) so that \(cF_W(2)<1\), using \(F_W(2)\downarrow2C_2\). At most a fraction \(cF_W(2)+o(1)\) of that class can be represented, and the class occupies \(2/W+o(1)\) of all even endpoints.

\protect\phantomsection\label{critical-misses}{}

\subsubsection*{A positive unrepresented fraction at every fixed critical multiple}\label{a-positive-unrepresented-fraction-at-every-fixed-critical-multiple}

\textbf{Proposition C.4 (common lists at the critical scale).} Fix \(C>0\) and \(0<\theta\le1\), and put \(H=\lfloor L^2\rfloor\). On any prescribed block \(I=(X,X+Y]\) with \(X^\theta\le Y\le X\), let \(\mathcal P\) be any set of at most \(CL\) odd primes up to \(H\), chosen once for the block. There is a \(\delta_{C,\theta}>0\) such that, for all sufficiently large \(X\), uniformly in \(Y\) and \(\mathcal P\), \[\fitmath{\Pr_e\{N-p\text{ is composite for every }p\in\mathcal P\}\ge\delta_{C,\theta}.}\] The estimate also holds for a list of positive odd integers up to \(H\). At \(h\sim cL\log L\) for fixed \(c>0\), take all odd primes up to \(h\). Their number is \((c+o(1))L\) and \(h\le H\) for large \(X\). On the three-quarter block the proposition gives \(\Pr_e\{G(N;h)=0\}\ge\delta_{c+1,3/4}\). Together with the preceding second-moment estimate this bounds the represented fraction away from both zero and one. A cutoff giving density one must have \(h/(L\log L)\to\infty\), by applying the proposition on any subsequence where this ratio stays bounded. Density one for the full set of primes up to \(\lfloor L^2\rfloor\) remains open.

Ruzsa\textquotesingle s Theorem 2 counts integers up to \(x\) outside \(\mathbb P+B\) for sets \(B\subset[1,x]\) with \(|B|\le\alpha\log x\), \(\alpha<e^\gamma\). Our bound uses the smaller radius \(H\) to control the congruences of the chosen summands and gives a positive fraction on each prescribed block for every fixed \(C\). \hyperref[bib-ruzsa-completion]{Ruzsa, §3}

\textbf{Removing summands with a small divisor in the complement.} In this proof the primorial grows with \(X\). Put \(z=\log L\), \(W=\prod_{\ell\le z}\ell\) over primes, \(d=W/\varphi(W)\) and \(b=d/L\). Thus \(W=L^{1+o(1)}\), \(d\sim e^\gamma\log z\), and \(b\to0\). For an even class \(a\bmod W\), only the entries \(p\in\mathcal P\) with \((a-p,W)=1\) can contribute. Every other \(N-p\) in that class has a prime divisor at most \(z\) and exceeds \(X/2\). The number \(m_a\) of candidates remaining has mean \(2|\mathcal P|/d\) over the \(W/2\) even classes, since each odd \(p\) survives the same fraction \(2/d\) of classes by the Chinese remainder theorem. At least half the even classes have \(m_a\le4|\mathcal P|/d\). Each class has \(Y/W+O(1)\) endpoints. Their union therefore occupies a fraction at least \(1/2-o(1)\) of the even endpoints. \hyperref[bib-ruzsa-completion]{Ruzsa, proof of Theorem 2}

Fix one such class. Since \(|\mathcal P|\le CL\), its candidates can be included in a set \(S_a\) of exactly \(m=\lceil\lambda/b\rceil\) distinct odd integers, where \(\lambda=4(C+1)\). To pad the set, take consecutive members of the progression \(s\equiv a-1\bmod W\) above \(H\). Every \(s\in S_a\) satisfies \((a-s,W)=1\) and \(s\le H+(m+1)W<L^4\) for large \(X\). Put \(V(N)=\sum_{s\in S_a}\mathbf1_{\mathbb P}(N-s)\). A zero of \(V\) certifies that every \(N-p\) for \(p\in\mathcal P\) is composite on this class. We prove a uniform positive lower fraction of such zeros.

\textbf{Divisor correlations in one class.} Write \(\mathbb E_a\) for the uniform mean over \(N\in I\) in the class \(a\bmod W\). For a smooth compactly extendible function \(F\) on the nonnegative orthant, use \[\fitmath{D_F(N;s_1,\ldots,s_j)=
 \sum_{d_i\mid N-s_i}\mu(d_1)\cdots\mu(d_j)
       F(\log d_1/L,\ldots,\log d_j/L).}\] Its support budget is \(\rho\) if it vanishes on the orthant for \(\sum t_i>\rho\). Set \(\tau=\min(1/8,\theta/6)\), so \(4\tau\le 2\theta/3<\theta\). For any fixed product of such functions with total budget at most \(4\tau\), suppose its coordinates involve \(t\) distinct offsets of \(S_a\), with a specified pattern of repetitions. Then, uniformly in \(a\) and the offsets, \[
 \mathbb E_a\prod_r D_{F_r}=b^t\big(\mathcal K+o(1)\big).               \tag{C.1}
\] The constant depends only on the functions and the repetition pattern. When each offset occurs once or twice, take one negative derivative in each coordinate. Evaluate the singleton coordinates at zero and integrate each pair of repeated coordinates at a common nonnegative variable. This gives \(\mathcal K\). For general patterns we need only its finiteness.

We give the changes to the unmarked divisor correlation of OpenAI, Proposition 5.1. The divisors are squarefree and their common modulus \(q\) is at most their product, which is at most \(X^{4\tau}\). A prime divisor of \(W\) cannot occur. For \((q,W)=1\) a compatible tuple imposes one class modulo \(qW\). Its density under \(\mathbb E_a\) is \(1/q+O(W/Y)\). There are \(O_M(X^{4\tau}(1+L)^M)\) divisor tuples when the number \(M\) of coordinates is fixed, by summing the product bound successively. The total counting error is \(O_M(X^{4\tau}W(1+L)^M/Y)=O_{M,\theta}(X^{-\theta/3+o(1)})\). This calculation averages over the integers of the specified class and uses no prime-distribution estimate in that class. \hyperref[bib-gap-square]{OpenAI, §5.1}

For clarity, in the Fourier evaluation put \(u_i=1+i y_i\) and \(\xi_i=u_i/L\) for each coordinate. Inserting Fourier inversion for \(e^{\sum v_i}F_r(\mathbf v)\) gives Schwartz transforms. At \(\ell\nmid W\) the density factor is \[\fitmath{1+\ell^{-1}\sum_{\varnothing\ne B}(-1)^{|B|}\ell^{-\sum_{i\in B}\xi_i},}\] where the sum is over subsets whose numerical offsets coincide modulo \(\ell\). At \(\ell\mid W\) the factor is \(1\). Divide at every prime by \[\fitmath{P_\ell(\boldsymbol\xi)=\prod_U\prod_{\emptyset\ne B\subseteq U}
             (1-\ell^{-1-\sum_{i\in B}\xi_i})^{(-1)^{|B|+1}},}\] where \(U\) runs over coordinate sets with the same integer offset. At zero the product of these quotients is \[\fitmath{d^t\prod_{\ell>z}(1-\nu_\ell/\ell)(1-1/\ell)^{-t}
     =d^t\big(1+O_t(1/\log z)\big),}\] where \(\nu_\ell\) is the number of distinct offset residues. Indeed the product \(\Delta\) of their nonzero pairwise differences has \(\log\Delta=O_t(\log L)\). The logarithm of the tail is \(O_t(\sum_{\ell>z}\ell^{-2}+\log\Delta/(z\log z))=O_t(1/\log z)\), including \(t=0,1\) with the empty product convention.

On the frequencies \(\max|y_i|\le\sqrt L\) the Fourier error is uniform in \(W\) and in \(S_a\). The absolute Euler product before division is bounded by \(\prod_\ell(1+O_M(\ell^{-1-1/L}))=L^{O_M(1)}\), so frequencies \(\max|y_i|>\sqrt L\) contribute \(O_N(L^{-N})\) for every fixed \(N\). For \(\ell\le L^5\) each local quotient has modulus at most \(\exp(O_M(1/\ell))\) and each partial derivative in \(\xi_i\) is \(O_M((\log\ell)/\ell)\), including \(\ell\mid W\) where the quotient is \(1/P_\ell\). For \(\ell>L^5\) the distinct offsets have distinct residues and the first-order terms match identically, giving quotient \(1+O_M(\ell^{-2})\). The partial products are therefore bounded by \((\log L)^{O_M(1)}\). Telescoping the small-prime factors from zero to \(\boldsymbol\xi\) costs \(O_M(L^{-1/2}(\log L)^{O_M(1)})\), since \(\sum_{\ell\le L^5}(\log\ell)/\ell=O(\log L)\). The remaining tail costs \(O_M(L^{-5}(\log L)^{O_M(1)})\). Finally \(\prod_\ell P_\ell\) is a product of zeta factors at \(1+\sum_{i\in B}\xi_i\). The simple poles give \(L^{-t}\) times the kernel \(\prod_{U,B}(\sum_{i\in B}u_i)^{(-1)^{|B|+1}}\), with relative error \(O_M(L^{-1/2})\). The kernel has polynomial growth. For a pair its factor is \(u_i u_j/(u_i+u_j)\), and the integral of \(e^{-(u_i+u_j)v}\) gives the common variable in (C.1). A singleton contributes \(u_i\). Fourier inversion and differentiation prove (C.1). \hyperref[bib-gap-square]{OpenAI, Proposition 5.1 and §5.2}

\textbf{Concentrating weight on unrepresented endpoints.} We construct a weight \(Z\) whose second moment tends to \(w>0\), whose fourth moment is bounded and for which \(\mathbb E_a[VZ^2]\le w/4+o(1)\). This forces a positive fraction of endpoints with \(V=0\). Put \(\alpha_j=\lambda^j/j!\) and \((Tf)(\mathbf v)=\int_0^\infty f(\mathbf v,u)\,du\). Choose one smooth real \(H_0\) with \(H_0(0)=1\) and orthant support below \(\tau\), and set \(c_0=\int_0^\infty |H_0'|^2\). OpenAI\textquotesingle s Proposition 4.2 supplies a fixed finite family of symmetric smooth functions \(f_j\) supported inside the positive simplex of budget \(\tau\), with fixed truncation order \(J_0\), scalar \(f_0\), and \(f_{J_0+1}=0\), such that \[\fitmath{w=\sum_{j=0}^{J_0}\alpha_j\|f_j\|_2^2>0,\qquad
 c_0\lambda\sum_{j=0}^{J_0}\alpha_j\|f_j+Tf_{j+1}\|_2^2<w/4 .}\] Here is a direct choice for this application. Take \(B=8(1+\lambda)\) and a smooth cutoff \(0\le\chi\le1\) equal to one through \(\beta_0\) and zero from \(\rho_0\) onwards, with \(0<\beta_0<\rho_0<\tau\). Choose nonnegative \(g\in C_c^\infty((0,\infty))\) with \(\int g^2=1\), \(\int g=\sqrt B\) and \(\int u g(u)^2\,du<\beta_0/2\). To obtain it, normalize a smooth truncation of \(1/u\) on \([1,R]\) in \(L^2\) to get \(g_0\). Before normalization the truncation equals \(1/u\) on \([2,R/2]\) and is bounded by \(1/u\) elsewhere. The normalized function has integral \(\asymp\log R\) and its first squared-density moment is \(O(\log R)\). Dilation by \(a=B/(\int g_0)^2\) via \(a^{-1/2}g_0(u/a)\) gives the required first moment for large fixed \(R\).

Write \(g_{J_0}(t)=J_0 g(J_0t)/\sqrt B\) and \(M=\int g_{J_0}^2=J_0/B\). Put \(f_j=(-1)^j\chi(\sum_i t_i)\prod_i g_{J_0}(t_i)\) for \(0\le j\le J_0\), with \(f_0=1\). Under the product of the probability densities \(g_{J_0}^2/M\), the expected coordinate sum is at most \(\beta_0/2\). Thus \(M^j/2\le\|f_j\|_2^2\le M^j\). For \(j<J_0\) the normalized pointwise difference after deletion is \(\chi(v)-\int g_{J_0}(u)\chi(v+u)\,du\) at \(v=\sum t_i\). It is \(O(1/J_0)\) by \(\int g_{J_0}=1\), the Lipschitz bound for \(\chi\), and the fixed first moment of \(g\). Hence \(\|f_j+Tf_{j+1}\|_2^2\ll M^j/J_0^2\). At \(j=J_0\) the bound is \(M^{J_0}\). For \(j+1\ge J_0/2\) the ratio \(\alpha_{j+1}M^{j+1}/(\alpha_jM^j)=\lambda J_0/(B(j+1))\) is at most \(1/2\). The top term is therefore at most \(2^{-\lfloor J_0/2\rfloor}\sum_{j\le J_0}\alpha_jM^j\). These estimates give the required inequality for all sufficiently large \(J_0\), which we now fix.

Define \(F_j(\mathbf t)=\int_{\mathbf v\ge\mathbf t}f_j(\mathbf v)\,d\mathbf v\), with \(F_0=f_0\) and \(F_{J_0+1}=0\). Cutting off smoothly at negative coordinates away from the orthant gives compact extensions. Let \(Z=\sum_{j=0}^{J_0}\sum_{B\subset S_a,\ |B|=j}D_{F_j}(N;B)\). The complete signed derivative of \(F_j\) is \(f_j\) and vanishes on every coordinate face for \(j>0\). \hyperref[bib-gap-square]{OpenAI, Propositions 3.1 and 4.2}

In \(Z^2\) unequal subsets have a singleton coordinate and hence zero main coefficient in (C.1). Matching subsets of size \(j\) give \(\|f_j\|_2^2\) with coefficient \(\binom mj b^j\to\alpha_j\). Thus \(\mathbb E_a Z^2=w+o(1)\). The fourth moment is \(O_{C,\theta}(1)\) because each repetition pattern on \(t\le4J_0\) distinct offsets has \(O_{J_0}(m^t)\) assignments, and \(m^tb^t=O_{C,t}(1)\) for fixed \(t\). The same count makes the summed errors in (C.1) uniform \(o(1)\).

On the event \(N-s\) prime, the only possible divisor at \(s\) is 1 in any nonzero term, since \(N-s>X/2>X^\tau\). Deleting this coordinate replaces \(F_j\) on the remaining list by \(F_j+F_{j+1}(\cdot,0)\), whose signed derivative is \(f_j+Tf_{j+1}\). Let \(\widetilde Z_s\) denote the resulting sum. Pointwise, \[\fitmath{\mathbf1_{\mathbb P}(N-s) Z^2\le D_{H_0}(N;s)^2\widetilde Z_s^{\,2},}\] since the single-coordinate detector equals one on the prime event. In the right side the distinguished coordinate occurs twice and integrates to \(c_0\). Only equal subsets of the remaining shifts contribute to the main term. On summing over \(s\), the coefficient at size \(j\) is \((j+1)\binom{m}{j+1}b^{j+1}\to\lambda\alpha_j\). All products used here, including the fourth moment, have total support at most \(4\tau\). It follows that \(\mathbb E_a[VZ^2]\le w/4+o(1)\). Consequently \(\mathbb E_a[\mathbf1_{\{V=0\}}Z^2]\ge w/2\) for all large \(X\). By Cauchy--Schwarz, \(\Pr_a(V=0)\ge w^2/(4\mathbb E_a Z^4)\gg_{C,\theta}1\) uniformly in each selected class. At least half the even classes were selected, and their sizes are uniformly \(Y/W+O(1)\). Averaging gives the asserted lower bound for the unrepresented fraction on the prescribed block.

\section*{Appendix D. Exact arithmetic for the power cutoffs}\label{appendix-d-exact-arithmetic-for-the-power-cutoffs}

The following Python 3 listing uses the standard library. Running it with assertions enabled reproduces the six rows of the table in Appendix A. Each successful test bounds an entire rectangle in the two real variables. The enlarged height for the closed example \(0.3701\) gives the last row of that table. A final call verifies (A.4) independently outside the rectangle handled by the three algebraic comparisons at \(u=63/100\).

\begingroup\scriptsize\begin{verbatim}
from fractions import Fraction as F
from math import ceil


HALF = F(1, 2)
SHORT_LENGTH = F(1, 50)
HIGH_STRIP = F(97, 100)
POWERS = range(1, 37)


def upper_product(coefficient, lower, upper):
    return coefficient * (upper if coefficient >= 0 else lower)


def count_bound(tau, s, lower, upper):
    """One count exponent, for every real part >= s and every length in [lower,upper]."""
    result = tau
    mv = upper_product(1 - 2*s, lower, upper)
    huxley = upper_product(4 - 6*s, lower, upper)
    gm_length = upper_product(F(18, 5) - 4*s, lower, upper)
    gm_height = upper_product(F(12, 5) - 4*s, lower, upper)
    diagonal = 2 * (1 - s) * upper
    for k in POWERS:
        off = min(tau + k*mv, tau + k*huxley, max(k*gm_length, tau + k*gm_height))
        result = min(result, max(k*diagonal, off))
    return result


def high_strip(u, d, v):
    # At s >= HIGH_STRIP choose k so the Huxley off-diagonal exponent is <= 0.
    scale = 6*HIGH_STRIP - 4
    cuts = {SHORT_LENGTH, v}
    for tau in (u, d):
        for k in POWERS:
            point = tau / (k*scale)
            if SHORT_LENGTH < point < v:
                cuts.add(point)
    cuts = sorted(cuts)
    for lo, hi in zip(cuts, cuts[1:]):
        # On (lo,hi) both ceilings are constant. At a cut they jump down.
        mid = (lo + hi) / 2
        powers = [ceil(tau / (mid * scale)) for tau in (u, d)]
        assert all(1 <= k <= POWERS[-1] for k in powers)
        assert sum(powers)*hi < 1, (lo, hi, powers)


def certify(theta, u, initial_rectangles=None):
    d, v = 1 - theta, max(1 - theta, u/2)
    assert u < theta and u + v < 1 and u + d + 2*SHORT_LENGTH < 1
    high_strip(u, d, v)
    pending = (list(initial_rectangles) if initial_rectangles is not None
               else [(HALF, HIGH_STRIP, SHORT_LENGTH, v)])
    accepted = 0
    least_margin = None
    while pending:
        slo, shi, lo, hi = pending.pop()
        # Both fixed-conductor density estimates apply to the whole family.
        global_bound = min(F(12, 5), 3 / (2 - slo)) * u * (1 - slo)
        n = min(count_bound(u, slo, lo, hi), global_bound)
        m = min(n, count_bound(d, slo, lo, hi))
        margin = 2*(1-shi) - n - m
        if margin > 0:
            accepted += 1
            least_margin = margin if least_margin is None else min(least_margin, margin)
            continue
        if max(shi-slo, hi-lo) < F(1, 100000):
            raise AssertionError((theta, u, slo, shi, lo, hi, margin))
        if shi-slo > hi-lo:
            mid = (slo+shi)/2
            pending.extend(((slo, mid, lo, hi), (mid, shi, lo, hi)))
        else:
            mid = (lo+hi)/2
            pending.extend(((slo, shi, lo, mid), (slo, shi, mid, hi)))
    scope = " outside the algebraic rectangle" if initial_rectangles is not None else ""
    print(f"theta={theta}, u={u}, rectangles={accepted}{scope}, least raw margin={least_margin}")


def certify_limiting_complement():
    u = F(63, 100)
    s0, s1 = F(69, 100), F(71, 100)
    n0, n1 = F(17, 100), F(18, 100)
    certify(F(3, 4), u, [
        (HALF, s0, SHORT_LENGTH, u/2), (s1, HIGH_STRIP, SHORT_LENGTH, u/2),
        (s0, s1, SHORT_LENGTH, n0), (s0, s1, n1, u/2),
    ])


if __name__ == "__main__":
    for theta, u in ((F(5, 8), F(121, 250)), (F(2, 3), F(129, 250)),
                     (F(7, 10), F(139, 250)), (F(3, 4), F(6299, 10000)),
                     (F(4, 5), F(161, 250))):
        certify(theta, u)
    # A strict truncation height for the endpoint h = floor(X**0.3701).
    certify(F(3, 4), F(62991, 100000))
    certify_limiting_complement()
\end{verbatim}
\endgroup

\section*{Lean formalization}\label{lean-formalization}

The Lean proof extends the power-cutoff conclusion of Theorem 1 to \(2/3<\theta<1\) and \(1/3<\eta<\min(\theta,3/4)\). The other three declarations cover an algebraic exponent margin, the elementary \(\theta/4\) bound of Theorem 2 together with Proposition C.1, and Proposition 3. The spectral bound \((7\theta-2)/16\), including \(13/64\) and \(5/16\), lies outside this selection.

The \href{https://github.com/shaikidris/goldbach-small-summand-palomar/tree/580fb81e40523c87c6ab583a9d29793deb8726b6}{Lean 4 source at commit 580fb81e40} includes the statements in \texttt{Challenge.lean}, the proofs in \texttt{Solution.lean} and the selection in \texttt{comparator.json}. The formal proofs use a pinned GRH library for analytic inputs and follow a different route in places. The \href{https://github.com/shaikidris/goldbach-small-summand-palomar/actions/runs/49849457195}{Linux verification run} passed. The author submitted this version to Palomar. Public registration was pending on 18 December 2026.

\section*{Statements and Declarations}\label{statements-and-declarations}

\textbf{Data and code availability.} Appendix D contains the complete Python listing for Table 4. In the manuscript source directory, the following scripts reproduce the finite calculations. \texttt{check\_adaptive\_cutoffs.py} verifies the longer blocks in Table 2, \texttt{check\_endpoint\_witnesses.py} checks the corners at \(0.3701\), and \texttt{check\_residue\_thresholds.py} verifies the six fixed-threshold proportions in Corollary 2.1. \texttt{check\_long\_block\_sieve.py} checks the Poisson sign, determinant counts, stationary-phase identity and norm substitutions in Appendix C, together with the band truncation and squarefree projection used in Proposition C.3. \texttt{check\_factored\_short\_blocks.py} checks the norm substitutions in (S9)--(S10), the seven affine exponent bounds and the six threshold calculations. All use exact rational arithmetic and the Python standard library. The numerical examples in the text use finite primality and divisibility tests.

\textbf{Acknowledgement.} OpenAI Codex and ChatGPT assisted with the mathematical arguments, literature checks and preparation of this manuscript, with additional assistance from Anthropic\textquotesingle s Claude. The author reviewed all AI-assisted material and takes full responsibility for the manuscript.

\section*{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \protect\phantomsection\label{bib-alpoge}{}L. Alpöge. Announcement of a Lean proof of the Riemann hypothesis and its Dirichlet analogue, 20 November 2026. \href{https://alpo.ge/remark.pdf}{Author\textquotesingle s announcement}
\item
  \protect\phantomsection\label{ref-1}{}C. Bauer and Y. Wang. The binary Goldbach conjecture with primes in arithmetic progressions with large modulus. \emph{Acta Arithmetica} \textbf{159} (2013), 227--243. \url{https://doi.org/10.4064/aa159-3-2}
\item
  \protect\phantomsection\label{bib-bc}{}S. Bettin and V. Chandee. Trilinear forms with Kloosterman fractions. \emph{Advances in Mathematics} \textbf{328} (2018), 1234--1262. \url{https://doi.org/10.1016/j.aim.2018.01.026} · \href{https://arxiv.org/abs/1502.00769}{arXiv:1502.00769}
\item
  \protect\phantomsection\label{ref-2}{}P. Borwein, S. K. K. Choi, G. Martin and C. L. Samuels. Polynomials whose reducibility is related to the Goldbach conjecture. \emph{JP Journal of Algebra, Number Theory and Applications} \textbf{26} (2012), 33--63. \url{https://arxiv.org/abs/1408.4881}
\item
  \protect\phantomsection\label{bib-chen}{}B. Chen, V. Gupta and Y. C. Li. \emph{Large value estimates for Dirichlet polynomials with characters and zero density of Dirichlet \(L\)-functions.} arXiv:2507.08296v2 (2026). \href{https://arxiv.org/abs/2507.08296v2}{Preprint}
\item
  \protect\phantomsection\label{ref-3}{}A. Chirre and M. V. Hagen. On Goldbach numbers in short intervals. \emph{Research in Number Theory} \textbf{12} (2026), article 82. \url{https://doi.org/10.1007/s40993-026-00767-6}
\item
  \protect\phantomsection\label{ref-4}{}K. Ford. Vinogradov's integral and bounds for the Riemann zeta function. \emph{Proceedings of the London Mathematical Society} \textbf{85} (2002), 565--633. \url{https://doi.org/10.1112/S0024611502013655}
\item
  \protect\phantomsection\label{ref-5}{}A. Gafni and T. Tao. On the number of exceptional intervals to the prime number theorem in short intervals. \emph{Essential Number Theory} \textbf{5} (2026), 221--241. \url{https://doi.org/10.2140/ent.2026.5.221}
\item
  \protect\phantomsection\label{ref-6}{}D. A. Goldston and C. Y. Yıldırım. Primes in short segments of arithmetic progressions. \emph{Canadian Journal of Mathematics} \textbf{50} (1998), 563--580. \url{https://doi.org/10.4153/CJM-1998-031-9}
\item
  \protect\phantomsection\label{ref-7}{}O. Gorodetsky. The variance of integers without small prime factors in short intervals. \emph{Mathematische Zeitschrift} \textbf{308} (2024), article 59. \url{https://doi.org/10.1007/s00209-024-03601-w}
\item
  \protect\phantomsection\label{ref-8}{}B. Green and T. Tao. Linear equations in primes. \emph{Annals of Mathematics} \textbf{171} (2010), 1753--1850. \url{https://doi.org/10.4007/annals.2010.171.1753}
\item
  \protect\phantomsection\label{ref-9}{}L. Grimmelt. Goldbach numbers in short intervals. \emph{Annali della Scuola Normale Superiore di Pisa, Classe di Scienze} \textbf{23} (2022), 1395--1416. \url{https://doi.org/10.2422/2036-2145.202002_001}
\item
  \protect\phantomsection\label{ref-10}{}L. Guth and J. Maynard. New large value estimates for Dirichlet polynomials. \emph{Annals of Mathematics} \textbf{203} (2026), 623--675. \url{https://doi.org/10.4007/annals.2026.203.2.6}
\item
  \protect\phantomsection\label{ref-11}{}K. Halupczok. Goldbach's problem with primes in arithmetic progressions and in short intervals. \emph{Journal de Théorie des Nombres de Bordeaux} \textbf{25} (2013), 331--351. \url{https://doi.org/10.5802/jtnb.839}
\item
  \protect\phantomsection\label{ref-12}{}D. R. Heath-Brown. The density of zeros of Dirichlet's \(L\)-functions. \emph{Canadian Journal of Mathematics} \textbf{31} (1979), 231--240. \url{https://doi.org/10.4153/CJM-1979-024-0}
\item
  \protect\phantomsection\label{ref-13}{}M. N. Huxley. Large values of Dirichlet polynomials, III. \emph{Acta Arithmetica} \textbf{26} (1975), 435--444. \url{https://doi.org/10.4064/aa-26-4-435-444}
\item
  \protect\phantomsection\label{ref-14}{}H. Iwaniec and E. Kowalski. \emph{Analytic Number Theory}. American Mathematical Society Colloquium Publications \textbf{53} (2004). \url{https://doi.org/10.1090/coll/053}
\item
  \protect\phantomsection\label{ref-15}{}T. Khale. An explicit Vinogradov--Korobov zero-free region for Dirichlet \(L\)-functions. \emph{Quarterly Journal of Mathematics} \textbf{75} (2024), 299--332. \url{https://doi.org/10.1093/qmath/haae010}
\item
  \protect\phantomsection\label{ref-16}{}D. Koukoulopoulos. \emph{The Distribution of Prime Numbers}. Graduate Studies in Mathematics \textbf{203}, American Mathematical Society (2019). \url{https://doi.org/10.1090/gsm/203}
\item
  \protect\phantomsection\label{bib-hieu}{}Le Duc Hieu. \emph{Arithmetic progressions of primes in short intervals beyond the \(17/30\) barrier.} arXiv:2509.04883v2 (2025). \href{https://arxiv.org/abs/2509.04883v2}{Preprint}
\item
  \protect\phantomsection\label{bib-mrstt}{}K. Matomäki, M. Radziwiłł, X. Shao, T. Tao and J. Teräväinen. \emph{Higher uniformity of arithmetic functions in short intervals II. Almost all intervals.} arXiv:2411.05770v2 (2026). \href{https://arxiv.org/abs/2411.05770v2}{Preprint}
\item
  \protect\phantomsection\label{ref-17}{}A. Perelli, J. Pintz and S. Salerno. Bombieri's theorem in short intervals. \emph{Annali della Scuola Normale Superiore di Pisa, Classe di Scienze} \textbf{11} (1984), 529--539. \url{https://www.numdam.org/item/ASNSP_1984_4_11_4_529_0/}
\item
  \protect\phantomsection\label{ref-20}{}I. Petrow and M. P. Young. The fourth moment of Dirichlet \(L\)-functions along a coset and the Weyl bound. \emph{Duke Mathematical Journal} \textbf{172} (2023), 1879--1960. \url{https://doi.org/10.1215/00127094-2022-0069}
\item
  \protect\phantomsection\label{bib-prachar}{}K. Prachar. Generalisation of a theorem of A. Selberg on primes in short intervals. In \emph{Topics in Number Theory} (Debrecen, 1974), Colloquia Mathematica Societatis János Bolyai \textbf{13}, 267--280.
\item
  \protect\phantomsection\label{bib-shiu}{}P. Shiu. A Brun--Titchmarsh theorem for multiplicative functions. \emph{Journal für die reine und angewandte Mathematik} \textbf{313} (1980), 161--170. \url{https://doi.org/10.1515/crll.1980.313.161}
\item
  \protect\phantomsection\label{bib-sutherland}{}A. V. Sutherland. \emph{Verification files for the Lean proof of the Riemann hypothesis}, 27 November 2026. \href{https://math.mit.edu/~drew/grh/}{Verification record}
\item
  \protect\phantomsection\label{ref-18}{}T. Tao and J. Teräväinen. Quantitative bounds for Gowers uniformity of the Möbius and von Mangoldt functions. \emph{Journal of the European Mathematical Society} \textbf{27} (2025), 1321--1384. \url{https://doi.org/10.4171/JEMS/1404}
\item
  \protect\phantomsection\label{ref-19}{}B. Topacogullari. The fourth moment of individual Dirichlet \(L\)-functions on the critical line. \emph{Mathematische Zeitschrift} \textbf{298} (2021), 577--624. \url{https://doi.org/10.1007/s00209-020-02610-9}
\item
  \protect\phantomsection\label{bib-walker}{}A. Walker. Correlations of sieve weights and distributions of zeros. \emph{International Journal of Number Theory} \textbf{19} (2023), 139--167. \url{https://doi.org/10.1142/S1793042123500069} · \href{https://arxiv.org/abs/2101.04418}{arXiv:2101.04418}
\item
  \protect\phantomsection\label{bib-gap-square}{}OpenAI. \emph{Positive lower density of large prime gaps.} Preprint, 25 September 2026. \href{https://github.com/openai/math/tree/main/preprints/Positive-lower-density-of-large-prime-gaps-September-25-2026}{Manuscript and source}
\item
  \protect\phantomsection\label{bib-ruzsa-completion}{}I. Z. Ruzsa. On the additive completion of primes. \emph{Acta Arithmetica} \textbf{86} (1998), 269--275. \href{https://doi.org/10.4064/aa-86-3-269-275}{Article}
\item
  \protect\phantomsection\label{bib-di}{}J.-M. Deshouillers and H. Iwaniec. Kloosterman sums and Fourier coefficients of cusp forms. \emph{Inventiones mathematicae} \textbf{70} (1982), 219--288. \url{https://doi.org/10.1007/BF01390728}
\item
  \protect\phantomsection\label{bib-pascadi}{}A. Pascadi. Large sieve inequalities for exceptional Maass forms and the greatest prime factor of \(n^2+1\). \emph{Forum of Mathematics, Pi} \textbf{14} (2026), e8, §3. \href{https://www.cambridge.org/core/journals/forum-of-mathematics-pi/article/large-sieve-inequalities-for-exceptional-maass-forms-and-the-greatest-prime-factor-of-n21/DC9B30CB4824955671C7B018C473863A}{Journal text with equation and lemma numbers}
\item
  \protect\phantomsection\label{bib-bfi}{}E. Bombieri, J. B. Friedlander and H. Iwaniec. Primes in arithmetic progressions to large moduli. \emph{Acta Mathematica} \textbf{156} (1986), 203--251. \href{https://doi.org/10.1007/BF02399204}{Theorem 10 and Corollary 2}
\item
  \protect\phantomsection\label{bib-di-correction}{}E. Bombieri, J. B. Friedlander and H. Iwaniec. \emph{Some corrections to an old paper} (2019). \href{https://arxiv.org/pdf/1903.01371\#page=1}{Lemma 2.1}
\item
  \protect\phantomsection\label{bib-wu}{}J. Wu. Chen\textquotesingle s double sieve, Goldbach\textquotesingle s conjecture and the twin prime problem. \emph{Acta Arithmetica} \textbf{114} (2004), 215--273. \href{https://arxiv.org/abs/0705.1652}{Author\textquotesingle s text, Lemmas 2.2 and 2.7}
\item
  \protect\phantomsection\label{bib-lichtman}{}J. D. Lichtman. A modification of the linear sieve, and the count of twin primes. \emph{Algebra \& Number Theory} \textbf{19} (2025). \href{https://arxiv.org/abs/2109.02851}{Construction of the well-factorable weights, §5}
\end{enumerate}
\end{document}